\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An unconditional Goldbach exceptional set bound of exponent 0.42},
 pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\sS}{\mathfrak{S}}
\newcommand{\vp}{\varphi}
\newcommand{\la}{\lambda}
\newcommand{\bs}{b_\star}
\newcommand{\oo}{o(1)}
\newcommand{\vf}{\texttt{verify.py}}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\allowdisplaybreaks[2]
\title{An unconditional Goldbach exceptional set bound of exponent 0.42}
\author{Peiwei Wu \and Qian Peng\thanks{Email: \texttt{qianpeng@student.unimelb.edu.au}.}}
\date{January 1, 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove $E(X) \ll X^{0.42}$ with an ineffective absolute implied constant, where
$E(X)$ counts positive even integers up to $X$ that are not sums of two primes.
At exponent $0.40$ we also exhibit a dual certificate forcing cost greater
than $1.19$ for a specified family of packet estimates. We approximate the
prime sum on the large Fourier spectrum of a probability measure supported
on the exceptional integers. For this Fourier approximation we prove
a density estimate with coefficient $2.48$ by shortening a dual Dirichlet
polynomial and applying a large sieve inequality to its twelfth power.
After truncation, the remaining zeros can be grouped by the conductors
of character quotients at a
common modulus. We bound the resulting packet sums by combining
Gaussian tests with a divisor detector that averages moving windows
before applying Cauchy's inequality. Disjoint transition intervals
allow us to compute the cost of this average. A separate repulsion
argument treats a possible exceptional real character and accounts for
the ineffectivity through Siegel's estimate. Integer and rational
inequalities certify the packet bounds and the obstruction. The latter
concerns the stated choices of weights and admissible tests only.
\end{abstract}

\section{The exceptional set and the choice of modulus}

\begin{theorem}\label{main}
Let $E(X)$ count the positive even integers $n\le X$ for which
$n=p+p'$ has no solution in primes, allowing $p=p'$. For every $X\ge2$,
\[
 E(X) \ll X^{0.42}.
\]
The absolute implied constant is ineffective because the treatment
of a possible exceptional real character uses Siegel's estimate.
\end{theorem}

A representation count for an even integer is a Fourier coefficient of
the square of a prime sum. A zero near one can make an individual
term in this coefficient nearly as large as the pole term. The issue
is to control all pairs of zeros that can contribute at the same
integer, while retaining a strict margin for positivity.

Montgomery and Vaughan \cite{MV75} obtained the first power saving
for the exceptional set. Bhowmik and Grimmelt \cite{BG26} survey the
subsequent developments. Pintz \cite{PintzI} retained finitely many
zeros near one in the major arcs. Part II \cite{PintzII} states a
bound with exponent $.72$, using chains of characters with bounded
quotient conductors and a sum of squares. Zhao \cite{Zhao26}
gives an ineffective $7/10$, and Schiavone \cite{Schiavone26} reports
$23/33+\eps$ with Zhao's analytic inputs. For the ineffective exponent
$.42$ we prove the component estimates below. Counting or omitting
the integer $2$ changes the exceptional count by at most one.

The proof has two different scales. On a block $[X,2X]$ we first test
against a probability $(p_n)$ on exceptions with $\sum p_n^2\le X^{-.40}$.
Sections 9--11 give a Fourier approximation for every such measure.
In particular the uniform measure on at least $X^{.42}$ exceptions qualifies.
The model keeps conductor times height up to $X^{.602}$. Two constraints
explain the choice of exponents. The short variable in the bilinear sums
has length between $X^{.1997}$ and $X^{.3995}$, and the fixed-modulus
density coefficient must satisfy $2.48\cdot .801=1.98648<2$ for a
squared integral. Separate log-free estimates control families whose
conductors vary.

The zero-location hypotheses matter in comparing exponents.
Pintz and Alth\"ofer \cite{PA26} and Zhang \cite{Zhang26} use a common
fixed zero-free half-plane for Dirichlet $L$-functions to obtain
$7/12+\eps$ and $11/20+\eps$, respectively. Droll \cite{Droll26}
announces every exponent above $29/225$, invoking a formal proof of
Dirichlet GRH. Wro\'nski \cite[\S 5.1]{Wronski26} announces $14/125$,
invokes two Dirichlet zero-location statements and identifies spectral
estimates still awaiting review. Sutherland's verification record
\cite{SutherlandGRH} concerns the underlying formal development only.
Our proof uses neither GRH nor a fixed zero-free half-plane and requires
no computed zeros or estimates from recent unrefereed manuscripts.

For a given target $n$, truncation leaves a bounded list of conductors
dividing $C!n$ for a fixed integer $C$. Only boundedly many subsets can
occur. If the least common multiple $d$ of a subset exceeds $X^s$, the
condition $d\mid C!n$ costs $O_C(X^{1-s})$ targets. Otherwise we can
induce the characters to a multiple $q$ of $d$ in $[X^s/2,X^s]$.
For a zero $\rho=\beta+\ii\gamma$ write
\[
 Q=q^{3/4},\quad L=\log Q,\quad \la=(1-\beta)L,\quad \mu=\gamma L .
\]
Then $X^{\beta-1}\le \exp(-A\la)$ if $3As/4=1$. We distinguish
\[
\begin{array}{lccc}
\toprule
\text{Coverage at one modulus}&s&A&1-s\\ \midrule
\text{All records}&29/50&200/87&.42\\
\text{Partial coverage}&3/5&20/9&.40\\ \bottomrule
\end{array}
\]
The point of the common modulus is that a sum of squares over packets
of characters now controls all retained zero pairs. Section 4 states
the required strict inequality. Section 3 supplies cancellation beyond
the fourth root for arbitrary conductors by treating successive digits
at large primes. We then center Gaussian tests,
account for earlier zeros on both the characters and their quotients,
and average divisor identities before applying Cauchy's inequality.
Sections 7 and 8 give an exact certificate for the resulting finite
covering problem. Section 9 proves the density bounds for the Fourier cutoff.
Section 12 treats the exceptional real character by a Deuring--Heilbronn
argument. Section 13 proves Theorem~\ref{main}, and Section 14 identifies
an obstruction to changing $s$ to $.60$ within the covering family
specified there.

Write $e(t)=\exp(2\pi\ii t)$, $\vp$ for Euler's function, $\mu_M$ for
the M\"obius function, $\Lambda$ for the von Mangoldt function,
$(a,b)$ for the gcd, $[a,b]$ for the lcm and $y_+=\max(y,0)$.
Decimals in inequalities are exact. Logs are natural unless indicated.
Characters vanish on nonunits. For products or quotients, induce to
the lcm and take the primitive source unless an inducing modulus is
specified. Zeros are nontrivial zeros of primitive functions, labeled
by character and counted with multiplicities. The pole of $\zeta$ has
a separate label. Test integrals without endpoints in a real variable
$t$ run from zero to infinity. The frequency circle has length one.
Constants may depend on fixed test parameters. A power saving always
means a fixed positive power.

\section{Analytic and algebraic preliminaries}
We give the inputs, starting from elementary algebra and real and
complex calculus. In the proof of the complete-sum estimates we first
allow dependence on the characteristic and then remove it. Uniformity
in the character order will be essential.

\subsection*{2.A. Characters and finite fields}
A character on a subgroup of a finite abelian group extends upon
adjoining a generator. Choose its value to be any root prescribed by
the first positive power lying in the subgroup. There are as many
choices as the index. Induction and translation by an element on
which a nontrivial character differs from one give the orthogonal
basis of characters, and inversion gives the dual orthogonality.
Reduction of unit groups is onto by the Chinese remainder theorem.
In the prime-power decomposition, taking the least exponent through
which each component factors gives the unique primitive source.
In particular a product conductor divides the lcm of the conductors.

For primitive $\chi$ of conductor $r$, the sum $\sum_{a\bmod r}\chi(a)e(an/r)$
vanishes if $(n,r)>1$. Multiplication by a unit in the kernel of
reduction to $r/(n,r)$ with nontrivial character value fixes the
additive phase. For unit frequencies the sum is $\overline{\chi(n)}\tau(\chi)$
by substitution, with $\tau$ its value at $1$. The squared moduli
sum to $r\vp(r)$ by additive orthogonality, so $|\tau(\chi)|=\sqrt r$,
including $r=1$.

The $Q=p^\nu$ distinct roots of $X^Q-X$ in a splitting field form a
field by the power map. Its unit group is cyclic, since the exponent
of a finite abelian group is attained by multiplying elements of
maximal prime-power orders, and $X^d-1$ has at most $d$ roots.
Frobenius has fixed field of size $p$. The orbit of a root has size
its degree, since the orbit polynomial is fixed and every iterate
must be a conjugate. Thus the field consists of the orbits of lengths
dividing $\nu$. Trace and norm to $\F_p$ sum and multiply the $\nu$
iterates respectively. Trace is onto by linearity and its nonzero
polynomial of degree less than $Q$, and norm is onto by cyclicity.
Counting the kernel shows that $y^p-y$ ranges over the trace-zero
subspace.

\subsection*{2.B. Complete sums with a finite simple zero or pole}
Consider over $\F_p$ either a quotient $f$ of products of at most $k$
linear factors in total with a finite simple zero or pole after
cancellation of common factors, tested against a multiplicative
character of order $m>1$, or a constant plus at most
$k$ nonzero multiples of $1/(x-a)$ at distinct $a$, with at least
one pole, tested against a nontrivial additive character. Omit zeros
and poles in the former case and poles in the latter. We prove a
bound $2k\sqrt p$ for the sum. Further omissions cost at most their
number.

Fix $p$ and the data. Over $\F_Q$ consider the twists
\[
 y^m=b f(x)\quad(b\ne0),\qquad y^p-y=f(x)+b,
\]
respectively, setting $m=p$ in the additive case only. Let $N_b$ count
rational pairs at allowed $x$. First we show uniformly in $b$ that
$N_b\le Q+O(\sqrt Q)$, allowing the constant to depend on all fixed data.

In the multiplicative case choose such a finite point $a$ and invert
$f,b$ and $y$ if necessary so that $a$ is a simple zero.
At $x=a+t^m$ solve for $y$ as $t$ times an
invertible series over a splitting field of the leading equation,
by coefficient comparison since $p\nmid m$. In the additive case
take a simple pole $a$, put $y=t^{-1}$, and apply the compositional
inverse of $1/(f(x)+b)$ at $a$ to $t^m/(1-t^{m-1})$. The inverse
exists by the nonzero linear coefficient and $x-a$ has order $m$.
Thus
\[
 (x-a)^i y^j,\qquad 0\le i<I,\quad 0\le j<m
\]
have distinct orders $mi+j$ or $mi-j$. Clearing denominators and
expanding at $a$ proves independence of $1,y,\ldots,y^{m-1}$ over
the rational functions of $x$. The monic equation is irreducible
and division gives unique reduced expressions.

Set $I=\lfloor Q/(2m)\rfloor$, $A_0=\lfloor\sqrt Q/m\rfloor$.
Form $P$ as a linear combination over $\F_Q$ of the above functions
times the $Q$th powers of the corresponding family with $I$ replaced
by $A_0$. All $m^2IA_0$ products are independent. The first orders
have span less than $Q$, and the second are distinct before multiplication
by $Q$. We impose order at least $D=mA_0-C$ at every allowed rational
pair for a sufficiently large fixed integer $C$. For large $Q$,
$0<D<Q$. Continue a regular branch at $x+z$. Through degree $D-1$
the $Q$th powers are constant and at rational points equal their
unpowered values. For each $0\le j<D$ impose the function-field identity
obtained by summing the coefficients of $z^j$ of the first factors
times the unpowered second factors with the auxiliary coefficients.

There are at most $m(I+A_0+c(j+1))$ equations at step $j$, for $c$
independent of $Q,b$. Indeed write $f=F/G$. In the first case multiply
$y$ by the $m$th root with constant term one of $f(x+z)/f(x)$.
Geometric expansion of $G(x)/G(x+z)$ gives denominator $(FG)^i$
and numerator degree $O(i)$ at positive order $i$. Reversion of
$(1+u)^m-1$ preserves these bounds since component orders add to $i$.
In the second case add to $y$ the series
$-\sum_{\ell\ge0}(f(x+z)-f(x))^{p^\ell}$. By geometric expansion the
coefficient of $z^j$ in $f(x+z)-f(x)$, $j\ge1$, has denominator
dividing $G^{j+1}$. After raising to the power $p^\ell$ its contribution
at order $i=jp^\ell$ has denominator dividing
\[
 G^{(j+1)p^\ell}=G^{i+p^\ell}\mid G^{2i}.
\]
Products preserve this bound by additivity of orders. With this common
denominator the numerator degree is $O(i+1)$, since before taking the
power it is $O(j+1)$. In both cases expand the powers of $x+z-a$
binomially and multiply by the second factor. Reducing the resulting
powers of $y$ by the equation adds only a bounded degree and denominator
power. Clear the common denominator and compare coefficients of $x$.
This uses no factorial division in characteristic $p$ and specializes
at every allowed pair.

For large enough $C$ we have $CI>D(A_0+c(D+1))$, so there are fewer
conditions than unknowns. Take a nonzero solution. Multiply $P$ over
the $m$ substitutions $y\mapsto\zeta_m^i y$ or $y\mapsto y+i$,
$i\in\F_p$ in the second case. The product is nonzero in the field.
Before reduction its degrees in $x,y$ are at most
$m(I-1+Q(A_0-1))$ and $m(m-1)(1+Q)$. Invariance makes it a polynomial
in $x$ and $y^m$ or $y^p-y$. For translation subtract successive top
terms, since comparison of the next coefficient under translation by
one forces each positive leading degree to be divisible by $p$.
Substitution and clearing denominators give a numerator of degree
at most $m(I-1+Q(A_0-1))+O(1+Q)$. Above an allowed rational $x$
with one rational solution all $m$ branches are distinct and rational.
Their orders add in the product. Hence $DN_b$ is bounded by this
degree, proving the asserted upper bound.

Take one twist per coset of $m$th powers or per trace value. At each
allowed $x$ exactly one of the $m$ twists gives $m$ solutions, so
$N_b=Q+O(\sqrt Q)$ also from below. The character lifted by norm has
kernel the $m$th powers, and the soluble additive twist has trace
opposite to that of $f$. Weighting counts by the conjugate lifted
character on the twists and dividing by $m$ gives $|S_\nu|\ll\sqrt Q$
for the sum on the extension with the lifted character.

To remove parameter dependence assign a monic polynomial $H$ over
$\F_p$ weight zero for an excluded root and otherwise the original
character of the product or sum of $f$ on its roots with multiplicity.
These weights are multiplicative. Their degree series $L(T)$ has
constant one and
\[
 \log L(T)=\sum_{\nu\ge1}S_\nu T^\nu/\nu .
\]
Indeed expansion of the Euler product over monic irreducibles counts
$d$ copies of each orbit of degree $d\mid\nu$, with weight raised to
$\nu/d$. At fixed degree the root product is up to constants a monomial
in the values of $H$ at the finite zeros and poles. The selected simple
zero or pole gives exponent $\pm1$ on $H(a)$. In the additive case
logarithmic differentiation gives a constant plus a linear combination
of $-H'(a)/H(a)$ with a nonzero coefficient at the selected pole.
At degrees $\ge2k$ the residues modulo the product of the corresponding
squared linear factors are uniform by division with remainder. Summation
over $H(a)\ne0$ in the first case or over the free derivative $H'(a)$
at fixed $H(a)\ne0$ in the second gives zero. Thus
$L(T)=\prod_i(1-\alpha_i T)$ has degree at most $2k$. Its logarithm
converges for $|T|<1/\sqrt p$ by the estimates for all extensions.
Exponentiation excludes zeros there. Hence $|\alpha_i|\le\sqrt p$
and $|S_1|=|\sum_i\alpha_i|\le2k\sqrt p$.

\subsection*{2.C. Transforms and completions}
With kernel $e(-xt)$ the Gaussian $\exp(-\pi x^2)$ transforms to
$\exp(-\pi t^2)$ by differentiation and the Gaussian integral, obtained
by squaring and using polar coordinates. Inserting $\exp(-\pi\eps t^2)$
in the inverse integral gives convolution with
$\eps^{-1/2}\exp(-\pi x^2/\eps)$ by Fubini. This tends to the original
bounded integrable function at its continuity points, proving inversion
for integrable transforms. Integrating against a second function gives
the inner product formula first for smooth compact support and then
by this regularization for the square integrals used below. Mellin
inversion follows in log coordinates with the real power included.
Periodizing a Gaussian or its derivative gives Fourier coefficients
equal to the sampled transform by termwise integration. Uniqueness
follows by convolution with $J^{-1}|\sum_{0\le j<J}e(jt)|^2$, of
integral one and tending uniformly to zero off neighborhoods of the
integers. The same argument works for smooth rapidly decreasing
functions. For polynomial approximation on a compact interval,
rescale to $[0,1]$ and average $f(k/n)$ against binomial probabilities
of parameter $t$. Uniform continuity and variance $\le1/(4n)$ give
uniform convergence.

For $\Real z>0$ define $\Gamma(z)=\int_0^\infty \exp(-t)t^{z-1}\dd t$.
Integration by parts gives the recurrence. Replacing the exponential
by $(1-t/n)_+^n$ and integrating repeatedly gives
\[
 \Gamma(z)=\lim_{n\to\infty}\frac{n!\, n^z}{z(z+1)\cdots(z+n)}.
\]
The logs converge locally uniformly by subtracting $z/j$ in
$\log(1+z/j)$ and comparing harmonic sums with integrals. Thus there
are no zeros, and continuation by recurrence gives simple poles at
nonpositive integers. Put $B(t)=(\{t\}^2-\{t\}+1/6)/2$ with braces
denoting fractional part. Two integrations by parts per unit interval
give
\[
 \sum_{j=0}^n g(j)=\int_0^n g(t)\dd t+\frac{g(0)+g(n)}2+
 \frac{g'(n)-g'(0)}{12}-\int_0^n B(t)g''(t)\dd t .
\]
On $[1,n]$ with $\log t$ this yields
$\log n!=(n+1/2)\log n-n+C+O(1/n)$ by the remainder tail. Apply the
formula to $\log(z+t)$ in the limit above to obtain
\[
 \log\Gamma(z)=(z-1/2)\log z-z+C+\frac1{12z}
 -\int_0^\infty\frac{B(t)}{(z+t)^2}\dd t .
\]
The integral is $O(1/|z|)$ and its derivative $O(1/|z|^2)$ by
$|z+t|\ge(|z|+t)/\sqrt2$. Thus in fixed compact real ranges and
$|t|\ge1$ the modulus at $\sigma+\ii t$ is comparable to
$|t|^{\sigma-1/2}\exp(-\pi|t|/2)$ and $\Gamma'/\Gamma=O(\log(2+|t|))$.
Use the recurrence to cross the imaginary axis.

For primitive $\chi$ of parity $e_0\in\{0,1\}$ define
\[
 \Theta_\chi(v)=\sum_{n\in\Z}\chi(n)n^{e_0}\exp(-\pi n^2v/r),\qquad v>0.
\]
The constant term is $\eps_p=\ind_{r=1}$. The transform of
$x^{e_0}\exp(-\pi x^2v/r)$ at $j/r$ is
$\sqrt{r/v}(-\ii j/v)^{e_0}\exp(-\pi j^2/(rv))$. Periodize on residue
classes modulo $r$, sum against $\chi$ and apply Section 2.A to get
\[
 \Theta_\chi(v)=w_\chi v^{-1/2-e_0}\Theta_{\bar\chi}(1/v),
 \qquad w_\chi=\ii^{-e_0}\tau(\chi)/\sqrt r,\qquad
 |w_\chi|=1,\quad w_\chi w_{\bar\chi}=1 .
\]
The last equality follows by applying the transformation twice.
Half the Mellin integral of $\Theta_\chi-\eps_p$ at $(s+e_0)/2$,
initially for $\Real s>1$, is $G(s)\LL(s)$, with
$G(s)=(r/\pi)^{(s+e_0)/2}\Gamma((s+e_0)/2)$ and $\LL$ the primitive
$L$-function. Splitting at one and transforming below one gives
\[
 G(s)\LL(s)=H_\chi(s)+w_\chi H_{\bar\chi}(1-s)
            +\eps_p\left(\frac1{s-1}-\frac1s\right),
\]
where $H_\chi$ denotes the half integral over $[1,\infty)$. The
integrals are entire by exponential decay. This proves continuation
and the functional equation, with residue one for $\zeta$ by
$\Gamma(1/2)=\sqrt\pi$. Absolute multiplication of geometric series
gives the Euler product right of one, and logarithmic differentiation
gives the von Mangoldt series. The entire function
$\xi(s)=(s(s-1))^{\eps_p}G(s)\LL(s)$ has zeros only in the closed
critical strip by symmetry and the product. Section 2.1 removes the
edges. Gamma poles give the trivial zeros of $\LL$, with the indicated
cancellation at zero for $\zeta$.

For $R\ge2$, $\max_{|s|\le R}\log|\xi(s)|=O_r(R\log(2R))$ by bounding
the integrals by a constant times
$\int_1^\infty\exp(-c_rt)t^{R+2}\dd t$. On each fixed vertical strip
the pole-cleared $\LL$ is polynomially bounded in $r,2+|\Imag s|$.
Choose outer lines beyond $1$ and below $0$ and use the product and
functional equation there. Divide by large powers of $r$ and $s+C$,
with $-C$ to the left. Multiply by $\exp(\eps s^2)$, apply the maximum
principle on expanding rectangles using the growth bound for each
fixed $r$ and then let $\eps\downarrow0$. The original boundary
constants are uniform in $r$.

\subsection*{2.D. Logarithmic derivatives}
In a disk of radius $R$ centered at $z_0$, remove each interior zero
$z_0+a$ of a holomorphic $H$ with multiplicity by dividing by
$R(z-z_0-a)/(R^2-\bar a(z-z_0))$, assuming the center and boundary
are zero-free. These factors have boundary modulus one. Take the
logarithm of the quotient by integrating its logarithmic derivative.
Integrating its Taylor series with weights $1,\cos\theta,\sin\theta$
gives boundary mean $\log|H(z_0)|+\sum\log(R/|a|)$ for $\log|H|$ and
\[
 \begin{aligned}
 \frac{H'}H(z_0)&=\frac1{\pi R}\int_0^{2\pi}\exp(-\ii\theta)
 \log|H(z_0+R\exp(\ii\theta))|\dd\theta\\
 &\quad+\sum_a\left(-\frac1a+\frac{\bar a}{R^2}\right).
 \end{aligned}
\]
For $\xi$ centered at $2$ use a circle of radius between $2R$ and $3R$
to count $O_r(R\log(2R))$ zeros through radius $R$. In particular
$\sum_\rho|2-\rho|^{-2}<\infty$. Take radii $R\to\infty$ avoiding
zeros. The absolute boundary log modulus has angular integral
$O_r(R\log R)$ by the upper bound and lower bound for the signed
mean. For the zero-free quotient the log coefficients of orders
$j\ge2$ are $O_r(R\log R/R^j)$ by the same Fourier argument. Its log
derivatives at $2+z$ and $2$ therefore differ by $O_{r,z}(\log R/R)$.
The reflected factors change the derivative by $O_z(R^{-2})$ per
zero. Hence off the zeros
\[
 \frac{\xi'}{\xi}(s)-\frac{\xi'}{\xi}(2)=
 \sum_\rho\left(\frac1{s-\rho}-\frac1{2-\rho}\right).
\]
The individual real parts sum absolutely by bounded real parts of
zeros. At any regular point of the central line the real derivative
and the real reciprocal sum both vanish by reflection, using conjugation
of the functional equation also for complex $\chi$. Thus the real
additive constant is zero, with no conductor dependence.

Set $K(z)=(z-1)^{\eps_p}\LL(z)$. At $z=\sigma+\ii t$, $\sigma>1$,
\[
 -\Real\frac{K'}K(z)=\frac12\log(r/\pi)
 +\frac12\Real\frac{\Gamma'}{\Gamma}\left(\frac{z+e_0}2\right)
 +\eps_p\Real\frac1z-\sum_\rho\Real\frac1{z-\rho}.
\]
At $\sigma=2$ the Euler series and Stirling give
$O(\log(2r(2+|t|)))$ zeros with $|\gamma-t|\le1$. Subtracting at
$2+\ii t$ on $-1/2\le\sigma\le2$, $|t|\ge2$, gives the log derivative
as the nearby reciprocal sum plus $O(\log(2r(2+|t|)))$. The omitted
differences sum absolutely by unit intervals. Deleting short intervals
permits horizontal contours tending to either infinity at distance
$\gg1/\log(2r(2+|t|))$ from ordinates. At $1+a+\ii t$, $0<a\le1$,
$|\LL'/\LL|\le-\zeta'/\zeta(1+a)\le1/a+O(1)$ by the series.
The real kernel sum is $O(\log(2r(2+|t|))+1/a)$ there. On the line
$-1/2$ the functional equation gives $|\LL'/\LL|\ll\log(2r(2+|t|))$,
also at bounded heights.

We record two elementary estimates. A real phase with monotone
derivative of modulus $\ge H$ gives an integral bounded by $O(1/H)$
times the supremum and variation of the amplitude by parts. For
second derivative of modulus $\ge H$ remove the interval on which
the first derivative has modulus $<\sqrt H$, of length $\le2/\sqrt H$,
giving factor $O(1/\sqrt H)$. For a fixed number of factors the
divisor count is $\ll_\eps n^\eps$, since each local count at $p^a$
is polynomial in $a$ and bounded by $p^{\eps a}$ for all $a\ge1$
once $p$ is large, with a fixed multiplier at each remaining prime.
Thus $C^{\omega(n)}=n^{o(1)}$ for fixed $C>0$, where $\omega$ counts
distinct prime factors, and $n/\vp(n)\le2^{\omega(n)}$. Writing
$g=(d,e)$ and dropping coprimality gives
\[
 \sum_{d,e\le R}\frac1{[d,e]}\le
 \sum_{g\le R}\frac1g\left(\sum_{j\le R/g}\frac1j\right)^2
 \ll\log^3(2R).
\]

\subsection{Nonvanishing and the prime measure}
For a prospective zero at $1+\ii t$, $t\ne0$ or $\chi^2$ nonprincipal,
sum $3+4\Real z+\Real z^2=2(1+\Real z)^2$ on units with
$z=\chi(n)n^{-\ii t}$ against $\Lambda(n)n^{-\sigma}$ as
$\sigma\downarrow1$. The pole gives $3/(\sigma-1)$, the zero gives
at most $-4/(\sigma-1)$, and there is no further pole. This includes
$\zeta$ at $t\ne0$. If a real nonprincipal character vanished at one,
$\zeta\LL$ would be entire with nonnegative coefficients dominating
the indicator of squares by its Euler factors. Expanding at $2$ and
evaluating at zero gives a finite sum of all coefficients by nonnegative
interchange, a contradiction. Thus $K'/K$ is bounded near any compact
part of the line for finitely many sources.

Each prime power in $(m,2m]$ contributes its prime's log to
$\log\binom{2m}{m}$ by factorial valuations. Dyadic summation gives
$\sum_{n\le y}\Lambda(n)\ll y$. Expand
$\log(\lfloor y\rfloor!)=\sum_{d\le y}\Lambda(d)\lfloor y/d\rfloor$
and use Stirling to get $\sum_{n\le y}\Lambda(n)/n=\log y+O(1)$.

\subsection{The ineffective real-zero estimate}
We need $1-\beta\gg_\eps r^{-\eps}$ for real zeros of primitive
nonprincipal real characters. Put $\eta=\min(.01,\eps/10)$. If no
such zero exceeds $1-\eta$ we are done. Otherwise fix one, $\beta_0$
of $\chi_0$ of conductor $r_0$. For a different such character $\chi$
of conductor $r$ take
\[
 D(s)=\zeta(s)L(s,\chi_0)L(s,\chi)L(s,\chi_0\chi),
\]
retaining the last character at the lcm. It is nonprincipal by
uniqueness of the source. The coefficients $d_n$ are nonnegative
with $d_1=1$. At primes with both values nonzero the factor is
$(1-x)^{-4}$ or $(1-x^2)^{-2}$ for $x=p^{-s}$, and otherwise it is
$(1-x)^{-1}$ times at most one factor $(1\pm x)^{-1}$.

Take smooth $W\ge0$ on the positive axis, one through one and zero
from two on. Its Mellin transform continues as
$\widehat W(w)=-\int W'(v)v^w\dd v/w$ by parts, with simple pole
of residue one at zero and rapid vertical decay in fixed strips.
Set $Y=r^3$. In the integral for $\sum d_n n^{-\beta_0}W(n/Y)$
shift $D(\beta_0+w)\widehat W(w)Y^w$ from real part $2$ to
$-\beta_0-1/10$. The fixed zero cancels the pole at zero.
On the new line a primitive factor of conductor $R$ is
$\ll(R(2+|\Imag w|))^{.6}$ by the functional equation and absolute
convergence. Deleted Euler factors cost $\ll(r_0r)^{.1+o(1)}$.
The integral is $O_{\chi_0}(Y^{-\beta_0-.1}r^{1.3+o(1)})=\oo$.
The strip bounds justify the shift. The pole at $1-\beta_0$ gives
\[
 1\le Y^{1-\beta_0}\widehat W(1-\beta_0)
 L(1,\chi_0)L(1,\chi)L(1,\chi_0\chi)+\oo .
\]
The last value is $O_{\chi_0}(\log(2r))$ by summing a period and
partial summation on the tail. Thus
$|L(1,\chi)|\gg_{\chi_0}r^{-3\eta}/\log(2r)$. On
$[1-1/\log(2r),1]$, summing to $r$ and bounding the tail by periodicity
gives $|L'|\ll\log^2(2r)$. The mean value theorem proves the assertion
there and it is immediate farther left. Nonvanishing at one absorbs
bounded conductors and the fixed source. The choice of $\chi_0$ is
the source of ineffectivity.

\section{Cancellation beyond the fourth root for all moduli}
\begin{lemma}\label{cancel}
For every fixed $\eps>0$ and primitive nonprincipal character $\chi$
of conductor $r$, uniformly in $M$,
\[
 \left|\sum_{M<n\le M+N}\chi(n)\right|\ll_\eps Nr^{-c(\eps)}
 \qquad (N\ge r^{1/4+\eps})
\]
with $c(\eps)>0$.
\end{lemma}
The classical Burgess estimate \cite{Burgess63} allows arbitrary
moment orders for cubefree moduli. Here we need the fourth-root
threshold without a restriction on the prime powers. The preprint
of Huixi Li dated December 24, 2026 \cite[Theorem 1.1]{Li26} states
that for a nonprincipal character modulo $q$ of conductor $f$,
\[
 \left|\sum_{M<n\le M+N}\chi(n)\right|
 \ll_\eps Nq^{-c\eps^2},\qquad N\ge f^{1/4}q^\eps .
\]
Taking $f=q=r$ gives Lemma~\ref{cancel} with a stronger dependence
on $\eps$. We give a proof here that uses no result from that preprint.

The difficulty at high prime powers is that a stationary congruence
may persist under lifting. We discard a small mass depending on the
first half of the digits. We can transfer a mean bound for that loss
to a short interval since the modulus used for the loss is at most
$\sqrt r$. Only the surviving moment needs completion modulo $r$.

Take $0<\eps<.01$, $b=\eps/4$, $\rho_0=b/40$, $\eta=10\rho_0$,
$B=\lfloor r^b\rfloor$. Give each ordered $k$-tuple in $[1,B]^k$
mass $B^{-k}$. Take fixed $k$ with $k\rho_0>5$ and one additional
condition below. Define
\[
 f_{\mathbf v}(Z)=\sum_{i=1}^k\frac1{Z+v_i},\qquad
 W(z)=B^{-1}\sum_{j=1}^B\chi(z+j).
\]

\subsection{Sampling rational functions}
For polynomial interpolation and the counting of higher-order contacts
see \cite{ESZ16,Zahl18,Li26}. We prove the rational-graph estimate
we need in positive characteristic, keeping track of the degree
restriction relative to $p$.
For $n$ distinct rational functions over $\F_p$ of numerator and
denominator degrees at most $d$, count incidences $(f,x)$ at regular
points where another function agrees in the first $u$ Taylor
coefficients, including the value. For fixed $d,u$ the count is
$O(n^{1+1/u})$ if $p$ is sufficiently large and $C(d,u)n^{1/u}<p$.

Indeed interpolate a polynomial in $Z$ and $u$ further variables
vanishing identically on every graph of $f,f',\ldots,f^{(u-1)}$.
A common denominator has degree at most $(u+1)d$. Clearing its $D$th
power after substitution in degree $D$ costs $O_{d,u}(D+1)$ equations
per graph, against order $D^{u+1}$ unknowns. Choose a nonzero solution
of least degree $D=O(n^{1/u})<p$. A variable other than $Z$ must
occur. The partial derivative in the highest derivative coordinate
used, say $i$ counting the value as zero, is nonzero. For contact
of order $j\ge u$, $j\le2d<p$ and the differences of derivatives
of order $a\le i$ have order $j-a$. Subtract the two graph identities.
The lower coordinates differ to order at least $j-i+1$, and products
of differences have order at least $2(j-i)>j-i$. The partial derivative
must vanish at the contact. If every graph had more than $C'D$
contact abscissae, clearing denominators would force this derivative
to vanish identically on all graphs, contradicting minimality.
Delete a graph with at most $C'D$ contacts and repeat. At a common
jet of multiplicity $m\ge2$ this counts $m-1\ge m/2$ incidences.
This gives the assertion, including the vacuous case $u>2d$.

For arbitrary $n$ the probability over uniform $(f,x)$ of more than
$n p^{-u+\eta}$ other matches is $O(p^{-\eta/(2u)})$. Up to
$n_0=\lfloor p^{u-\eta/2}\rfloor$ divide the estimate by $np$.
Above it choose $n_0$ functions without replacement and mark a random
one. Conditional on the event at the mark a match survives with
probability at least $1-(1-p^{-u+\eta})^{n_0-1}\ge1/2$. Apply the
smaller estimate to this sample. Only bounded $u$ will occur.

\subsection{Successive digits at large primes}
We apply the contact estimate at successive levels of precision.
One deletion must control all the indicated precisions at once.
Section 3.3 treats the smooth part of the modulus separately.
For $p^a\Vert r$, $p>r^{\rho_0}$, $a\ge2$, set $m=\lfloor a/2\rfloor$,
$L_* =m+1$. There are boundedly many such primes and $a\le1/\rho_0$.
From any fixed sublist of mass $M$, at $x\bmod p^m$ omit nonunit
arguments. We can delete additional mass averaging $O(Mp^{-c_1})$
so that for every $t\le L_*$ each surviving class of functions equal
coefficientwise modulo $p^t$ on $x+p^m Z$ has mass at most
\[
 r^{o(1)}p^{-t+m\eta}(M+r^{-3}). \tag{3.1}
\]
We test coefficients of the cross-multiplied numerator. Multiplication
by a polynomial nonzero modulo $p$ preserves the minimum coefficient
valuation by reduction after removing content. Hence the relations
are nested equivalences, with one class at precision zero. At positive
depths denominators are units throughout each permitted ball.
At depth $m$, Taylor expansion identifies precision $m$ with agreement
of values modulo $p^m$, and precision $m+1$ with agreement of values
modulo $p^{m+1}$ and original derivatives modulo $p$.

A node at depth $j$ fixes just the first $j$ digits, a residue
$A\bmod p^j$. Use $f(A+p^j Z)$ with a fixed representative. Changing
representatives translates $Z$ by an integer and preserves precision
in both directions. The list is determined by these digits and the
initial list. Test units when the first digit becomes available and
never impose tests at future primes. We work with polynomial coefficients
throughout, since values on a finite set could lose precision.

At the root any positive precision class has mass
$\le k!(1/p+1/B)^k\le r^{-4}$ for large $r$. The poles and residues
recover the shift multiset modulo $p$ since $p>k$. At any node let
$M_j(t)$ be the largest current precision $t$ mass. For each
$\ell<L_*$ choose $g$ in each precision $\ell$ class and group by
the distinct rational functions in the current ball coordinate
\[
 h=(f-g)/p^\ell\bmod p.
\]
At the root for $\ell=0$ take $g=0$. These groups are precisely the
precision $\ell+1$ classes. Indeed divide the numerator over the
product denominator before reduction. In comparing two members the
reference cancels exactly and no reduced denominator is the zero
polynomial. At the root in positive precision the poles are common,
and at later depths the reduced denominators are nonzero constants.
Thus comparisons at permitted children are regular. Degrees are
bounded in terms of $k$ alone.

Bin these functions by preimage counts in $[2^i,2^{i+1})$. In each
bin for each $1\le u\le L_*-\ell$ delete the preimages of the bad
functions of Section 3.1 at the next digit $y$, passing to the child
by $Z\mapsto y+pZ$. Use the list before any of these deletions.
The digit is uniform before testing. The expected mass lost per bin
and test is at most twice the bin mass times the probability bound,
by the factor-two range of multiplicities. Sum over disjoint bins and
classes and then boundedly many $\ell,u$. The expected loss is
$O(p^{-\eta/(2L_*)})$ times the node mass. Averaging down the tree
proves the claimed deletion estimate.

Partition a child's precision $t$ class by all parent bin indices
for $\ell<t$. Fix a tuple in one piece. Partners in its parent
precision $t$ class cost at most $M_j(t)$. For others take their
last parent agreement $\ell<t$. The two distinct $h$ agree through
$u=t-\ell$ coefficients at $y$. In fact after division by $p^\ell$
the cross numerator $P$ satisfies $P(y+pZ)\equiv0\bmod p^u$
coefficientwise. Its coefficient at $Z^i$ is $p^i$ times the Taylor
coefficient at $y$, proving the vanishing for $i<u$ modulo $p$.
A regular denominator preserves it. Both functions are in the same
bin of the same class. The test at the fixed tuple thus bounds this
partner mass by $2p^{-t+\ell+\eta}M_j(\ell)$. Since there are $B^k$
tuples,
\[
 M_{j+1}(t)\le(1+k\log_2 B)^{L_*}
 \left[M_j(t)+2\sum_{0\le\ell<t}p^{-t+\ell+\eta}M_j(\ell)\right].
\]
The maximum of $p^t M_j(t)$ starts at most $M+r^{-3}$ since
$p^{L_*}\le r$, and grows by at most a polylogarithm times $O(p^\eta)$
per step. This proves (3.1) even for small initial classes.

\subsection{Small prime factors}
If $r^{10\rho_0}<s'\le r$ has all prime factors $\le r^{\rho_0}$,
$(c,s')=1$ and $I$ has length $r^{35\rho_0}\le N\le B$, we claim
\[
 \sum_{\substack{n\in I\\(z+n,s')=1}}
 e\left(\frac{c(z+n)^{-1}}{s'}\right)\ll N r^{-c_2}, \tag{3.2}
\]
where inversion is modular and $c_2>0$ is independent of $k$.

If an exact power $p^a$ in $s'$ is at least $r^{2\rho_0}$, reserve
$R=p^g$ with $g$ least such that $p^g>r^{\rho_0}$. Then $g\ge2$,
$R\le r^{2\rho_0}$. Otherwise multiply whole prime powers until first
exceeding $r^{\rho_0}$, obtaining $R\le r^{3\rho_0}$ coprime to $s'/R$.
Pack remaining factors with repetitions greedily into $q_i\le r^{10\rho_0}$.
Each closed nonfinal block exceeds $r^{9\rho_0}$, so the number
$j\le\lceil2/\rho_0\rceil$. Difference successively with
$s_i=q_i h_i$, $1\le h_i\le H=\lfloor r^{\rho_0}\rfloor$.
After $\ell$ steps the surviving phase up to sign is
\[
 F_\ell(Z)=\sum_{I\subseteq\{1,\ldots,\ell\}}
 \frac{(-1)^{|I|}}{Z+c_I},\qquad c_I=\sum_{i\in I}s_i .
\]
Over the product denominator its numerator is divisible by the product
of the formal shifts, since setting any one to zero kills it.
Derivatives retain that divisibility and another difference introduces
its shift as a factor. At $p^a\Vert s'$ the phase retains the original
unit multiplier from the Chinese remainder theorem and denominator
$p^a$ with numerator $F_\ell$ on permitted points. The local period
divides $p^{a-\sum_{i\le\ell}v_p(q_i)}$ while that exponent is positive.
The product of all subset unit conditions has period $p$.

To see the induction, average the current sum over translates by
$q_i h$, translating the interval indicator too. Their union has
length $O(N)$ since $q_iH\le r^{11\rho_0}\ll N$. Local factors whose
last powers are consumed have period dividing $q_i$ and are common
to every translate. Cauchy removes them at cost at most one in modulus.
For each other prime multiplication by a translated conjugate inserts
one new direction with all unit conditions. Expand the square and
translate back by the smaller shift. A positive difference occurs at
most $2H$ times, and the new interval is an intersection of length
at most $N$. Thus for successive sums
\[
 |S_{i-1}/N|^2\ll H^{-1}+H^{-1}\sum_{h_i=1}^H|S_i(h_i)/N|.
\]
No coprimality of the $q_i$ is needed. The final period divides $R$,
the incomplete part costs $O(R)$, and the complete average factors
over the exact powers in $R$.

For $p^g\Vert R$ put $v=a-g$, $F=F_j$ and
\[
 P_0=F'\prod_I(Z+c_I)^2,\qquad
 w_p=\min\{\text{coefficient valuations of }P_0/p^v\}.
\]
At infinity the coefficient at $Z^{-n-1}$ of $F$ is $(-1)^n$ times
the alternating subset sum of $c_I^n$. Multinomial terms omitting
a shift cancel. The first nonzero coefficient at $n=j$ is up to sign
$j!\prod s_i$. Differentiating before reduction gives
$w_p\le v_p((j+1)!\prod h_i)$, even when $p$ divides the factorial.

For $g\ge2$ put $u=\lfloor g/2\rfloor$ and average translations by
$p^{g-u}t$, $t\bmod p^u$. Writing the fraction with numerator divisible
by $p^v$ and denominator a unit, expand the reciprocal denominator
formally at the point. Terms after the linear one are divisible by
$p^{v+2g-2u}$, with no factorial division even at $2$. Thus the average
vanishes unless $P_0/p^v\equiv0\bmod p^u$. Set $D=2^{j+1}$,
$d=D(D+1)/2$. The proportion is at most $D p^{-g/(3d)+w_p}$.
Indeed for $w_p<u$ there are at most $D$ root classes modulo
$p^{\lceil(u-w_p)/d\rceil}$. Otherwise $D+1$ representatives give a
Vandermonde determinant of valuation at most
$d(\lceil(u-w_p)/d\rceil-1)<u-w_p$. Applying the adjugate to the
evaluations of the degree $\le D$ polynomial divided by its content
would make every coefficient divisible by $p$. Now use $u\ge g/3$.
For $w_p\ge u$ the bound is trivial.

In the single-power choice discard shifts for which the $p$-part of
$(j+1)!\prod h_i$ exceeds $r^\xi$, with $\xi<\rho_0/(6d)$ for every
possible $d$. Some $h_i$ must then be divisible by a power exceeding
$r^{\xi/(2\lceil2/\rho_0\rceil)}$ for large $r$, so the discarded
proportion saves a power. In the coprime choice let
$\Delta=\prod_{I<I'}(c_I-c_{I'})$ in any fixed order. If $g=1$ and
$p\nmid\Delta$, Section 2.B saves $p^{-1/2}$ in the complete average.
For $g\ge2$ evaluation at $-c_I$ gives $w_p\le2v_p(\Delta)$ if
$\Delta\ne0$, since $v=0$ in this case. Trivial estimation where
$v_p(\Delta)\ge g$ bounds the whole product by
\[
 r^{o(1)}R^{-1/(3d)}(R,\Delta)^2.
\]
If $(R,\Delta)>r^\xi$, some difference has gcd with $R$ exceeding
$r^{\xi/\binom{2^j}{2}}$. For each divisor $e$ of $R$ above this size
vary a single $h_i$ with invertible coefficient. The probability of
divisibility is at most $1/e+1/H$. Sum over $r^{o(1)}$ divisors and
boundedly many differences, including $\Delta=0$. Empty products are
harmless. Taking $\xi$ small, the good averages plus $O(R/N)$ and
the bad proportion each save a power. Iterating the squared inequality
with Cauchy over earlier shifts costs at most $j$ square roots. This
proves (3.2).

For any $S\le r$ supported on these small primes, at fixed $x$ the
tuple mass with unit arguments and a prescribed $f_{\mathbf v}(x)$
modulo $S$ is at most
\[
 r^{\eta+o(1)}/S+r^{-4}. \tag{3.3}
\]
By additive orthogonality normalized one-variable sums occur to power
$k$. Reduced denominators $\le r^\eta$ account for $\le r^{\eta+o(1)}$
frequencies by the divisor bound. At a larger denominator $s'$ impose
extra unit conditions by inclusion-exclusion over divisors $d$ of
the coprime part of $S$. For $d\le r^{4\rho_0}$, writing $x+v_i=dn$
leaves an interval in (3.2) with unit multiplier. Larger divisors cost
$r^{o(1)}(r^{-4\rho_0}+1/B)$ after normalization. Thus each such sum
saves $r^{c_3}$ in the denominator independently of $k$. Impose
$kc_3>5$ to obtain (3.3).

\subsection{Lifts and completion}
At a prime cube the value and derivative conditions below correspond
to the rational-graph contacts in Li's restricted moment argument
\cite{Li26}. For general $r$ we intersect the surviving lists over
all choices of the prime-power tests in (3.4).
Factor $r=r_1r_2$ with $r_1$ the product of primes occurring just once.
Put $U=\prod_{p^a\Vert r_2}p^m$, $m=\lfloor a/2\rfloor$, and condition
on $x\bmod U$ with fixed representatives $x_p$. In a squared tuple sum
let $D=f_{\mathbf v}-f_{\mathbf w}$. At $p^a$ average the primitive
character of $\prod_i(Z+v_i)/(Z+w_i)$ over $Z=x_p+p^m t$.
Nonunit arguments contribute zero.

For $a=2m$ this vanishes unless $D(x_p)=0\bmod p^m$, since the
character on $1+p^m t$ is additive with a unit multiplier. Primitivity
makes it nontrivial on the last digit, the subgroup of order $p$.
For $p=2$, $a=2m+1$, first averaging translations by $2^{m+1}$
on the subgroup of order $2^m$ gives the same condition, costing
at most one factor $\sqrt2$ below. For odd $p$ and $a=2m+1$ the
absolute average is bounded by
\[
 p^{-1/2}\ind_{p^m\mid D(x_p)}
 +\ind_{p^{m+1}\mid D(x_p),\ p\mid D'(x_p)}. \tag{3.4}
\]
Indeed on $1+p^m v$ an additive coordinate is $v-p^m v^2/2\bmod p^{m+1}$.
A product has parameter $v+w+p^m vw$, and $2m\ge m+1$ proves
additivity. Differences are differences of arguments times units,
so the map is bijective and again the multiplier is a unit. A linear
factor relative to its initial value has parameter $t/(x_p+v_i)$.
Adding coordinates and subtracting for the denominator gives
$tD(x_p)+p^m t^2D'(x_p)/2$, including $m=1$. Summing $t=t_0+pz$
over $z$ forces the first congruence. A nonzero remaining quadratic
coefficient gives squared modulus $p$ over $t_0$ by differencing and
summing the linear phase. Otherwise the linear sum vanishes unless
the second congruence holds. The derivative condition makes this
second test invariant under the choice of lift.

Expand (3.4) over eligible primes and write $J$ for those where the
second term is chosen. Set
\[
 t_p=m+\ind_{p\in J},\quad S_J=\prod_{p\mid r_2}p^{t_p},\quad
 w_J=\prod_{\substack{p\ \mathrm{eligible}\\p\notin J}}p^{-1/2},
 \qquad w_J/S_J\le\sqrt2\,r_2^{-1/2}.
\]
First group by value modulo the small-prime part $S$ of $S_J$ by
(3.3), fixing lifts of just the small-prime bases to the required
precision and combining them by the Chinese remainder theorem.
Dropping the small-prime derivative tests enlarges the count.
Then expose the large-prime bases successively. In each existing
class apply Section 3.2 and split at precision $t_p$. The new base
is uniform conditional on all previous classes. Their masses sum to
at most one, so the conditional expected extra deletion at this step
is $O(p^{-c_1})$. If $P$ is the product of precision moduli so far
and $M_P$ the largest class mass, (3.1) gives
\[
 Pp^{t_p}M_{Pp^{t_p}}\le r^{o(1)}p^{m\eta}(PM_P+Pr^{-3}).
\]
Since $P\le r$, the additive errors total $O(r^{-2+o(1)})$ before
a factor at most $r^{o(1)}U^\eta\le r^{\eta/2+o(1)}$. Starting at
(3.3) gives largest terminal mass $\le r^{2\eta+o(1)}/S_J$.

Construct a fresh tree for each $J$ from the original mass including
multiplicities. Intersect the surviving lists for the $r^{o(1)}$
choices of $J$, requiring units at $r_2$. By a union bound the mass
$d(x)$ additionally deleted from unit tuples averages $O(r^{-c_4})$
for some $c_4>0$ since every extra deletion involved $p>r^{\rho_0}$.
Unit failures cost nothing in the character product. Intersection
only decreases unnormalized masses. A matching pair belongs to the
same terminal class for the relevant $J$, since the second test
ensures agreement at any fixed lift even where the derivative test
was dropped. Summing squares gives matching ordered-pair mass at most
the largest class mass.

At $r_1$ let $D_1$ be the product of primes where no residue among
the $2k$ entries occurs just once. Elsewhere a simple zero or pole
allows Section 2.B. Thus the normalized correlation on $r_1$ is
$\le r^{o(1)}\sqrt{D_1/r_1}$. Unrestricted pair mass with $D_1>r^\eta$
is $O(r^{-3})$. If one such prime exceeds $B$ every integer entry
is repeated, costing $O_k(B^{-k})$. Otherwise select $d\mid D_1$
in $[r^\eta,B]$ by taking a single prime there or multiplying to the
first crossing, using $2\eta<b$. Each $p\mid d$ allows $\le C_kp^k$
patterns, since there are at most $k$ distinct residues. The mass
is at most $C_k^{\omega(d)}d^k(2/d)^{2k}$. Sum over divisors of $r_1$
and use $k\rho_0>5$.

Let $T(z)$ be the expansion of $W(z)^k$ restricted to the intersection
at $z\bmod U$ with original masses. Then $|W(z)^k-T(z)|\le d(z\bmod U)$.
Membership is fixed on lifts and on the $r_1$ coordinate. Multiplying
local averages and using the pair bounds gives
\[
 \begin{aligned}
 r^{-1}\sum_{z\bmod r}|T(z)|^2
 &\ll r^{-3}+r^{\eta/2+o(1)}r_1^{-1/2}\sum_J w_J r^{2\eta}/S_J\\
 &\ll r^{-1/2+3\eta+o(1)} .
 \end{aligned}\tag{3.5}
\]
Thus the deleted mass depends only on the class modulo $U$, whereas
the second moment of the surviving character sum uses all lifts modulo $r$.

\subsection{Transfer to an interval}
Split into lengths $N$ between $\lceil r^{1/4+\eps}\rceil$ and twice
that number. Put $P=\lfloor Nr^{-2b}\rfloor$ and average translations
by $aj$, $1\le a\le P$, $(a,r)=1$, $1\le j\le B$. Inclusion-exclusion
gives $P'\ge Pr^{-o(1)}$ choices of $a$. Translation costs
$O(PB/N)=O(r^{-b})$ after normalization. Factoring out $\chi(a)$
leaves at most the average of $|W(n/a)|$ over $a,n$.

For $V\mid r$ let $v_V(z)$ count such pairs with $n\equiv az\bmod V$.
Then
\[
 \sum_{z\bmod V}v_V(z)^2\ll(1+PN/V)PN\log(2P).
\]
For fixed $a,a'$ the values $a'n-an'$ lie in an interval of length
at most $2PN$ regardless of its position. Each multiple of $V$ gives
at most $1+N(a,a')/\max(a,a')$ solutions by spacing. Sum using
$\sum_{i\le j}(i,j)/j\le\sum_{d\mid j}1$ and $P\le N$.

By Jensen the $k$th power of the average is at most the average of
$|W^k|$. For a function $F$ modulo $V$ the average of $|F(n/a)|$
is at most $\|v_V\|_2\|F\|_2/(P'N)$ by Cauchy, costing at most
$r^{o(1)}\sqrt{1+V/(PN)}$ against its root mean square. Only the
saving in (3.5) needs to absorb the power loss at $V=r$. For $d$ use
$V=U$, $d^2\le d$, $U\le\sqrt r\le PN$, giving
$O(r^{-c_4/2+o(1)})$. For $T$ use $V=r$ and (3.5), giving
$O(r^{o(1)}\sqrt{r^{1/2+3\eta}/(PN)})$. Since
$PN\asymp r^{1/2+6b}<r$ and $3\eta<6b$, a fixed $k$th root proves
Lemma~\ref{cancel}.

Thus every nonprincipal character modulo $q$ saves a power of
$Q=q^{3/4}$ on intervals of length $\ge Q^{1/3+\nu}$ for fixed
$\nu>0$. For primitive conductors $\ge q^{.1}$ apply the lemma with
slack, and below that use periodicity. On induction use inclusion-exclusion
over extra primes. Divisors $\le Q^{\nu/2}$ preserve slack and larger
ones cost $Q^{o(1)}(NQ^{-\nu/2}+1)$. For bounded inducing conductors
periodicity similarly suffices beyond $Q^\nu$.

\subsection{Explicit savings}
Take $j_0=\lceil2/\rho_0\rceil$, $D_0=2^{j_0+1}$,
$d_0=D_0(D_0+1)/2$, $C_0=\binom{2^{j_0}}2$ and $\xi=\rho_0/(100d_0)$.
In Section 3.3 take
\[
 g_0=\frac{\xi}{100(j_0+C_0+1)},\qquad c_2=g_0/2^{j_0+1},
 \qquad c_3=c_2/4.
\]
The two bad proportions are bounded by $r^{-\xi/(2j_0)+o(1)}$
and $r^{-\xi/C_0+o(1)}$, and the good complete averages by
$O(r^{-\rho_0/(3d_0)+2\xi+o(1)})$. These, the diagonal and the
incomplete errors save at least $g_0$ before differencing losses.
Take $k=\lceil6/\min(c_3,\rho_0)\rceil$. Since $L_*\le j_0$ we may
use $c_1=\eta/(2j_0)$ and $c_4=\rho_0c_1/2$. Hence we may take
\[
 c(\eps)=\min(b,c_4,6b-3\eta)/(10k).
\]
For $\eps\ge.01$ use the value at $.005$. These choices specify powers
only.

\section{Prime and sieve tests at one modulus}
Through Section 8 the sizes, heights and $\la$ of lists are bounded
independently of $q$. We use $A=200/87$ in the following assertion.
The estimates through Section 7 are independent of $A$.

To compare the packet sum with \cite[Theorem 1.2]{Zhao26}, write
each zero weight as $\exp(-a(1-\beta)\log q)$. Since $L=\tfrac34\log q$,
the coefficients in these units are
\[
 \begin{array}{lc}
 \toprule \text{Packet estimate}&a\\\midrule
 \text{Zhao}&10/3\\
 \text{Present complete coverage}&(3/4)(200/87)=50/29\\
 \text{Present partial coverage}&(3/4)(20/9)=5/3\\\bottomrule
 \end{array}
\]
Decreasing $a$ increases every zero weight, so Zhao's inequality
does not imply the required bound at either smaller coefficient.

\begin{proposition}\label{packets}
Let $q\to\infty$, $Q=q^{3/4}$ and $L=\log Q$. Suppose no nonprincipal
real character modulo $q$ has a real zero with $\la<c_0$ for fixed
$0<c_0\le .0001$. Take any sublist through fixed height $T$ with
$\la\le H_0$ and partition it into packets, keeping a character together.
Suppose every quotient conductor within a packet is at most fixed
$B_0$. For large $q$,
\[
 \sum_{\mathcal P}\left(\sum_{j\in\mathcal P}\exp(-A\la_j)\right)^2
 \le 1-c_0/4. \tag{4.1}
\]
\end{proposition}
The principal function has no such zeros for large $q$ by Section 2.1
and the isolated pole. The first row of Section 9.1 bounds the list
size. Its proof uses only the analytic estimates of Sections 2 and 3
and the sieve asymptotic (4.3), independently of (4.1).
No uniformity in $H_0,T,B_0,c_0$ is needed.

\subsection{Prime response and a moving shift}
For the weighted prime test see Heath-Brown \cite{HB92}. The packet
tests through Section 8 use bounded shifts and heights. We allow a
growing tilt separately in (4.2a) for Section 12.
Use base $\exp L$, $t_n=\log n/L$ and the measure
$\dd\nu=\sum_n\Lambda(n)\delta_{t_n}/(nL)$. Write
$F(z)=\int f(t)\exp(-zt)\dd t$. Initially take continuous nonnegative
compactly supported $f$, piecewise $C^2$ with bounded one-sided
derivatives, and $\Real F\ge0$ on $\Real z\ge0$. For bounded fixed
$h\ge0$, bounded $|\gamma|$ and nonprincipal $\chi\bmod q$ we have
\[
 \begin{aligned}
 &\int f(t)\exp(ht)\Real(\chi(n)n^{-\ii\gamma})\dd\nu\\
 &\qquad\le \frac{f(0)}6-\sum_j\Real F(\la_j-h+\ii(L\gamma-\mu_j))+\oo .
 \end{aligned}\tag{4.2}
\]
Retain any bounded number of occurrences on this character including
every one with $\la<h$ within one of $\gamma$. The upper error can
be taken nonnegative. The principal response is
$\Real F(-h+\ii L\gamma)+\oo$, and a nonprincipal bounded conductor
gives $\oo$. Deleting Euler factors at primes of a modulus $\exp(O(L))$
costs $\oo$ by splitting $\sum_{p\mid q}\log p/(p-1)$ at $L^2$.

We also need $r\le\exp(vL)$ for fixed $v>0$, $2+|\gamma|=\exp(o(L))$,
$0\le h=o(L)$. Put $m=\lfloor L\rfloor$ and let $R$ be $.612$ plus
$.010$ times the mean of $m$ independent uniform variables on $[0,1]$.
Use
\[
 f(t)=\E(R-t)_+,\qquad F(z)=\E\left[\frac Rz-\frac{1-\exp(-Rz)}{z^2}\right].
\]
The even extension averages autocorrelations of interval indicators,
whose Fourier transforms are squared moduli by Fubini. Multiplication
by $\exp(-\sigma|t|)$ preserves nonnegative transform by convolution
with $2\sigma/(\sigma^2+4\pi^2 v^2)$ for $\sigma>0$, directly by
inversion. Thus $\Real F\ge0$ on the closed right half-plane.
With the same retention rule the upper bound becomes
\[
 \eps_p\Real F(-h+\ii L\gamma)+\frac v8 f(0)
 -\sum_j\Real F((1-\beta_j)L-h+\ii(\gamma-\gamma_j)L)+\oo .
 \tag{4.2a}
\]
For the principal function $v$ can be arbitrarily small. Omitted
primes cost $\ll L^{-1}\sum_{p\mid q}(\log p)p^{-1+h/L}=\oo$ by
the same split. The geometric prime-power tails have bounded factors.

For both assertions set $s_0=1+1/L+\ii\gamma$, $Z(s)=(1+\ii\gamma-s)L$.
On $\Real s=1+2/L$ integrate $-\LL'/\LL(s)$ against
\[
 F(Z(s)-h)-\frac{f(0)}{1+Z(s)}
\]
with measure $\dd s/(2\pi\ii)$. This kernel transforms $f(t)\exp(ht)$
for $t\ge0$ and $f(0)\exp(-t)$ for $t<0$, with factor $\exp(-Z(s)t)$.
The latter half gives the negative rational term. Continuity at zero
gives quadratic vertical decay for each $L$, and inversion gives
the primitive prime sum before real parts.

Shift to $-1/2$. For $|s-s_0|\ge d$, $d>0$ fixed small, $\Real s\le1$,
the kernel is $O_d((1+h)/|1+Z(s)|^2)$. For fixed tests integrate by
parts twice. For moving tests use the displayed transform. When
$\Real Z\ge dL/4$ the final exponential is negligible. Otherwise
$|\Imag Z|\ge dL/2$ for large $L$. The uniform transform
$\int_0^1\exp(-(u+\ii w)t)\dd t$ has modulus uniformly below one for
$u\ge0$, $|w|\ge.005d$ by strict triangle inequality, continuity and
decay at infinity. Allowing $u\ge-.010h/m=-o(1)$ changes this by
$o(1)$. Taking the $m$th power dominates the factor $\exp(.612h)$.
This gives the claimed kernel bound also for growing tilt.

By Section 2 the new vertical integral costs $O((1+h)/L)=\oo$,
as does the sum over zeros outside the disk with a constant depending
on $d$, by summing the unit counts. A trivial zero at zero costs $\oo$.
Taking residues at $s_0$, the possible pole and the nearby zeros gives
\[
 \begin{aligned}
 &\eps_p\Real F(-h+\ii\gamma L)-\frac{f(0)}L\Real\frac{K'}K(s_0)\\
 &\hspace{12mm}
 -\sum_{|s_0-\rho|<d}\Real\left[F(Z(\rho)-h)-\frac{f(0)}{1+Z(\rho)}\right]
 +\oo .
 \end{aligned}
\]
The rational part of the pole combines with the derivative at $s_0$.
For bounded conductors and heights choose a zero-free disk by
Section 2.1. The pole-cleared derivative stays bounded, giving the
claimed evaluations for bounded tilt.

In a sufficiently thin fixed strip about one and at bounded distance
from $\gamma$ we have for fixed $\nu_1>0$
\[
 \log|K(\xi+\ii t)|\le(1-\xi)_+(\theta+\nu_1)L+o(L),
\]
where $\theta=1/3$ in (4.2) and $\theta=v/4$ in (4.2a).
For nonprincipal sources truncate at $\exp((\theta+\nu_1)L)$.
The initial segment costs the displayed power times a logarithm.
Up to $\exp((10+2v)L)$ the tails save a power by Section 3 and
partial summation since $2+|t|=\exp(o(L))$ and the strip may be
made sufficiently thin. Take $v=4/3$ in (4.2). Use periodicity for
very small conductors and the remaining infinite tail. For $\zeta$
sum against $\lfloor x\rfloor=x+O(1)$ after the same truncation,
retaining $N^{1-s}/(s-1)$ and multiplying by $s-1$.

Apply the disk formula of Section 2.D at $s_0$ with radius $R_0$
between two fixed small radii in the strip, avoiding zeros. In
$-\Real K'/K$ the boundary term is
\[
 -\frac1{\pi R_0}\int_0^{2\pi}\cos\alpha\,
   \log|K(s_0+R_0\exp(\ii\alpha))|\dd\alpha .
\]
The right half costs $O_{R_0}(\log L)$ by the Euler product and
$|s-1|\ge1/L$. On the left the strip estimate and integration of
$\cos^2\alpha$ give at most $(\theta+\nu_1)L/2+o(L)$. Each interior
zero subtracts $(1-|s_0-\rho|^2/R_0^2)\Real(1/(s_0-\rho))$.
Retain those within $d<R_0$, replacing the parenthesis by one at
cost $O((d/R_0)^2L)$ by the real kernel sum. The rational terms
cancel. Unselected inside transforms have favorable sign, and
boundedly many selected terms outside cost $\oo$. Send $L$ to infinity,
then $d$ and $\nu_1$ successively to zero. This proves both estimates.

The bounded estimates are uniform on compact parameter sets with
uniform piecewise derivative bounds. For $f(t)=\exp(-x^2t^2)$ at
bounded tilt, $x$ in a compact subset of $(0,\infty)$, or
$f(t)=\exp(-ct)$ at tilt zero, $c=5,6,8,10$, first multiply by
$(1-t/R_0)_+$. The untilted even extensions and the triangular
cutoff have nonnegative transforms, as does $\exp(-\sigma|t|)$.
For $h\le H$, $x\ge x_0>0$, the prime-sum error is at most
\[
 \sum_{j\ge0}\min(1,(j+1)/R_0)\exp(-x_0^2j^2+H(j+1))\nu([j,j+1]).
\]
The interval masses are uniformly bounded by Section 2.1, so this
tends to zero after $L\to\infty$, $R_0\to\infty$. Lebesgue measure
gives the same control for retained transforms uniformly in frequency
since $\la\ge0$. The exponential test has majorant $\exp(-cj)$.

\subsection{Sieve averages by transforms}
Let smooth real $H$ on $[0,\infty)$ be one through $u>0$, zero
after $u+y$, decreasing between. We may approximate a linear ramp in
derivative $L^2$ by moving endpoints slightly inward and convolving
with a smooth probability density of smaller support. Put
\[
 B(n)=\sum_{d\mid n}\mu_M(d)H(t_d),\qquad
 a_H=\sum_{d,e}\frac{\mu_M(d)\mu_M(e)H(t_d)H(t_e)}{[d,e]} .
\]
We claim
\[
 \begin{aligned}
 La_H&\longrightarrow \int H'(v)^2\dd v,\\
 \sum_{\exp(uL)<n\le\exp(wL)}B(n)^2/n
 &\longrightarrow\int_u^w(w-v)H'(v)^2\dd v\qquad(w>u).
 \end{aligned}\tag{4.3}
\]
Extend $H$ smoothly with compact support to $\R$ and invert on
$\Real z=1$ using $\widehat H(z)=\int_{\R} H(v)\exp(zv)\dd v$ with
kernel $\exp(-zt)\dd z/(2\pi\ii)$. For $s\ge0$ replace $[d,e]$
in $a_H$ by $[d,e]^{1+s/L}$. Inserting two inversions gives
\[
 \prod_p(1-p^{-1-(s+z)/L}-p^{-1-(s+w')/L}+p^{-1-(s+z+w')/L}).
\]
This is $\zeta(1+(s+z+w')/L)$ divided by
$\zeta(1+(s+z)/L)\zeta(1+(s+w')/L)$, times a bounded product tending
to one. Each correcting factor is $1+O(p^{-2})$ uniformly and tends
to one at fixed $p,z,w'$. Multiply by $L$. For $|z|+|w'|\le\sqrt L$
the Laurent expansion gives a polynomial majorant in the frequencies.
Outside this range absolute Euler bounds give $O_s(L^4)$ including
$L$, absorbed by rapid decay. The limiting multiplier is
\[
 \frac{(s+z)(s+w')}{s+z+w'}=s+\frac{zw'}{s+z+w'} .
\]
A Laplace integral for the last denominator gives inverse
$s+\int_0^\infty H'(v)^2\exp(-sv)\dd v$. At zero this proves the
first limit. For $s>0$ multiply the original modified sum by
$\zeta(1+s/L)$ and subtract the $n=1$ term. The resulting transforms
of $\sum_{n>1}B(n)^2\delta_{t_n}/n$ tend to those of density
$\int_0^t H'(v)^2\dd v$. Weight by $\exp(-t)$ and push to $[0,1]$
by $\exp(-t)$. Every nonnegative integer moment converges including
the total mass. Polynomial approximation gives weak convergence,
and the limit has no endpoint atoms. Since $B(n)=0$ for
$1<n\le\exp(uL)$ this proves (4.3). Translations of the same smooth
transition over compact positive ranges of $u$ are uniform by taking
convergent subsequences.

Direct counting gives
$\sum_{n\le N}B(n)^2=Na_H+O(\exp(2(u+y)L))$. For an initial cutoff
through $Q^x$ take $u$ small positive and $y=x-u$. After $L\to\infty$
send the smoothing width and $u$ to zero, so $La_H\to1/x$ in these
limits. For a linear transition from $Q^u$ to $Q^{u+y}$ the second
limit at $w\ge u+y$ becomes $1/2+(w-u-y)/y$. All sharp coefficients
below use successive limits.

For bounded coefficients put
\[
 Y(n)=\sum_j w_j\chi_j(n)n^{-\ii\gamma_j},\qquad
 Y_\chi(t)=\sum_{\chi_j=\chi}w_j\exp(-\ii\mu_jt).
\]
If $N/R^2\ge Q^{1/3+\nu_1}$ and $B$ is a divisor sum with coefficients
of modulus at most one supported on $d\le R$, then on every interval
in $(N,2N]$ for polynomial $N$,
\[
 \sum |B(n)|^2|Y(n)|^2\le
 \sum_\chi\sum |B(n)|^2|Y_\chi(t_n)|^2+O(NQ^{-c}).
\]
On multiples of $[d,e]$ the distinct-character terms vanish if
$([d,e],q)>1$ and otherwise save a power by Section 3 and partial
summation. Express short prefixes as differences of two long intervals
of length comparable to $N/[d,e]$ with threshold slack. The lcm sum
costs $O(\log^3(2R))$. Drop the unit restriction on each remaining
square before expansion. Bounded variation multipliers are allowed
by partial summation. For bounded distinct quotient conductors the
threshold becomes $Q^{\nu_1}$.

Put $\tau(t)=(t-1/3)_+/(2t)$, $\tau(0)=0$. For continuous compactly
supported $g\ge0$ we obtain
\[
 \int g\tau |Y|^2\dd\nu\le\sum_\chi\int g|Y_\chi|^2\dd t+\oo .
 \tag{4.4}
\]
On $u<t\le v$ with $u>1/3$ take $\eta'$ just below $(u-1/3)/2$ and
an initial cutoff through $Q^{\eta'}$. At the primes here $B=1$.
Proper prime powers have measure $\oo$ since
$\sum_p\log p/(p(p-1))<\infty$ and the normalization divides by $L$.
Majorize by the integer sum with weight $t_nB(n)^2/n$. The preceding
estimate removes distinct characters over dyadic intervals with
negligible total cost. For each remaining square direct counting and
(4.3) give $\int_u^v(t/\eta')|Y_\chi(t)|^2\dd t+\oo$. The derivative
of $t_n n^{-1-\ii(\gamma_j-\gamma_k)}$ is $O(n^{-2})$, so the
$O(Q^{2\eta'})$ error is negligible even for growing normalized
frequencies. Partition with the supremum of $g\tau$ on each piece.
Let $\eta'$ approach its endpoint and then decrease the mesh. The
coefficient tends uniformly to $g$ away from $1/3$. Section 2.1
controls the short interval there. Gaussian tails follow as above.

\section{Gaussian bounds with repeated occurrences}
The local budget bounds the sum of charges within one packet.
The global budget must cover all packets at once, so it must also
account for pairs of characters with large quotient conductor.
Write
\[
 J_x(z)=\int_0^\infty\exp(-x^2t^2-zt)\dd t,\qquad
 f_{x,h}(t)=\exp(-x^2t^2+ht).
\]
For $0<y\le x$, $u,s_0\ge0$ and real $v$,
\[
 \frac{\Real J_x(u+\ii v)}{J_x(u)}\ge \exp(-v^2/(4x^2))
 \ge\exp(-v^2/(4y^2))\ge\frac{\Real J_y(-s_0+\ii v)}{J_y(-s_0)} .
 \tag{5.1}
\]
Convolve the Gaussian transform with the symmetric Cauchy law of scale
$u$. Pairing translates introduces $\cosh(vw/(2x^2))\ge1$, giving the
first inequality. For the last use the first at $y$ and
\[
 \Real[J_y(-s_0+\ii v)+J_y(s_0+\ii v)]
 =\frac{\sqrt\pi}y\exp((s_0^2-v^2)/(4y^2))\cos(s_0v/(2y^2)).
\]

\subsection{Centering the sieve inequality}
Set $f=f_{x,h}$, $g=f_{y,a}$, $m\ge0$, $\kappa=1/6$ and
$\omega=\tau/(1-\tau)$. Define
\[
 \begin{aligned}
 I&=\int\frac{f^2}{g+m\omega f}\dd t,& D&=J_y(-a)+mJ_x(-h),\\
 R(t)&=J_x(t-h)-\kappa,&P&=-\int f\Real Y\dd\nu .
 \end{aligned}
\]
In (4.4) adjoin the principal character to replace $-Y$ by $-Y-b(t)$
on units. Other primes cost $\oo$. For real continuous $b$ use step
approximation, applying (4.4) on each piece with constant $b$ and
approximating indicators by continuous functions using Section 2.1
at endpoints. No tested character is principal, so the right side
gains $\int gb^2\dd t$. With $R'=-\Real Y$ use
\[
 |-Y-b|^2\ge2(v-b)R'+b^2-v^2 .
\]
Set $b=-\tau v/(1-\tau)$ and use Section 2.1 for terms independent
of $Y$. With continuous $p\ge0$ and real continuous $v$ we get
$\int p\omega(2vR'-v^2)\dd\nu\le\sum_\chi\int p|Y_\chi|^2\dd t+\oo$
first on compact ranges. Take $p=mf$ and add the integral of
$g(2vR'-v^2)\le g|Y|^2$. With $v=zf/(g+m\omega f)$ the left side
becomes $2zP-z^2I+\oo$. Optimize at the bounded scalar $z=P/I$,
using integrable majorants $f,g,f^2/g$ for truncation and quadratic
dependence for uniformity. This gives
\[
 P^2\le I\left[\int g|Y|^2\dd\nu+
 m\sum_\chi\int f|Y_\chi|^2\dd t\right]+\oo . \tag{5.2}
\]

All global rows, including auxiliary ones, have $0<x\le1.30$. The
sieve contributes only above $1/3$, so we can improve its diagonal
and off-diagonal bounds together. Define
\[
 H(t)=.95(1-3t)+.05\,\frac{\sinh(1-3t)}{\sinh 1}
 \quad(0\le t\le1/3)
\]
and zero elsewhere. Convexity of $\sinh$ on the positive axis and
$\exp(-x^2t^2)\ge1-x^2t^2$ give $0\le H\le(1-3t)_+\le f$.
Its mass is $.95/6+.05\tanh(1/2)/3>.166$.
Its cosine transform is at least this mass times $\exp(-v^2/(4x^2))$.
Indeed the second summand's transform divided by its mass is
\[
 \frac{9(\cosh1-\cos(v/3))}{(9+v^2)(\cosh1-1)}
 \ge\frac9{9+v^2}\ge\exp(-v^2/(4x^2))
\]
since $4x^2\le6.76$. For the first the ratio is
$(\sin(v/6)/(v/6))^2$. Through $|v|=6$ this is at least
$1-v^2/108$ by the cubic lower bound on $[0,1]$. This affine
function of $v^2$ dominates $\exp(-v^2/6.76)$ on $[0,36]$ by
convexity and the endpoint comparisons. Beyond $6$ the second
summand alone suffices since it has more than $.04$ of the mass,
$.04\cdot9/45>\exp(-36/6.76)$ and $(9+v^2)\exp(-v^2/6.76)$ decreases.

Repeat the addition with $p=m(f-H)$. Since $\omega H=0$, $P,I$ are
unchanged. The second integral in (5.2) now uses $f-H$. Its diagonal
coefficient is at most $J_x(-h)-.166$ and its cosine coefficient at
most this bound times $\exp(-v^2/(4x^2))$ by (5.1) and the preceding
calculation. Thus before quotient correction every global row uses
\[
 D=J_y(-a)+m(J_x(-h)-.166).
\]
Rows with $m=0$ need no width restriction for this step. We use
the same upper value of $D$ throughout each charge.

\subsection{Local and global charges}
Use nonnegative $w_j$. A star denotes ordered pairs of distinct
occurrences of the same character, including multiplicity. Set
\[
 b_{jk}=\exp(-(\mu_j-\mu_k)^2/(4x^2)),\qquad
 H'=\sum{}^* w_jw_k b_{jk},\quad M=\sum w_j^2,\quad U=\sum w_j .
\]
Initially suppose that no tested character has a zero with parameter
below $h$ within distance one of a tested ordinate on that character.
A packet contributing exactly one occurrence to the test may violate
this condition only if that occurrence is retained and is the sole
violation on its character. If the packet contributes further occurrences,
an earlier mark requires the loss estimates below. Indeed for
$\la_k<h$ the lower bound in (5.1) is unavailable at a different
frequency. Separately, for distinct characters in a global test require
no quotient zero below $a$ within one of the ordinate difference.
Locally quotients have bounded conductor.
Sections 5.6 and 5.7 relax these requirements. By (4.2) and (5.1),
\[
 P\ge\sum_j w_jR(\la_j)+\sum{}^*w_j J_x(\la_k-h)b_{jk}+\oo . \tag{5.3}
\]
In (5.2) a diagonal and a starred pair cost at most $ID$ and
$IDb_{jk}$ per coefficient product, by the principal evaluation and
(5.1). Distinct characters cost at most $I\kappa$ globally and $\oo$
within a packet. Upper bounds may replace $I,D$ since the original
bracket is nonnegative and $D$ bounds individual terms.

If $P^2\le c^2U^2+B(M+H')+\oo$, $B>0$, then
\[
 \sum_j\frac{((R(\la_j)_+)^2-c^2)_+}{B}\le1+\oo . \tag{5.4}
\]
Indeed take $w_j=(R(\la_j)-c)_+$. Then $P\ge M+cU+H'+\oo$ since
$J_x(\la_k-h)\ge w_k$. Squaring gives
\[
 M(M+2cU-B)+(2M+2cU-B)H'+(H')^2\le\oo .
\]
A fixed positive excess of $M+2cU$ over $B$ forces $M$ bounded
away from zero by bounded list size, a contradiction. This proves
(5.4) since the numerator sums to $M+2cU$.

Locally take $y=x$, $a=h$, $m=0$, $c=0$, $B=J_x(-h)^2$. Thus
\[
 L_{x,h}(t)=\left(\frac{(J_x(t-h)-\kappa)_+}{J_x(-h)}\right)^2
\]
sums to at most $1+\oo$ on a packet. If all product conductors within
it tend to infinity, a further local weight at a valid global shift
$a$ is $M_{x,a}(t)=(2L_{x,a}(t)-\kappa/J_x(-a))_+$. Cauchy on the
real part uses $(\Real Y)^2=(|Y|^2+\Real Y^2)/2$. The first half
uses the local bound, the second uses (4.2) at the sum of heights.
Apply (5.4) with $c^2=J_x(-a)\kappa/2$, $B=J_x(-a)^2/2$.

\subsection{Marking each packet minimum}
For a global test take $D\ge\max(2\kappa,J_x(0))$,
$c^2=I\kappa$, $B=I(D-\kappa)$, $d=c^2/B$. In each included packet
mark one minimum indexed by $0$ and put $R_j=R(\la_j)$. Then
\[
 \sum_{\mathcal P}\left[
 \frac{((R_0)_+^2-c^2)_+}{B}
 +\sum_{j\ne0}\frac{((R_j+dR_0)_+^2-(1+d)^2c^2)_+}{B}
 \right]\le1+\oo . \tag{5.5}
\]
To exploit the saving on pairs involving the mark, let
$Q_0=2\sum_{\mathcal P} w_0\sum_{j\ne0}w_j$. We have
\[
 P^2\le c^2 U^2+BM-c^2Q_0+IDH'+\oo .
\]
The diagonal costs $IDM$, the starred part at most $IDH'$ and the
weight of distinct pairs outside packets is at most $U^2-M-Q_0$
even if marked pairs are starred. Within packets distinct characters
cost $\oo$. When $Bw_j\le J_x(\la_j-h)$ on all starred rows, (5.3),
$2P-1\le P^2$ and $2B\ge ID$ imply
\[
 2\sum w_jR_j-BM+c^2Q_0\le1+c^2U^2+\oo . \tag{5.6}
\]
Pass to limits with fixed labels and converging parameters. All
estimates apply for bounded data-dependent weights. For $0\le t\le c$
put
\[
 Bw_0=(R_0-t)_+,\qquad Bw_j=(R_j-t+c^2w_0)_+\quad(j\ne0).
\]
In packets contributing at least two occurrences to this uncorrected
test, $h\le\la_0$ gives $R_0\le J_x(0)-\kappa\le D-\kappa$,
so $c^2w_0\le\kappa$, proving the starred condition. The left side
of (5.6) minus $2tU$ equals $BM$, hence in the limit
$BM\le1-t^2/c^2+(cU-t/c)^2$.

There is $t<c$ with $c^2U(t)=t$. The difference $c^2 U(t)-t$ is nonnegative at zero. If $U(c)\ge1/c$, reduce the first weights proportionally to
sum $1/c$ with others zero if the first weights suffice. Otherwise
keep the first weights and reduce the rest proportionally to reach
that sum. By the defining positive parts the left side minus $2cU$
for the reduced weights is at least $BM>0$, whereas its upper bound
is $(1-cU)^2=0$. This proves existence by continuity. Divide by
$1-t^2/c^2$ at the chosen $t$. Completing a square gives for $v>0$
\[
 \frac{(R-vt)_+^2}{1-t^2/c^2}\ge ((R)_+^2-v^2c^2)_+ .
\]
Use $v=1$ on first weights and $v=1+d$ on the rest, since
$Bw_j\ge(R_j+dR_0-(1+d)t)_+$. This proves (5.5).

\subsection{Conditioning on designated occurrences}
Before the last square completion we have for a common $0\le t<c$
\[
 \sum_j (r_j-v_jt)_+^2/B\le 1-t^2/c^2, \tag{5.7}
\]
with $(r_j,v_j)=(R_j,1)$ on minima and $(R_j+dR_0,1+d)$ on the
others. Omitting a packet from $Q_0$ and its adjustment allows
$(R_j,1)$ throughout that packet. This does not require monotonicity
of adjusted charges.

For the local real-part test in Section 5.2 use $(R_j,1)$ throughout,
$B=J_x(-a)^2/2$ and $c^2=J_x(-a)\kappa/2$. The upper bound is
$c^2U^2+B(M+H')+\oo$. Again $2P-1\le P^2$ absorbs the starred cost
for $Bw_j\le J_x(\la_j-a)$. Taking $Bw_j=(R_j-t)_+$ gives (5.7)
by the same continuity argument. The value of $J_x(-a)$ in the
upper constants may be increased.

Suppose $r_j\ge v_jr$ on designated entries with $r>c$. Let
$k=\sum v_j^2$ there and set
\[
 \Delta=1-\frac{kr^2}{B+kc^2},\qquad m_0=\frac{krc^2}{B+kc^2},\qquad
 B'=B\Delta,\qquad (c')^2=\frac{c^2\Delta B}{B+kc^2}.
\]
Require $\Delta>0$. Remove those entries from (5.7). The remaining
sum with denominator $B$ is bounded by
\[
 1-t^2/c^2-k(r-t)^2/B=\Delta-(1/c^2+k/B)(t-m_0)^2 .
\]
Consequently the remaining entries satisfy
\[
 \sum_j\frac{((r_j-v_jm_0)_+^2-v_j^2 (c')^2)_+}{B'}\le1 . \tag{5.8}
\]
For $t\le m_0$ this is immediate. Otherwise apply the last square
completion with parameter $t-m_0$. At the vanishing endpoint all
adjusted terms vanish too. This includes $k=0$ with nothing removed.
Any lower enclosure of $r$ meeting the tests is valid. Compactness
gives each limiting bound with $\oo$ on the original sequence, since
the tests on fixed constants are strict.

\subsection{Packet estimates and three restricted tail weights}
Even when many entries precede the shift we have on the whole packet
\[
 \sum_j L_{2.10,4}(\la_j)\le11+\oo,\qquad
 \sum_j L_{2.35,5}(\la_j)\le440/9+\oo . \tag{5.9}
\]
When a single earlier occurrence has parameter $\le.05$ and all the
others have $\la_j\ge h$, the sum over the others is $\le6+\oo$ for
$(x,h)=(3.25,5.5)$ or $(3.7,7)$.

Put $D=J_x(-h)$. Test entries with $\la_j\ge h$ and positive $R_j$,
so $\la_j<h+6$ since $J_x(u)\le1/u$ for $u>0$. The loss on row $j$
is the sum of the negative parts of
$\Real J_x(\la_k-h+\ii(\mu_j-\mu_k))$ from earlier entries $k$ on
the same character with $\la_k<h$. Section 7 ensures completeness
for required earlier entries. Assign an earlier entry of parameter
$l$ the following weight $B(l)$.
\[
\begin{array}{cclcc}
\toprule x&h&B(l)&b&N\\\midrule
2.10&4& L_{1.37,0}(l)&1.6&11\\
2.35&5& .95 L_{1.10,0}(l)+.05 L_{2.10,4}(l)/11&4.3&440/9\\
3.25&5.5&1&1&6\\
3.70&7&1&1&6\\\bottomrule
\end{array}
\]
The earlier $B$ mass is $\le1+\oo$ by Section 5.2, the preceding row
or the singleton hypothesis. The routine \texttt{uniform} checks
\[
 (-\Real J_x(l-h+\ii v))_+
 \sqrt{(h+16+v^2/(h+10))\,4/15}\le bDB(l). \tag{5.10}
\]
At height $\gamma_k$, (4.2) with $\exp(-10t)$ and the absolute
prime bound give on that character
\[
 \sum_j\frac{10+\la_j}{(10+\la_j)^2+(\mu_j-\mu_k)^2}
 \le1/10+\kappa+\oo=4/15+\oo .
\]
The reciprocal kernel is at most $h+16+v^2/(h+10)$ on tested rows.
Hence the contribution of $k$ to the loss vector has Euclidean norm
$\le bDB(l)+\oo$. Sum by the triangle inequality. With
$w_j=(R_j-\mathrm{loss}_j)_+$, (5.3) with the losses gives
$P\ge M+H'+\oo$ and $P^2\le D^2(M+H')+\oo$. Thus the positive
response norm on these rows is at most $(1+b)D+\oo$. In the first
two cases the verifier checks
$L_{x,h}(l)\le(N-(1+b)^2)B(l)$ for $l\le h$, completing the four bounds.

For later use charge only the part at and above a threshold. Define
$U_{x,h}(t)=\ind_{t\ge h}L_{x,h}(t)$. The three successive choices
$U_i=U_{x,h}$ satisfy on a packet
\[
 \sum_j U_i(\la_j)\le N_i+\oo . \tag{5.10a}
\]
Here every term in $B$ is evaluated at $l$.
\[
\begin{array}{ccclcc}
\toprule i&x&h&B(l)&\beta&N_i\\\midrule
1&2.30&4& L_{1.25,0}&.90&4\\
2&2.65&5.5& .70L_{1.25,0}+.30U_1/4&1.50&7\\
3&3.20&6.8& .45L_{1.25,0}+.30U_1/4+.25U_2/7&3.20&20\\\bottomrule
\end{array}
\]
By induction the earlier $B$ mass is at most one in the limit.
Write $P_p(v)=p/(p^2+v^2)$, $v=\mu_j-\mu_k$ and
$E_{jk}=(-\Real J_x(l-h+\ii v))_+$, $l=\la_k<h$. With sums on
the same character, use $\exp(-8t)$ at $\gamma_j$ and $\exp(-6t)$
at $\gamma_k$, removing the respective self terms. For
$h\le\la_j<h+6$ we have
\[
 \begin{aligned}
 \sum_k P_{8+l}(v)&\le R+\oo,& R&=\kappa+1/8-1/(h+14),\\
 \sum_j P_{6+\la_j}(v)&\le C(l)+\oo,& C(l)&=\kappa+1/6-1/(6+l).
 \end{aligned}
\]
The verifier checks
\[
 RC(l) E_{jk}^2\le\beta^2 D^2 B(l)P_{8+l}(v)P_{6+\la_j}(v).
 \tag{5.10b}
\]
By Cauchy the squared loss on $j$ is at most
$(R+\oo)\sum_k E_{jk}^2/P_{8+l}(v)$. Substitute (5.10b) and sum
first on $j$ by the second estimate to get total $\le\beta^2D^2+\oo$.
The proof after (5.10) gives (5.10a) since $(1+\beta)^2\le N_i$
and there is no debit for earlier entries.

For (5.10b) on $[l_0,l_0+.05]$ use the upper endpoint for $C$ and
the decreasing parts of $B$. Include a restricted weight only if
the lower endpoint qualifies. Bound inverse kernels by
$l_0+.05+8+v^2/(l_0+8)$ and $h+12+v^2/(h+6)$ at the upper frequency
endpoint. Beyond $40$ use the squared rotation estimate of Section 8.4.
Each affine expression in $v^2$ divided by $(v-s)^2$ decreases for
$0\le s\le h$ and $v\ge40$. These are the tests in \texttt{tail\_norms}.

\subsection{Earlier zeros on quotient characters}
Here the loss from shifting past a zero of a quotient character
increases the upper bound $D$. Section 5.7 treats earlier zeros on
the tested characters themselves by reducing the lower responses.
Let $a$ be a lower bound on the enlarged list in Section 7.
Use a quotient shift $s'\in[a,h]$ in place of $a$ in $g,I$ and take
\[
 \begin{aligned}
 D&=J_y(-s')+m(J_x(-h)-.166)+P_y(s'),\\
 P_y(s')&\ge\sum_{\la_k<s'} c_y(s'-\la_k)
 \end{aligned} \tag{5.11}
\]
up to $\oo$, with multiplicities over the whole enlarged list.
For $u>0$ take the smaller of
\[
 J_y(-u)-J_y(0),\qquad
 \frac{J_y(0)}2\left(\frac{\exp(u^2/(4y^2 b))}{\sqrt{1-b}}-1\right)
 \quad(0<b<1).
\]
To justify the second let $E(t)=\exp(-y^2t^2)$, $F(t)=E(t)\exp(ut)$,
$H(t)=\exp(u^2/(4y^2b))\exp(-(1-b)y^2t^2)$. Completing the square
gives $E\le F\le H$ for $t\ge0$. For an upper bound on the negative
real transform subtract $(E+H)/2$ from $F$, since it has nonnegative
cosine transform. The remainder is bounded absolutely by
$p_k=(H-E)/2$. For the first choice subtract $E$ and take $p_k=F-E$.

For a quotient zero $k$ include all ordered pairs with quotient
$\chi_k$. Those farther than one from its ordinate can also be
retained, or added at cost $\oo$ by parts. Quotients within packets
have bounded conductor and supply no such zero. Multiplication by
$\chi_k$ permutes the ambient character group. At each $t$ extend
$Y_\chi$ by zero, group by character and apply Cauchy to the two
permuted vectors. The common phase has modulus one. Thus the cost is
at most $\sum_\chi\int p_k(t)|Y_\chi(t)|^2\dd t$. The diagonal
coefficient is $\int p_k=c_y(u)$ and the cosine coefficient at $v$
is at most $c_y(u)\exp(-v^2/(4x^2))$. For $H-E$ the normalized
transform of $H$ is smaller than that of $E$ because of its smaller
width parameter. For $F-E$ use (5.1) and subtract the exact transform
of $E$. This proves (5.11) with the same starred-pair bound, paying
each earlier zero once.

Use zero if $s'=a$. For $a<s'\le t_0$, the floor for further
occurrences, take one copy of the bound at $s'-a$ in type R and two
in the conjugate types. Otherwise use the auxiliary row in
\texttt{PEN} at the largest $a'\le a$ among $.100,.250,.400,.550$.
Both shifts are $a'$, with the given widths and multiplier and no
marking or removal. By (5.5) with $Q_0$ omitted, the first charges
sum to at most $1+\oo$. For each $[t,t+.005]$ between $a'$ and $s'$
divide the upper cost at $s'-t$ by a positive lower charge at $t+.005$.
Use the maximum ratio for $P_y(s')$. Both costs with $b$ fixed increase
in $u$, so a single $b$ at the left endpoint suffices. The auxiliary
row uses no quotient allowance. For $v=u/y$ take $b=2v/(v+R)$ with
$R$ the square root of $8+v^2$ rounded strictly up to the next
multiple of $10^{-8}$ by integer square root. Use an upper exponential,
lower $\sqrt{1-b}$ and upper $J_y(0)$. No optimality of $b$ is needed.

\subsection{Simultaneous shifts on the tested characters}
Let $l$ be the left endpoint of a packet minimum bin, in multiples
of $.001$. Use the following local parameters.
\[
\begin{array}{lccccc}
\toprule l&X_0&\delta&c&m_1&\rho\\\midrule
{[}.150,.450)&1.70&1&.60&.966&\text{no loss}\\
{[}.400,.850)&1.85&1&.60&.966&\text{no loss}\\
{[}.550,1.550)&X(l)&.45&.60&.961&.40\\
{[}1.550,2.800)&X(l)&.25&.60&.961&.28\\
{[}2.800,4.100)&2.80&.25&.60&.961&.55\\\bottomrule
\end{array}
\]
Here $X(l)=\min(2.75,\max(1.80,1.80+.05\lfloor(l-.75)/.10\rfloor))$,
so its first step runs from $.550$ to $.850$. Put $\rho=.35$ where
the loss vanishes. Set $h_0=l+\delta$ and
\[
 \begin{aligned}
 R_0(t)&=J_{X_0}(t-h_0)-\kappa,& F(t)&=\exp(-X_0^2t^2+h_0t),\\
 G(t)&=F(t)-c\exp(-X_0^2t^2-8t),&
 D_0&=\int G,\quad I_0=\int F^2/G,\\
 B_0(v)&=D_0^{-1}\int G(t)\cos(vt)\dd t .
 \end{aligned}
\]
By (5.1), $B_0(v)\le\exp(-v^2/(4X_0^2))$. Set $\zeta_j=0$ on
loss-free rows. Otherwise for $\la_j\le4.1$ consider global tests
with $l<h\le\min(l+.9,4)$ and $x=1.10,1.15,\ldots,1.30$. Define
\[
 \begin{aligned}
 E_x(u,v)&=[.60J_x(-u)\exp(-v^2/(4x^2))-\Real J_x(-u+\ii v)]_+,\\
 .35\zeta_j&=\max_{h,x}\frac1{h-l}
  \sum_{\substack{k\ne j,\ \chi_k=\chi_j\\\la_k<h}}
 E_x(h-\la_k,\mu_j-\mu_k).
 \end{aligned}
\]
Use zero for an empty maximum and above $4.1$. The local weight is
\[
 L^*(t,\zeta)=
 \frac{m_1R_0(t)_+[R_0(t)_++(.35/\rho)\zeta R_0(l)]}{J_{X_0}(-h_0)^2}.
\]
We claim
\begin{align}
 0&\le\zeta_j\le1.5+\oo, \tag{5.12}\\
 \sum_j L^*(\la_j,\zeta_j)&\le1+\oo. \tag{5.13}
\end{align}
In limiting inequalities clip the loss at $1.5$. The routine
\texttt{balance}, with enclosures in Section 8.4, gives a common
even $K(v)\ge0$, constant on cells of width $.05$ for $0\le v<40$
and $1.04/v^2$ thereafter. For $0<u\le.9$ and the global widths,
\[
 \begin{aligned}
 E_x(u,v)&\le uK(v),\qquad K(v)\le.203,\\
 K(v)(p+v^2/p)(1/6+1/5-1/9.2)&\le.525\qquad(5.55\le p\le9).
 \end{aligned}\tag{5.14}
\]
All rows have $m_1I_0D_0\le J_{X_0}(-h_0)^2$. On loss rows,
for $-\delta\le u\le.9-\delta$,
\[
 2\Real J_{X_0}(u+\ii v)-(J_{X_0}(u)-\kappa)B_0(v)
 \ge K(v)R_0(l)/\rho . \tag{5.15}
\]
Use lower bound zero on $-\delta\le u\le0$ for loss-free rows.
The tested responses $J_{X_0}(u)-\kappa$ are positive.

At $\gamma_j$ apply (4.2) with $\exp(-5t)$, removing the self term
$\ge1/9.1\ge1/9.2$. In each sum defining $\zeta_j$ the remaining
sum of $p/(p^2+v^2)$ with $p=5+\la_k$ is at most
$1/6+1/5-1/9.2+\oo$. Use $h-\la_k\le h-l$ in (5.14) to get
$.35\zeta_j\le.525+\oo$, proving (5.12).

Locally take $w_j=R_0(\la_j)_+$ on the packet. Apply (4.2) to
$P=-\int F\Real Y\dd\nu$ and Cauchy with $G>0$. In $\int G|Y|^2\dd\nu$
distinct characters cost $\oo$ since quotients have bounded conductor.
Equal characters give the ordinary cosine transform. Apply Section 4.1
to the Gaussians separately, observing that the bounded-conductor
contour argument also works at tilt $-8$. Section 2.1 gives the
Cauchy factor $I_0$ by truncation. Combining
$P^2\le I_0\int G|Y|^2\dd\nu+\oo$ and
$2P-I_0D_0\le P^2/(I_0D_0)$ yields
\[
 \sum w_j^2+\sum{}^*w_j
 [2\Real J_{X_0}(\la_k-h_0+\ii v)-w_kB_0(v)]\le I_0D_0+\oo .
\]
Use positive weights in the star sum. Every compulsory earlier zero
has positive weight and is included by Section 7. For $\la_k\ge h_0$
the bracket is nonnegative by (5.1), and below use (5.15) or its
zero version. Every $k$ in a maximizing sum lies in the range of
(5.15), even above $h_0$. Their total on row $j$ is at least
$(.35/\rho)w_j\zeta_j R_0(l)$ by (5.14). Drop the other brackets
and multiply by $m_1/J_{X_0}(-h_0)^2$ to get (5.13).

Return to the global $B,c^2,d$ of Section 5.3, with the improvements
of Sections 5.1 and 5.6. When an earlier mark and further occurrences
are tested together, we correct the starred terms in (5.3) by charging
the shortfall to the response on each affected row.
For an eligible $h>l$ use on the packet
through $4.1$
\[
 R'_j=R(\la_j)-.35(h-l)\zeta_j. \tag{5.16}
\]
Include all occurrences below $h$ on each tested character. One may
omit the packet from $Q_0$, using $(R'_j,1)$ in (5.7), or retain it
when $d\le.20$ and $dR(l)\le\kappa$. In the latter case use
$(R'_0,1)$ on the first mark and $(R'_j+dR'_0,1+d)$ on the rest.
The adjustment may use a lower bound on $R'_0$.

Indeed repeat (5.6) with actual starred transforms in the lower
bound. After reserving $c^2U^2$ the upper coefficient on a star in
the first case is at most $IDb_{jk}-c^2\le Bb_{jk}$, and in the
second at most $IDb_{jk}$. Use the weights of Section 5.3 with $R'$
and only the indicated adjustment. Then $Bw_k\le J_x(\la_k-h)$
because $c^2w_0\le dR(l)_+\le\kappa$ in the adjusted case. This
persists under proportional reductions. Half the upper starred
cost per $w_j$ is at most $.60J_x(\la_k-h)b_{jk}$ since $ID/B=1+d$
in the second case. For $\la_k\ge h$ use (5.1), and otherwise the
shortfall is bounded by $E_x(h-\la_k,v)$, even for $w_k=0$.
The lost response is at most $.35(h-l)\zeta_j$. The proof of (5.7)
requires no ordering after adjustment since
$Bw_j\ge(R'_j+dR'_0-(1+d)t)_+$ follows from $Bw_0=(R'_0-t)_+$.
This also permits (5.8) when conditioning on other packets.

When the second option's tests hold, a gap gives two useful variants.
With one earlier mark and all others at least $h$, the mark loses
nothing and every other entry can be charged $.203(h-l)$ instead of
$.35(h-l)\zeta_j$. One may remove the mark by (5.8) with its full
response. With two marks and all others at least $h$, include just
the marks, charging each $.203(h-l)$. In both cases at most one
different earlier occurrence needs payment on any tested row by
(5.14), without a local loss variable.

\section{Averaging divisor identities before Cauchy's inequality}
The length of a moving window and the range of its starting points
will give the two sides of a transform rectangle. Averaging the
identities first lets the range of starts serve as the transition
interval, saving the extra support length $z_0$ of the earlier
detector in Section 14.1. The bounds here apply to arbitrary bounded
sublists of the stated scope, independently of (4.1).

Take $b=1/3$ globally or $b=0$ in one packet. Put
$c=1/3+x$, $r=c+y$, $k=2(b+2x+r)$, $0<y<c$.
For a piecewise constant probability density $w$ on $[0,y]$ set
\[
 \begin{aligned}
 I(t)&=[\max(0,t-c),\min(y,t)],\quad W(t)=|I(t)|,\qquad 0<t<r,\\
 E&=\int_0^r\exp(m(t-r))\frac{\int_{I(t)}w(v)^2\dd v}{W(t)}\dd t .
 \end{aligned}
\]
Use one-sided limits at the endpoints. The following rows give upper
bounds $E_+$ and the six successive density numerators on equal
segments, with denominator $100y$.
\[
\begin{array}{ccccclc}
\toprule &b&x&y&m&\text{Numerators}&E_+\\\midrule
 Z&1/3&.037&.176&3.5&120,\ 133,\ 123,\ 103,\ 78,\ 43&6.767\\
 V&0&.018&.084&4.5&119,\ 123,\ 115,\ 102,\ 85,\ 56&25.129\\\bottomrule
\end{array}
\]
For each row $j$ choose a lower bound $h_j$ for parameters on that
character in the enlargement of Section 7. For real $p$ define
\[
 \begin{aligned}
 B_d^h(p)&=\kappa\int_0^{2d}\exp(-(p+h)v)\dd v
 +\int_0^d\int_u^{2d-u}\exp(-pv-h(v-u))\dd v\dd u,\\
 D^h(l)&=\frac{x\exp(-kl)}{E_+\sqrt{B_c^h(l-m)B_y^h(l-m)}} .
 \end{aligned}\tag{6.0}
\]
Denote these weights by $Z^h,V^h$ respectively, omitting the
superscript for shift zero. We prove
\[
 \sum_j D^{h_j}(\la_j)\le1+\oo . \tag{6.1}
\]

\subsection{A finite collection of windows}
Fix small $\eps>0$, divide $[0,y]$ into $N$ equal intervals of length
$\eta$ with $6\mid N$, and take $w_v=w(v+)$ at each left endpoint.
Put $b_0=b+2x+\eps$. Use an initial divisor cutoff $\Theta$ through
$Q^x$ as in Section 4.2 and $\Psi_v$ with smooth transition on
$[b_0+v,b_0+v+\eta]$ in log coordinates. Let
$U_v=Q^{b_0+v}$, $Y_v=Q^{b_0+v+\eta+c+\eps}$. Then
\[
 \sum_{U_v<n\le Y_v}\Psi_v(n)\Theta(n)\chi_j(n)n^{-\rho_j}=-1+\oo .
\]
Expand the two divisor sums with $d\le Q^{b_0+v+\eta}$, $e\le Q^x$.
For $a'=[d,e]$ the series on multiples of $a'$ vanishes by convergence
of the nonprincipal series at its zero, also after induction. The
tail beyond $Y_v$ saves a power times $1/a'$ by Section 3 since
$Y_v/a'\ge Q^{1/3+\eps}$. Use partial summation through $Q^{10}$
and periodicity thereafter. Lcm reciprocals sum to $O(\log^3 Q)$.
Both weights equal one at $1$ and $\Psi_v$ vanishes on $1<n\le U_v$.

Multiply by $\eta w_v$ and sum over $v$. At $t=t_n-b_0$ put
\[
 \begin{gathered}
 \mathcal A(t)=\{v:v<t\le v+\eta+c+\eps\},\qquad W_N(t)=\eta\#\mathcal A(t),\\
 P(n)=\sum_{v\in\mathcal A(t)}\eta w_v\Psi_v(n).
 \end{gathered}
\]
Sum the identities with bounded nonnegative coefficients $a_j$.
Applying Cauchy to this single sum produces the two factors
\[
 \begin{aligned}
 &\sum_{W_N>0}\frac{P(n)^2}{n}\frac{\exp(m(t-r))}{W_N(t)},\\
 &\sum_n\frac{\Theta(n)^2}{n}W_N(t)\exp(-m(t-r))
 \left|\sum_j a_j\chi_j(n)n^{1-\rho_j}\right|^2 .
 \end{aligned}
\]
Keep all cutoffs fixed as $Q\to\infty$. On each interval of constancy
of $\mathcal A(t)$, (4.3) applies to the first factor. For a linear
combination of smooth cutoffs the limiting density at $t_n>0$ is
the integral up to $t_n$ of the squared combined derivative, since
the $n=1$ term in the transform proof is the squared sum of the
coefficients. Equivalently polarize (4.3) using the half sum of
two cutoffs equal to one near zero. Distinct transition derivatives
have disjoint interiors. Thus their cross terms vanish in the limit
on each interval separately. Step approximation permits the exponential
multiplier. Remove smoothing in derivative norm at fixed $N$.
A unit ramp has integrated squared slope $1/\eta$, so an active piece
contributes at most $\eta w_v^2$ to the density. The resulting upper
bound is
\[
 \int_{W_N>0}\exp(m(t-r))
 \frac{\sum_{v\in\mathcal A(t)}\eta w_v^2}{W_N(t)}\dd t .
\]
The quotient is at most $\max w_v^2$ even on the end windows. Send
$\eps\downarrow0$ and then $N\to\infty$. Dominated convergence gives
$E$ without an error estimate uniform in the ramp width.

In the second factor distinct characters cost $\oo$ on each fixed
piece by Section 4.2, since the lower length divided by $Q^{2x}$
is at least $Q^{b+\eps}$. On each same-character square discard
coprimality before expanding and use the initial cutoff estimate.
The dyadic variation of a bounded imaginary power is uniformly
bounded. Write $i\sim j$ for equality of characters, including $i=j$,
and $Z_{ij}=\la_i+\la_j+\ii(\mu_j-\mu_i)$. In the limiting kernel
the expression, before taking moduli of the separate terms, has
the form
\[
 \frac1x\sum_{i\sim j}a_i a_j\exp(b_0Z_{ij})
 \int_0^r W(t)\exp(-m(t-r))\exp(tZ_{ij})\dd t .
\]
Indeed $W_N$ extended by zero tends in integral norm to $W$ in the
successive limits. The factor $\exp(tZ_{ij})$ has bounded modulus
on the support even when its frequency grows. Retain $b_0$ in the
exterior phase and take absolute values before replacing $b_0$ by
$b+2x$ in the modulus. This argument works along every sequence of
bounded lists and bounded coefficients.

The function $W$ is the convolution of interval indicators of lengths
$c,y$, symmetric about $r/2$. With $D_d(z)=\int_0^d\exp(-tz)\dd t$,
reflection gives the integral as
$\exp(rZ_{ij})D_c(Z_{ij}-m)D_y(Z_{ij}-m)$. Consequently
\[
 \begin{aligned}
 \left(\sum_j a_j\right)^2
 &\le\frac{E_+}x\sum_{i\sim j}a_i a_j\exp(k(\la_i+\la_j)/2)\\
 &\qquad{}\times |D_c(Z_{ij}-m)D_y(Z_{ij}-m)|+\oo .
 \end{aligned}\tag{6.2}
\]

\subsection{A row estimate for either sign of the displacement}
On row $j$ put $p=\la_j-m$, $a=p+h$ with $h=h_j$. Either can be
negative. Both signs of $p$ occur even at $t=4.2$, where $p=-.3$
for $V$ and $p=.7$ for $Z$. For every $a\in\R$ take
\[
 f(v)=\frac{\sinh(a(d-v))}{a}\quad(0\le v\le d)
\]
and zero thereafter, using $d-v$ on the interval for $a=0$.
This is nonnegative for both signs. Its transform satisfies
\[
 \Real F(\ii u)=\frac{\cosh(ad)-\cos(du)}{a^2+u^2}
 =\frac{\exp(ad)}2|D_d(a+\ii u)|^2
\]
by direct integration and continuity at zero. On $\Real z\ge0$,
\[
 \Real F(z)\ge\exp(ad)|D_d(a+z)|^2/2 .
\]
Indeed for each $|\xi|=1$ subtract the real part of
$\xi\exp(ad)D_d(a+z)^2/2$, then apply the minimum principle on
expanding right semicircles. Both transforms decay there by parts.
Maximize over $\xi$ at the given point. In particular (4.2) applies.
At $\gamma_j$ with shift $h$ the prime sum is bounded below by
$-F(-h)+\oo$ by Section 2.1. There is no earlier violation, and
$a+\la_i-h=\la_j+\la_i-m$. Hence
\[
 \sum_{i\sim j}|D_d(Z_{ij}-m)|^2
 \le2\exp(-ad)[\kappa f(0)+F(-h)]+\oo=B_d^h(p)+\oo .
\]
The last equality follows from
$2\exp(-ad)f(u)=\int_u^{2d-u}\exp(-av)\dd v$.
All test parameters vary over compact sets for the bounded lists.

Apply $2uv\le u^2+v^2$ in (6.2) to the two weighted exponentials,
then Cauchy on each row and the bound just proved. Symmetry gives
$\sum_j a_j^2/D^{h_j}(\la_j)+\oo$ as an upper bound. Taking
$a_j=D^{h_j}(\la_j)$ gives (6.1).

The rates are $2861/1500$ for $Z$ and $707/750$ for $V$. By (6.0)
both $B$ functions decrease in $p,h$ and the absolute log derivative
in $p$ is at most $2d$. Thus each detector decreases with $l$ at
fixed $h$ since $k\ge c+y$. For $A\ge20/9$ both
$\exp(-Al)/V^h(l)$ and $\exp(-2Al)/(V^h(l)Z^h(l))$ decrease, since
$A>707/750$ and $2A>707/750+2861/1500$. Raising the floors can only
decrease these ratios.

\subsection{Exact evaluation}
The average of the squared density in $E$ is a prefix average on
$[0,y]$, the full average on $[y,c]$, and a suffix average on
$[c,c+y]$. On a segment of constant endpoint slope it is a quotient
of affine functions with denominator of one sign, so its maximum
is at an endpoint. Divide each end section into $600$ equal pieces.
Take the larger endpoint average and integrate the exponential with
outward rounding, including the middle interval. In billionths the
upper sums lie between $6766376005$ and $6766376006$ for $Z$, and
$25128326140$ and $25128326141$ for $V$. Only the upper caps
$6.767$ and $25.129$ enter the weights.

The first term of $B_d^h(p)$ is $D_d(2a)/3$. The second is
\[
 \frac{D_d(p)-\exp(-pd)D_d(p+2h)}{a}.
\]
At $a=0$ its limit is $2(\exp(hd)-1-hd)/h^2$ for $h>0$, and $d^2$
otherwise. The routine \texttt{r\_B} encloses both signs of every
denominator and uses $D_d(0)=d$. Upper $B$ values and upward integer
square roots give lower charges.

\section{The first occurrences}
Along a sequence violating (4.1) enlarge the list to all occurrences
with $\la\le H_0+20+2\log(1/c_0)$ and $|\gamma|\le T'$ for some
bounded $T'\ge\max(T,2)$ with the same width empty in
$T'<|\gamma|\le10T'$. Indeed the first row of Section 9.1 at base
$q$ covers conductors $\le q$ and $1+|\gamma|\le q^{.01}$, with
$(1-\beta)\log q=4\la/3$. It bounds the count in this width by a
constant independent of $q$. Any fixed number of successive disjoint
factor-ten annuli fits eventually, so taking more than this constant
suffices. The enlargement contains every relevant shift violation on tested
characters and on products, quotients and powers through the fifth,
since these are characters modulo $q$. The principal function gives
no entries.

Pass to a subsequence with fixed list size, character identifications
and conjugation labels. Each pairwise quotient conductor may be
assumed bounded or tending to infinity. Bounded quotient is an
equivalence relation by the product conductor inequality. For this
grouping and the role of conjugation see \cite[\S 2]{PintzII}. Merging
accordingly can only increase the sum of squares. A packet either
equals its conjugate and has all product conductors bounded, or is
disjoint from its conjugate and has all product conductors tending
to infinity. The represented conductors tend to infinity by
nonvanishing on the line one at bounded heights.

Let $\alpha$ be the smallest parameter. For $\alpha\ge.650$ use type
H. Otherwise choose a leading occurrence. A real zero of a real
character gives type R. In all other cases take the occurrence and
its conjugate, with distinct labels or ordinates. They lie in separate
packets in type A and together in type T. A further copy always
counts as another occurrence.

\subsection{Lower bounds for conjugate types}
We show $\alpha>.286$ in A and $\alpha>.448$ in T. On units let
$z=\chi(n)n^{-\ii\gamma}$ for the leader and use
\[
 \left|\sum_j v_j z^j\right|^2=c_0+\sum_{i\ge1}c_i\Real(z^i),\quad
 c_0=\sum_j v_j^2,\qquad c_i=2\sum_jv_jv_{j+i}.
\]
Here $c_0$ is a polynomial coefficient unrelated to the real-zero
cutoff. Take $v=(214,503,634,503,214)$, $x=.635$ for A, and
$v=(149,391,570,570,391,149)$, $x=.910$ for T. Use Gaussian width
$x$ and shift $\alpha$, writing $J=J_x(0)$, $D=J_x(-\alpha)$ and
$E_i=\exp(-(iL\gamma)^2/(4x^2))$ with integer $i$. Nonprincipal
terms cost at most $\kappa$ each before their coefficients. In T
even powers have bounded conductor, so a nonprincipal even power
costs $\oo$. The linear term subtracts $J$. At the proposed upper
endpoints and hence below, the verifier checks
\[
 c_1J>c_0D+\kappa\sum_{i\in I}c_i ,
\]
where $I$ comprises all positive indices in A and odd indices in T.

A principal positive power $i$ costs at most $DE_i$ by (5.1).
In A only $3,4$ are possible since $\chi^2$ has unbounded conductor.
In T odd powers have unbounded conductor since $\chi^2$ has bounded
conductor, leaving $2,4$. The neighboring powers $i-1,i+1$ have
characters $\bar\chi,\chi$, respectively. Retain the conjugate and
original zeros there, subtracting $JE_i$ times their coefficients.
Use zero for a missing coefficient. The verifier checks
$(c_{i-1}+c_{i+1})J>c_iD$. When $2$ is principal the linear term
uses the additional conjugate zero, distinct since $\gamma\ne0$.
If both $2,4$ are principal, the two occurrences in the cubic are
distinct for the same reason. The resulting negative upper bound
contradicts nonnegativity.

\subsection{Comparison with a further occurrence}
Let $\psi,\gamma'$ give a further occurrence of parameter $h$ after
the chosen one in R or two in A or T. Set $w=\psi(n)n^{-\ii\gamma'}$
and test $(1+\Real z)(1+\Real w)$ at width $x$ and shift $\alpha$.
The mixed terms are half each of $\Real(zw)$ and $\Real(z\bar w)$.
With $D=J_x(-\alpha)$ and $J=J_x(0)$ we obtain
\[
 0\le D+c-J-J_x(h-\alpha)+\oo . \tag{7.0}
\]
Here $c=1/2$ always suffices, $5/12$ suffices in either leading
packet of A, and $1/3$ in the leading packet of T or R. Each separate
term costs $\kappa$ and subtracts its occurrence. In local A one
mixed character has bounded conductor and locally in T or R both do.

If $\psi=\chi$ or $\bar\chi$, a principal mixed term at frequency
$\gamma'-\gamma$ or $\gamma'+\gamma$ costs at most half $D$ times
the corresponding Gaussian factor. The $w$ test sees the original
or conjugate occurrence with coefficient $J$ times that factor.
These occurrences are additional to the chosen further one by
multiplicity. If both relations hold for a conjugate pair the two
are also distinct from each other. In the conjugate-pair application
$\alpha\le.650$, $x\ge.900$ and $D<2J$ by scaling at the worst
ratio. In R with $\psi=\chi$ both principal terms coincide. Here
the $w$ test sees the leader and the $z$ test sees the further
occurrence with response at least $J_x(h-\alpha)$ times the Gaussian
factor by (5.1). If $D\le J+J_x(h-\alpha)$ this pays the full cost.
Otherwise (7.0) holds directly. This includes equal heights and
exhausts coincidences after induction. The integral for
$J_x(-\alpha)-J_x(h-\alpha)$ is increasing in $\alpha,h$. Thus a
strict negative upper bound at $b,h_0$ excludes $\alpha\le b,h\le h_0$.

\subsection{A second comparison for type R}
For the real leader $\chi_1$ let $h$ be the least remaining parameter
globally or in its packet for a local comparison. Test
$(1+\chi_1)(1+\Real w)$ at shift $h$ for the minimizing occurrence,
using any test from Section 4.1 with $f(0)=1$. Write
$D=F(-h)-F(\alpha-h)$. For $\psi\ne\chi_1$ we get
\[
 0\le D+1/2-F(0)+\oo , \tag{7.1}
\]
using $1/3$ in place of $1/2$ locally. Indeed $\psi,\chi_1\psi$
are nonprincipal and neither equals $\chi_1$. Globally there are
no earlier violations there. Locally the product has bounded conductor
and only $\psi$ needs the local floor. For $\psi=\chi_1$ the translated
principal term and translated leader together cost at most $D$ by
the triangle inequality applied to their nonnegative integrand
difference. Thus
\[
 0\le2D+1/3-F(0)+\oo . \tag{7.2}
\]
This counts a second copy at the same ordinate. Since $D$ increases
with $h,\alpha$, (7.2) at the local floor excludes both cases locally.
Then (7.1) at a smaller or equal global floor suffices globally. Local
exclusion by (7.0) works equally well for this step.

\subsection{Degree-four comparison}
For a minimum with a distinct conjugate use $z,w$ as above, $\alpha$
the minimum and $H$ a proposed upper bound on the further parameter.
Use a global minimum except that a self-conjugate packet can use
its own minimum in the local comparison. For $c>0$, $d\ge0$ put
$N=1+2c^2+2d^2$ and use on units
\[
 \frac{(1+\Real w)|1+c(z+\bar z)+d(z^2+\bar z^2)|^2}{N}
 =(1+\Real w)\left(1+\sum_{i=1}^4p_i\Real z^i\right),
\]
where $(p_1,p_2,p_3,p_4)=(4c(1+d),2c^2+4d,4cd,2d^2)/N$.
These are the normalized autocorrelations of $(d,c,1,c,d)$, allowing
$d=0$. Take shift $\alpha$ and width $x$. For $J=J_x(0)$,
$D=J_x(-\alpha)$ require
\[
 p_1D<2J,\qquad p_iD<p_{i-1}J\quad(2\le i\le4,\ p_i>0). \tag{7.3}
\]
Then for a further parameter at most $H$,
\[
 0\le D+K/6-p_1J-J_x(H-\alpha)+\oo . \tag{7.4}
\]
With $O=p_1+p_3$, $E=p_2+p_4$ the constants are
\[
 \begin{array}{ccc}
 \toprule\text{Type}&\text{Global}&\text{Local}\\\midrule
 A&1+2O+2E&1+2O+2E-p_1/2\\
 T&1+2O+E&1+O+E\\\bottomrule
 \end{array}
\]
Local means the further occurrence is in either leading packet.
Each mixed $\Real(wz^i)$ for either sign has coefficient $p_{|i|}/2$.
Allow each nonconstant term its coefficient times $\kappa$, saving
the pure even powers in T, all odd mixed powers in local T and at
least one mixed power of index $\pm1$ in local A. These characters
have bounded conductor. The plain $w,z$ terms subtract the designated
responses. In local T all characters used have bounded conductor
or lie in the packet since $\chi^2$ has bounded conductor. Thus the
packet minimum controls every shift violation there. Local A still
uses the global minimum.

For a principal term of scaled frequency $v$ keep the same factor
$\exp(-v^2/(4x^2))$ on both sides, bounding its response by $D$
times that factor by (5.1). Account for each such term as follows.
\begin{itemize}
\item For a pure principal power $i\ge2$ retain the conjugate occurrence
in the power $i-1$, at distance $|i\mu|$. This pays by (7.3).
For $i=2$ this is an additional linear occurrence since $\chi$ is
real and $\gamma\ne0$.
\item For principal $wz^i$, $|i|=1$, retain the original or conjugate
occurrence in $w$ at distance $|L\gamma'+i\mu|$. The two signs use
different occurrences when both are needed, additional to the chosen
$w$ even for multiplicity. Use the first inequality of (7.3).
\item For principal $wz^i$, $|i|\ge2$, use $wz^{i-\operatorname{sgn}(i)}$
with character $\chi^{-\operatorname{sgn}(i)}$. It sees the occurrence
at $-\operatorname{sgn}(i)\gamma$ at distance $|L\gamma'+i\mu|$.
Use the remaining inequalities of (7.3).
\end{itemize}
Paying terms in the first and third rules are nonprincipal and
indexed injectively in each rule. Distinct terms are tested separately
even when induction identifies their characters. Each extra occurrence
has parameter $\alpha$ and (5.1) gives the stated response. It suffices
to test (7.3) and strict negativity in (7.4) at $\alpha=b$ by
monotonicity of $D-J_x(H-\alpha)$.

For two nonleading comparisons take $d=0$, global floor $a$, and
a minimum in $[l,r]$ with a distinct conjugate occurrence, either
in the same packet or in its conjugate packet. Take either minimum
for $z$, shift $a$, $j=J_x(r-a)$, $D=J_x(-a)$. By (5.1) the same
compensations work with $j$ in place of $J$ for these occurrences.

First take a global R leader in $[a,b]$ for $w$, $j'=J_x(b-a)$.
Neither mixed power of index $\pm1$ is principal since the packets
differ. The pure square is nonprincipal for disjoint conjugate
packets. In a self-conjugate packet it has bounded conductor and
if principal is paid by the additional conjugate occurrence in the
linear term, distinct since the ordinate is then nonzero. Principal
mixed powers of index $\pm2$ are paid by the corresponding mixed
powers of index $\pm1$. Thus the case is excluded by
\[
 p_2D<p_1j,\qquad D+(1+2p_1+vp_2)/6<p_1j+j', \tag{7.5}
\]
where $v=1$ for a self-conjugate packet and $2$ otherwise.

Second, in a packet disjoint from its conjugate take for $w$ any
further occurrence in the packet, distinct with multiplicities.
At least one mixed index $\pm1$ has bounded conductor. The local A
accounting in (7.4) gives exclusion through $H$ when
\[
 p_2D<p_1j,\quad p_1D<2j,\quad
 D+(1+1.5p_1+2p_2)/6<p_1j+J_x(H-a). \tag{7.6}
\]
Both comparisons use only the global floor $a$ for powers and products.

\section{From packet weights to the strict inequality}
In this section $f(t)=\exp(-At)$. We take $A=20/9$ for the small
real case. All resulting upper bounds hold also at $200/87$ by
monotonicity. The small parameters require a separate proof since
the margin tends to zero with $\alpha$.

\subsection{Small real parameters}
For $c_0\le\alpha\le.0001$ let $D_1=\log(1/\alpha)>9.21$.
The remaining parameters are at least $.94D_1$ globally and $1.3D_1$
in the first packet. Indeed in (7.1) use the triangle $(1-t/r)_+$
with $r=1.035$, and for the local version and (7.2) take $r=.73$.
At the proposed $h=gD_1$,
\[
 D\le\alpha\int_0^r t(1-t/r)\exp(ht)\dd t
 \le\frac{\exp(-(1-gr)D_1)}{(gD_1)^2}
\]
by $t(1-t/r)\le r-t$. Since $gr<1$ the bounds at $9.21$ give strict
contradictions, with $F(0)=r/2$. Use the least remaining parameter
of the first packet locally to establish the stronger floor first,
thus covering the global same-character case. The shifts stay bounded
since $c_0$ is fixed.

Remove the leader and let $s_i$ be the remaining sums of $f$ in each
packet with packet one leading. Put $t=.94D_1$. Use unshifted $V$
in the first packet since the leader remains a zero of its character.
Elsewhere use floor $t$ in both detectors, omitting packet one. By
(6.1) and weighted Cauchy,
\[
 s_1\le y+\oo,\quad y=\frac{f(1.3D_1)}{V(1.3D_1)},\qquad
 \sum_{i\ne1}s_i^2\le z+\oo,\quad z=\frac{f(t)^2}{V^t(t)Z^t(t)} .
\]
Indeed in each other packet use $V^t$ on the first side of Cauchy
and sum the second sides against $Z^t$ using the decreasing ratio.
Both $y/\alpha$ and $z/\alpha$ decrease with $D_1$, since
$1.3(A-707/750)>1$ and $.94(2A-707/750-2861/1500)>1$.
At $9.21$ reduce arguments to $11.97$ and $8.65$. The routine
\texttt{tiny} checks $(2y+z)/\alpha+2A^2\cdot.0001<2A-1$ with
these endpoint majorants. Thus $y/\alpha<(2A-1)/2<2$. It follows
that $2f(\alpha)+y\le2$ by
$\exp(-A\alpha)\le1-A\alpha+A^2\alpha^2/2$. The same quadratic
bound at $2A\alpha$ gives total
\[
 (f(\alpha)+s_1)^2+\sum_{i\ne1}s_i^2
 \le1-2A\alpha+2A^2\alpha^2+2y+z+\oo\le1-\alpha+\oo .
\]

For $.0001\le\alpha\le.015$ start at $1$ in units of $.0001$ and
use consecutive upper endpoints
\[
 \begin{gathered}
 2,3,4,6,8,11,15,21,26,30,36,42,48,54,60,\\
 68,76,84,90,98,106,113,120,126,132,138,144,150 .
 \end{gathered}
\]
Write $[a,b]$ in actual parameters. At $b$ obtain global and local
floors $t,h$ in thousandths by (7.1) at width $1.510$ and (7.2) at
$2.300$. Search below $12$ and check the strict tests at the chosen
points, with $h\ge t\ge3$ and $h\ge5.5$. Put
\[
 \begin{aligned}
 P(v)&=\begin{cases}
 .8V(v)+.2L_{3.70,7}(v)/6&h\ge7,\\
 .4V(v)+.6L_{3.25,5.5}(v)/6&h<7,
 \end{cases}\\
 Q_1(v)&=.33V^t(v)+.67L_{3.5,t}(v).
 \end{aligned}
\]
Only the leader precedes the indicated first-packet shift, and its
parameter is at most $.015$. Thus $P$ has budget one on the remainder
by Section 5.5. Elsewhere $t$ is a valid shift throughout. Up to
$\oo$ we have
\[
 \begin{aligned}
 s_1&\le y=\min\left(\frac{f(h)}{V(h)},\sup_{v\ge h}\frac{f(v)}{P(v)}\right),\\
 \sum_{i\ne1}s_i^2&\le z=\min\left(\frac{f(t)^2}{V^t(t)Z^t(t)},
 \sup_{v\ge t}\frac{f(v)^2}{Z^t(v)Q_1(v)}\right).
 \end{aligned}
\]
Cells of width at most $.01$ through $14$ and detector-only tails
give $(f(a)+y)^2+z<1-a/2$ in \texttt{tiny}. This proves (4.1)
throughout the small real cases.

\subsection{The remaining records}
Each header in \texttt{CERT} starts with type, $a,b$, global and
local floors $t_0,t_1$, minimum-bin width and a search mesh. These
six numerical fields are in thousandths. Next come the allowance
$b_0$, reserved field $w=0$ and coefficient $z$ of $Z$, in billionths.
Two triples give $x$ in thousandths and $c,d$ in hundredths for the
global and local comparisons of Section 7.4 where applicable.
Each following Gaussian row gives $h,x,y$ in thousandths, an integer
multiplier $m$, a conditioning code, the coefficient in billionths
and quotient shift $s'$ in thousandths.

For example, the R record on $[.578,.584]$ places the first further
occurrence at or above $.579$ globally and $1.129$ in the leading
packet. Its minimum bins have width $.003$. The allowance is
$.157778527$ and the coefficient of $Z$ is $.013801921$. The $47$
Gaussian rows cost $.828219580$ in total, giving $.999800028$.
The same record will illustrate why total cost alone does not settle
the question of coverage at the smaller $A$.

Outside H the minimum $\alpha$ is in $[a,b]$. Further occurrences
have parameter $\ge t_0$, and in either leading packet $\ge t_1$.
Check consecutive coverage through $.650$. In A and T the header
triples verify (7.3)--(7.4). In R use (7.0) at
$x=1,1.05,\ldots,1.50$ or (7.2) at $1.20,1.25,\ldots,2.50$ for
the local floor. The global floor is $a$ or follows from (7.1)
at $.90,.95,\ldots,1.55$. In H every parameter is at least $.650$.
Strict exclusions persist for large $q$, and at common endpoints
we can pass to a subsequence of fixed choices.

A mark designates an occurrence in $[l,r]$. Write $n$ for the number
of marks in the packet and $t_*$ for the lower bound for the remaining
entries. The following rules allow ties and multiplicities.
\begin{itemize}
\item Mark one minimum in a leading R or A packet and both selected
occurrences in a leading T packet. Use $[a,b]$ and $t_*=t_1$.
\item In every other packet with minimum below $4.1$ use consecutive
bins from $t_0$ with the header width, cutting the last at $4.1$.
For $r>.805$ mark one minimum and set $t_*=l$.
\item For $r\le.805$ in a self-conjugate packet mark a real minimum
of a real character if present. Take $t_*=l$ or a larger floor by
(7.0) at $r$ with $x=1.450$, cost $1/3$, bisecting up to $2.000$.
All tested characters are in the packet or of bounded conductor.
The R compensation needs no restriction $D<2J$.
Otherwise mark the minimum and its conjugate. Take the first endpoint
$\ge r$ below and use its $x,c,d$ at the actual $r$.
\[
\begin{array}{ccccc}
\toprule\text{Endpoint}&\text{Reference}&x&c&d\\\midrule
.650&1.796&1.300&.64&.04\\
.700&1.680&1.330&.62&.03\\
.750&1.580&1.360&.64&.01\\
.800&1.490&1.420&.62&0\\
.805&1.411&1.420&.62&0\\\bottomrule
\end{array}
\]
Bisect in integer thousandths between $r$ and $2.400$, keeping a
lower endpoint giving strict contradiction in (7.4). The final
\texttt{poly} call checks (7.3) and (7.4) at $r,t_*$. The reference
column has no role in acceptance.
\item For $r\le.805$ in a packet disjoint from its conjugate, call
the case B and mark one minimum. Use $l$ or a larger floor by (7.6),
searching $x=.95,1,\ldots,1.20$, $c=.45,.50,.55,.60$ with upper
bisection endpoint $1.301$.
\item In R records one may first exclude a nonleading conjugate pair
with $r\le.805$ by (7.5), testing $x=.80,.85,\ldots,1.15$ and
$c=.45,.50,\ldots,.65$. Test the appropriate $v$ separately for B
and a self-conjugate pair.
\item Leave packets of minimum $\ge4.1$ unmarked with $n=0$,
$l=r=t_*=4.1$.
\end{itemize}

Apply Section 5.6 to every global Gaussian row. For $h\le l$ include
the packet with full responses. For $h>l$ call a shift eligible when
$h\le l+.9$, $h\le4$ and $x=1.10,1.15,\ldots,1.30$. It is adjustable
if $d\le.20$ and $dR(l)\le\kappa$ in the notation of Section 5.3.
Apply the following rules in order, independently in each packet.
\begin{enumerate}
\item For $n=1$, $h\le t_*$ and either a leading packet or an
ineligible shift, the mark alone can be tested at full response by
the singleton exception in (5.3). No other occurrence on its character
precedes $h$. Include the remainder through $4.1$ only for an eligible,
adjustable shift, using the gap rule of Section 5.7. The mark keeps
its full response and each further response is reduced by $.203(h-l)$.
\item For $n=2$, $h\le t_*$ and an eligible adjustable shift include
the two marks alone, reducing each response by $.203(h-l)$ even
when removing them by conditioning.
\item For one nonleading mark and an eligible shift include the packet
through $4.1$ using (5.16). For $h\le t_*$ the mark suffers no loss.
For $h>t_*$ use its individual loss. If the row is not adjustable
omit the packet from $Q_0$, using first charges throughout.
\item Otherwise omit the packet from this row.
\end{enumerate}
Use (5.8) with $(r_j,v_j)=(R'_j,1)$ on the first mark or throughout
a packet omitted from $Q_0$, where $R'_j$ includes any reduction.
Otherwise use $(R'_j+dR'_0,1+d)$ on the second mark and remainder.
Evaluate mark responses at $r$ with their indicated losses.
In the adjustment to a remainder entry in rule 3 take the mark loss
$.525\max(0,h-t_*)$. Indeed every different occurrence contributing
to that loss has $\la_k\ge t_*$ and (5.14) bounds their sum of $K$
by $.525+\oo$. This gives a valid lower response even when the mark's
own charge uses a different loss. We may discard remainder charges
above $4.1$. The rules account for every potentially negative transform
from a different earlier occurrence on a tested character.

Code zero uses $k=0$ in (5.8). Codes $1,2,3$ apply only to R,A,T
respectively. Remove the selected leaders with $k=1,2,1+(1+d)^2$
respectively, taking a lower enclosure of $R(b)$ reduced in T by
$.203\max(0,h-a)$. In T the second adjusted response is at least
$1+d$ times this bound. Inclusion of removed marks and the hypotheses
of (5.8) are checked. A removed mark receives zero from that row.
Conditioning removes its charge but leaves its contribution as an
earlier zero in the loss for any other tested occurrence on its character.

Multiply the charges by row coefficients. Add $z Z^{b'}(t)$ on every
occurrence with $b'=\lfloor10l\rfloor/10$. Evaluate mark charges at
the right endpoint, retaining their individual loss when needed.
Let $H$ be the charge on the marks plus $b_0$ in a leading R or T
packet, $b_0/2$ in each leading A packet, zero extra otherwise.
Let $G(t)$ be total charge on a remainder entry, with its loss
implicit. Summed over packets all $H$ and $G$ cost at most
$b_0+w+z$ plus the sum of row coefficients and $\oo$.

For a positive remainder weight $\ell$ of sum $\le u+\oo$ put
$p=n f(l)$. We need for all applicable losses
\[
 p^2\le H,\qquad
 \left(p+\frac{u f(t)}{\ell(t)}\right)^2
 \le H+\frac{uG(t)}{\ell(t)}\quad(t\ge t_*). \tag{8.1}
\]
Average the second inequality with masses $\ell(t)/u$, filling
unused probability at zero increment by the first. Convexity bounds
the squared packet sum by $H+\sum G(t)+\oo$. A rescaling by $1+\oo$
is harmless for bounded lists since the detector makes $\ell$ positive
on compact ranges. For an unmarked packet (8.1) reduces to
$\ell G\ge f^2$.

The local mixtures use
\[
 V_0=.18 V^{b'}+.12 L_{2.10,4}/11+.37 U_1/4+.23 U_2/7+.10 U_3/20 .
\]
The coefficients sum to one, giving budget one on the whole packet
by (5.9), (5.10a) and (6.1). Use the same floor $b'$ on marks and
remainder in global $Z^{b'}$. These shifts are valid on every character.
The $440/9$ estimate enters only the comparison in Section 14.

In leading packets take $u=1$. A hat on $L$ means division by
$1-nL(r)$, rounding the subtracted term down. Since the marks carry
at least that subtracted mass, the hatted weight has budget one
on the remainder. Write $M'$ for the local real-part charge after
removing one mark. Use $\ell=(1-g-j)\widehat L+gV_0+jM'$ with
\[
\begin{array}{llcl}
\toprule\text{Type}&L&g&j\\\midrule
 \mathrm R,\ l<.090& L_{1.20,l}&.50&0\\
 \mathrm R,\ .090\le l<.150& L_{1.20,l}&.17&0\\
 \mathrm R,\ l\ge.150& L^*\ \text{without loss}&.034&0\\
 \mathrm T&L^*\ \text{without loss}&.075&0\\
 \mathrm A&L^*\ \text{without loss}&.040&.230\ (l<.350),\ .100\ \text{otherwise}\\
 \bottomrule
\end{array}
\]
In leading $L^*$ use $X_0=1.70$ below $l=.440$ and $1.85$ thereafter,
$\delta=1,c=.60,m_1=.966$. In A take width $.850$ below $l=.430$
and $1.020$ thereafter for $M'$.

For two nonleading marks use $.973L^*+.027V_0$ without loss at
$X_0=1.85,\delta=1$. For an unmarked packet take
$.92L_{2.90,4.1}+.08V_0$. With one nonleading mark use the loss rows
of Section 5.7, hence $X_0=1.80$ for $r\le.805$. Except in B take
$(1-g)L^*+gV_0$ with $g=.024,.032,.045,.060$ on successive $l$
ranges split at $1.2,1.9,2.7$. In B take
$.835L^*+.025V_0+.140 M'$ with width $1.020$, using $M'$ on the
remainder only.

Both choices of $M'$ use the local real-part test with shift $a$
and remove one mark by (5.8) with $k=1$ at the lower response at
$r$. Product conductors tend to infinity and $a$ is valid on all
products. In nonleading packets set $u=1-n\ell(r)$ rounding the
subtraction down and omitting $M'$ on a B mark. Retain its own loss
when needed. Zero loss is a lower local weight when unused globally.
All weight terms decrease in the parameter at fixed loss except at
the three upward jumps of $U_i$. On any interval, including a mark
bin, evaluate decreasing factors at the right endpoint and include
$U_i$ only if the left endpoint reaches its threshold.

Summing (8.1) proves (4.1) once the finite tests below hold. In R
records with $a<.170$, including the closed right endpoint $.170$
of the last, use $A=20/9$ and monotonicity. All others use $200/87$.
The total in every record is less than $.99995$ before $\oo$, strictly
below $1-c_0/4$. Independent tests at $20/9$ for unmarked minima
at least $4.1$ or $4.2$ use the corresponding floor in both detectors
and $L_{2.90,\mathrm{floor}}$, spending only $.0145$ or $.0115$ on
$Z$ respectively. These additional tests use cells of width $.001$
through $14$ and detector-only tails. They add no costs to the records.

\subsection{Directed arithmetic and coverage of the continuum}
Schiavone's computational packet bounds \cite{Schiavone26} retain
Zhao's analytic inputs. Here the certificate combines the Gaussian
charges of Section 5 with the averaged detector of Section 6 and
verifies their joint coverage on intervals and loss rectangles.
The appendix gives the entire finite certificate. A floating-point
linear program adding violated constraints served to find candidates.
Verification uses integer and rational bounds alone. The search mesh
plays no role in proving coverage. We describe the outward rounding
at scale $S=10^{42}$.

\paragraph{Elementary functions.}
For $|t|\le512$ evaluate $\exp(t/2^{14})$ through order $18$, bounding
the error by twice term $19$ in absolute value since the argument
has modulus $\le1/32$. Square fourteen times. For quadrature round
the exponent in the required direction on the grid $2^{-19}$ and
combine a multiple of $4096$ steps with a nonnegative remainder by
directed products. Twice $\arctan(1/5)$ has tangent $5/12$ and four
times has tangent $120/119$. Subtracting $\arctan(1/239)$ gives
tangent one at an angle in $(0,\pi/2)$. Thus
$\pi=16\arctan(1/5)-4\arctan(1/239)$. Integrate the finite geometric
series for $1/(1+t^2)$ to enclose each arctangent by the alternating
sums of $60$ and $61$ terms. Integer square roots enclose $\sqrt\pi$.

For $0\le u\le9$ at hundredths, integrate the Taylor polynomials of
orders $281,280$ for $\exp(-ut)$ against $\exp(-t^2)$. The remainder
signs are fixed. Term magnitudes satisfy $2jT_j=u^2T_{j-2}$ by parts.
For interpolation from $u$ down by $v<.01$ the moments $A_j$ of
$t^j/j!$ against $\exp(-t^2-ut)$ obey
$2A_1=1-uA_0$, $2jA_j=A_{j-2}-uA_{j-1}$ for $j\ge2$. The degree-five
interpolant has nonnegative error $\le2v^6/720$ since $u-v\ge0$
and the sixth half-line Gaussian moment is less than two. Use
$J_1(-u)=\sqrt\pi\exp(u^2/4)-J_1(u)$ and
$J_x(z)=J_1(z/x)/x$. Positive-argument local weights outside the
interpolation range may be weakened to zero.

\paragraph{Quadrature.}
Write $F=f_{x,h}$, $R=g/F$, $P=F/(R+m\omega)$ with quotient tilt
$s'$. To the right of $1/3$ on $[u,v]$, $(\log P)''\ge-K$ for
\[
 K=7+\tfrac14\max(4v,4+1/(u-1/3))^2 .
\]
Indeed the log second derivative of the denominator is the weighted
mean of the two log second derivatives plus the weighted variance
of their slopes. The mean is at most $2x^2$, the slope of $\log R$
lies between $-4$ and $3.38v$, and that of $\log\omega$ between zero
and $1/(u-1/3)$. Use $x\le1.30$, $s'\le h\le4$ and variance at most
a quarter of the squared slope difference. On the left $K=7$
suffices. The grid checks $K(v-u)^2/8\le1/9000$ with an integer
upper bound. Convexity after adding $Kt^2/2$ bounds $\log P$ by its
chord plus $1/9000$. Weighted arithmetic-geometric mean bounds the
integral by $9000/8999$ times the upper trapezoid. In the gap of
length $24/(3\cdot2^{25})$ just right of $1/3$ use
$P\le\exp(8\cdot.34)<16$. After $10$ bound the exponent of
$\exp(-(2x^2-y^2)t^2+(2h-s')t)$ by its tangent of negative slope
there and integrate. For $m=0,x=y$ use $J_x(s'-2h)$ directly.

\paragraph{Rounding the charges.}
Keep upper $I,D$ fixed throughout, including in $d$. In \texttt{Test}
the response is recorded at scale $6S$ and the integer field
\texttt{d} equals $(6D-1)S$. Initially $6\,\texttt{B}=36S^2B$,
$\texttt{C2}=36S^2c^2$. For (5.8) round \texttt{offset} upward in
units $1/(6S)$ and the new squared constants upward at their
respective scales. The adjustment uses the original $d$. For the
local real-part test \texttt{fresh}, $36S^2B=18(SD)^2$,
$36S^2c^2=3S(SD)$ at fixed upper $D$. Round the subtraction
$(c')^2/B'=c^2/(B+c^2)$ upward. Its denominator for the squared response
is the ceiling of $36S^2B\Delta$. The last field of each \texttt{PEN}
row is a reference value only. The penalty is recomputed from (5.11)
without using that value. The routine \texttt{new\_det}
uses upper $B$ values and square roots from Section 6.3 for lower
charges. The separate \texttt{strong\_det} enters only the comparison.

\paragraph{Interval test.}
On a cell use lower bounds $e,g$ on $\ell,G$ at the right endpoint
with the threshold convention above, and upper $f$ from the left.
Test
\[
 (pe+uf)^2\le (He+ug)e.
\]
Together with $p^2\le H$ this suffices by convexity of
$(p+yf)^2-yg$ on $0\le y\le u/e$. First split at $4,4.1,5.5,6.8$
when above the lower endpoint. Bisect on failure, allowing a remaining
width $.001$ to be tested in eight rational subintervals of width
$.000125$. Thus a successful return covers through $14$. Drop global
Gaussian remainder charges on cells ending beyond $4.1$. From $14$
retain only the $V$ portion locally and ignore $G$ for marked packets,
retaining just the global detector otherwise. The ratios in Section 6
decrease. All normalizing positivity tests are checked. Early exits
discard only nonnegative charges, including adjustment charges already
zero at a lower parameter.

The certificate contains $64$ auxiliary rows and $117$ records with
$4{,}320$ Gaussian rows.
The maximum record cost is
\[
 \frac{999{,}800{,}028}{1{,}000{,}000{,}000}<1 .
\]
For the $14$ R records through $.170$ the maximum at $20/9$ is
$999800002/1000000000=.999800002$, attained on $[.015,.018]$. The six disjoint
sublists can be checked in any order. The counts are $99{,}869$
packet ranges, $14{,}732{,}080$ interval tests including subdivisions
and $58{,}502{,}463$ rectangle tests. The cost in billionths is
$b_0+w+z+\sum_j w_j^{\mathrm{Gaussian}}$, where the header gives
the allowance $b_0$, the reserved field $w=0$ and the coefficient
$z$ of $Z$. The sum runs over the Gaussian rows of the record.
\begin{center}
\small
\begin{tabular}{crrrl}
\toprule
Type&Records&Rows&Maximum&Attaining intervals\\\midrule
H&1&41&999800023&minimum $\ge.650$\\
A&26&1058&999800026&$[.545,.560]$\\
T&28&1086&999800023&$[.451,.454]$\\
R&62&2135&999800028&$[.460,.470]$, $[.476,.482]$, $[.578,.584]$\\
\bottomrule
\end{tabular}
\end{center}

The separate \texttt{lift\_examples} checks $3{,}860$ cases of
Section 3.4 at $5^2,5^3,5^5,7^3$. It compares the exact phase on
the lifts with the linear or quadratic expression and computes its
squared norm as a polynomial at a primitive root of unity. At order
$p^j$ the coefficients of the difference from the claimed norm are
constant on each class modulo $p^{j-1}$, sufficient since the powers
in each class sum to zero. The routine \texttt{precision\_examples}
compares coefficient tests against independent value and derivative
evaluations on $28{,}260$ pairs. These include the degenerate case of
no final-digit cancellation. The uniform estimates of Section 3
require the analytic proof given there.

\subsection{Loss variables and complex transforms}
In a higher-shift packet the mark and any subsequent entry may have
different losses $\zeta_0,\zeta$. Test them independently. The
adjustment to a remainder charge already uses the worst admissible
mark loss and thus is independent of $\zeta_0$.

\paragraph{Mark interpolation.}
At the marked endpoint $u$ is affine in $\zeta_0$ before rounding.
The value $H$ is a constant plus nonnegative multiples of
$((W-d\zeta_0)_+^2-c^2)_+$ with $d\ge0$. Lower $W$ and round the
loss per $1/512$ upward to get a convex lower function. Divide
$[0,1.5]$ into $48$ equal pieces if $.09\le a<.19$, and $16$
otherwise. Use a supporting line at each midpoint, zero where the
function vanishes. The widths in code units are $16$ or $48$, both
even. At positive midpoint response $y$ with $y^2>c^2$, the two
values before division are $y^2-c^2$ plus or minus $y$ times the
response decrease on the piece. Thus \texttt{polygons} gives lower
vertex values of $H$, taking the lower neighboring line at each
shared vertex. Interpolation stays below $H$. Interpolated upward
rounded vertices similarly bound $u$ above. At fixed $f,\ell,G$ the
difference of the two sides of (8.1) is convex in $u$ and affine
in $H$. Check the vertices and $u=0$ via $p^2\le H$. Thus a vertex
dominated by one with larger $u$ and smaller $H$ can be deleted.

\paragraph{Remainder interpolation.}
Use $f$ at the left endpoint in $t$ and $\ell,G$ at the right as
above. At fixed $t$ the local weight is affine in $z=512\zeta$
before downward rounding. The varying part of $G$ has a convex lower
function, a sum of terms $w((b-cz)_+^2-\mathrm{cut})_+/\mathrm{den}$
with response slopes rounded upward in magnitude per unit of $z$.
In adjusted charges multiply the slope by the integer field
\texttt{d} before squaring as in \texttt{extra}. At an integer
midpoint use the sum of supporting lines of active terms. Round the
midpoint value down. For the right endpoint round slope magnitudes
up, and for the left subtract the number of possible lines from that
sum of ceilings, clipping at zero. Both endpoint values are lower
bounds on the supporting line, so interpolation bounds $G$ below
even when an endpoint is negative. Downward rounded endpoints also
bound $\ell$ below by interpolation.

For lower values $e,g$ of $\ell,G$, multiply the second test of (8.1)
by $e$ and rearrange to obtain
\[
 (H-p^2)e+ug-2puf-u^2f^2/e\ge0 .
\]
At each mark vertex this is concave and increasing in positive $e$
and affine in $g$. Checking the ends of each supporting segment
therefore suffices. The algorithm tries dropping nonnegative charges,
then a tangent at zero, then recursively splits using midpoint
tangents. An unsuccessful enclosure forces subdivision or rejection.
This covers both continuous losses. The auxiliary tests in (5.11)
use the directed first charge without recursive quotient allowances.

\paragraph{Transport of the complex transform.}
Write $J=J_x$ and use evenness of its real part in $v$. The routine
\texttt{tr} computes $\Real J(u+\ii v)$ at steps $h=.05$ from $0$
to $40$ for $x\ge1.1$, $-2.2x\le u\le8$, $|u|\le8$ on the actual
grids. Start with the real enclosure. Integration by parts gives
$2x^2J'(z)=zJ(z)-1$. At $z=u+\ii v$ sum through order twelve using
\[
 T_0=J(z),\quad 2x^2T_1=\ii h(zT_0-1),\qquad
 2x^2 nT_n=\ii hzT_{n-1}-h^2T_{n-2}\quad(n\ge2).
\]
Round each component down. Since $|z|\le41$ and
$(h\cdot41+h^2)/(2\cdot1.1^2)<1$, induction bounds accumulated
rounding within the step by $2n$ units per term. The exact Taylor
remainder is at most
\[
 \frac{h^{13}\exp(2.42)}{13!}\int_0^\infty t^{13}\exp(-t^2/2)\dd t
 <10^{-20}
\]
by completing the square using $u\ge-2.2x$, $x\ge1.1$.
The integral equals $2^6\,6!$. In the full series an initial error
is multiplied by $\exp(((z+\ii h)^2-z^2)/(4x^2))$, of modulus at
most one. As a function of the complex increment on the circle of
radius $1/2$ this multiplier has modulus at most $\exp(9)$.
The omitted multiplier terms have sum in modulus at most
$\exp(9)(2h)^{13}/(1-2h)<10^{-8}$ by Cauchy's coefficient estimate.
Starting error is $<10^{-8}$. After at most $800$ steps the error
is bounded by
\[
 \frac{10^{-8}+800(10^{-20}+156/S)}{1-800\cdot10^{-8}}<10^{-7}
\]
using Bernoulli's inequality. The computation uses this or a larger
combined allowance.

\paragraph{Interpolation on finite frequency intervals.}
A pure second derivative in either coordinate is bounded by the
decreasing real second moment
\[
 M_x(u)=\frac{(2x^2+u^2)J_x(u)-u}{4x^4}
\]
from the differential equation. A second bound is
$6/(v+\min(u,0))^3$ when the denominator is positive. Rotate by
$-\pi/4$ in the derivative integral. The Gaussian has modulus one
on that ray and the quadratic moment of the remaining exponential
gives numerator $4\sqrt2$. The arc vanishes by Gaussian decay away
from the ray and exponential decay near it. These bounds give
\texttt{arm} and \texttt{err}. Linear interpolation on $[a,b]$ costs
at most $\sup|f''|(t-a)(b-t)/2$ by comparison with parabolas.
In two dimensions add the two errors by positivity of interpolation.

In \texttt{uniform} for Section 5.5 take the worst of four vertex
lower bounds minus the error on each $.05$ square, and the largest
frequency and smallest $B$ there. In the last two rows the earlier
range is just $[0,.05]$. Early real tests use opposite endpoints.
For $v\ge40$ rotate $J_x(-s+\ii v)-J_x(\ii v)$, $s=h-l$, using
$|\exp(st)-1|\le s|t|\exp(s\Real t)$ on the ray. This gives
$2s/(v-s)^2$, whose product with the square root in (5.10) decreases.
Use the upper $s$ and test at $40$.

For \texttt{balance} first bound the expression inside the positive
part of $E_x$ at $u=.05,.10,\ldots,.90$ on each frequency cell.
Use $\Real J_x(\ii v)/J_x(0)$ for the Gaussian factor. The two
second derivative bounds with their coefficients control interpolation
in $v$. Divide positive upper bounds by $u$ at the nodes. Between
nodes the negative part of the second derivative in $u$ is bounded
by that for $J$ alone, since the first term has nonnegative second
derivative. Take the larger divided endpoint bound plus interpolation
error divided by the lower $u$. On the first cell the undivided
expression at zero is nonpositive and after division the cost is
at most $.05$ times the second derivative bound divided by two.
Maximizing over widths and cells gives the table for $K$. For the
second test of (5.14) use convexity of $p+v^2/p$ in $p$ and its
increase in $v\ge0$.

For (5.15) subdivide $l$ at steps $.05$ with width fixed per piece,
changing it at boundaries as prescribed. Bound $B_0$ above using the
four vertices in $l,v$ for the first Gaussian and two in $v$ for
the subtracted one, with interpolation errors. Divide by lower or
upper $D_0$ according to sign, obtaining $A_0$. For
$u=-\delta,-\delta+.05,\ldots,u_{\max}$ with $u_{\max}=.9-\delta$
or zero, bound $2\Real J_{X_0}(u+\ii v)-(J_{X_0}(u)-\kappa)A_0$
below at both frequency endpoints. Positivity of the coefficient
before subtraction is checked. Interpolation costs at most $.05^2/8$
times four times the real-part second derivative bound at the left
endpoints plus $.05^2|A_0|M_{X_0}(-\delta)/8$. This accounts for two
coordinates in the first term and one in the second, for either sign
of $A_0$. For the local integrals the geometric expansion is
\[
 I_0=\sum_{n\ge0}c^nJ_{X_0}(n(8+h_0)-h_0).
\]
For $n\ge25$ use $J\le1$ and sum the tail. At large positive $t$
use $J_{X_0}(t)\le1/t$. Test $I_0D_0$ at every allowed thousandth,
including loss-free rows.

\paragraph{Unbounded frequencies.}
For $v\ge40$ and the real $u$ in use, rotation gives
\[
 \left|J_x(u+\ii v)-J_x(\ii v)-
 \left(\frac1{u+\ii v}-\frac1{\ii v}\right)\right|
 \le\frac{24|u|x^2}{(v+\min(u,0))^4}.
\]
On the rotated ray remove the Gaussian using
$|\exp(-x^2t^2)-1|\le x^2|t|^2$. Bound the other difference by
$|u||t|\exp(\max(0,-u)\Real t)$. The cubic moment gives $24$.
For (5.14) the residual Gaussian after division by $u$ is bounded
by $\exp(-v^2/(4x^2))$. Indeed $.60[J_x(-u)-J_x(0)]\le u$ by the
derivative formula, $x\ge1.10$ and
$.60(1+.9J_x(-.9))/(2x^2)\le1$ using $J_x(-.9)\le2J_x(0)$. Thus
\[
 E_x(u,v)/u\le v^{-2}+24x^2/(v-.9)^4+\exp(-v^2/(4x^2))
 \le1.04/v^2 .
\]
After multiplication by $v^2$ the maximum upper bound is at $40$.
Now $1.04/1600<.203$ and
$1.04(9/1600+1/5.55)(1/6+1/5-1/9.2)<.525$ give (5.14).

For $h_0\in[p,q]$ the same rotation bounds $-v^2D_0B_0(v)$ below by
\[
 \begin{aligned}
 &\frac p{1+(q/40)^2}+\frac{8c}{1+(8/40)^2}\\
 &\quad-24X_0^2\left(\frac{q\cdot40^2}{(40-q)^4}
                   +\frac{8c}{40^2}\right)
       -40^2J_{X_0}(0)\exp(-400/X_0^2).
 \end{aligned}
\]
Use the lower endpoint in the first numerator, upper in its denominator,
and enlarge the Gaussian coefficient $1-c$ to one. The result is
positive throughout the required intervals. For $u\ge0$ the real
transform is nonnegative. For $-\delta\le u<0$ the debit from
$2v^2\Real J_{X_0}(u+\ii v)$ is at most
$2\delta(1+24X_0^2\cdot40^2/(40-\delta)^4)$.
Multiply the lower bound just obtained by $J_{X_0}(u_{\max})-\kappa$
and compare with $D_0$ times this debit plus, only on loss rows,
$D_0$ times $1.04R_0(l)/\rho$. The right factors use upper bounds.
This finishes the tail estimates and the proof of Proposition~\ref{packets}.

\section{Zero-density estimates}
Return to base $X$ and put
\[
 u_j=(1-\beta_j)\log X,\qquad T_j=1+|\gamma_j|,\qquad
 r_j=\cond(\chi_j).
\]
The Fourier model includes every primitive zero with
$r_jT_j\le X^{.602}$ and $u_j\le\bs\log X$ with sign $-1$, and the
pole $\rho=1$ of conductor one with sign $+1$. The constant $\bs>0$
is fixed below. Counts include multiplicities. For polynomial
conductor and height, on one character the interval
$|\gamma-t|\le1/\log X$ has $O(1+U)$ zeros with $u_j\le U$,
$0\le U\le\bs\log X$. At $1+(1+U)/\log X+\ii t$ each reciprocal
kernel contributes $\gg\log X/(1+U)$ against a total $O(\log X)$
by Section 2.D.

\subsection{Log-free estimates with varying conductors}
For log-free detection near one see \cite{Gallagher70,HB92}.
We count zeros in the enlarged family of twists, in the full Fourier
model, at low heights and among the possible partners of a fixed
character. A factor $X^\eps$ with fixed $\eps>0$ would spoil both
the uniform truncation at bounded $U$ in Section 11 and the estimates
for $U=o(\log X)$ in Section 12.
For some fixed $\theta_0>0$ and $0\le U\le\bs\log X$ we prove the
following bounds up to constants for lists with $u_j\le U$.
The last restriction applies to every pair. There is no common
ambient modulus.
\[
\begin{array}{lccc}
\toprule \text{Restrictions}&A_0&B_0&\text{Count}\\\midrule
 r_j\le X^{1.204},\ T_j\le X^{.01}&.610&1.220&\exp(3.7U)\\
 r_jT_j\le X^{.602}&.310&.606&\exp(1.86U)\\
 r_j\le X^{.602},\ T_j\le X^{\theta_0}&.154&.305&\exp(.94U)\\
 \text{Previous row and }\cond(\chi_i\bar\chi_j)\le X^{.0001}
 &.154&.002&\exp(.33U)\\\bottomrule
\end{array}
\]
In particular, including the pole,
\[
 \#\{j\text{ in the model}:u_j\le U\}\ll\exp(1.86U). \tag{9.1}
\]

In this subsection let $\la=.001$. Use (4.3) at $L=\log X$ with
fixed smooth cutoffs. Set
\[
 u=B_0+4\la,\qquad y=u+2\la+A_0+\la,\qquad Y=X^y .
\]
Let $\Psi$ have transition from $X^u$ to $X^{u+\la}$ and $\Theta$
from $X^{\la/2}$ to $X^\la$. Take smooth $W$ one through one and
zero from two on, $W_1(t)=tW'(t)$. For nonprincipal $\chi_j$ put
$a_j=0$, for a zero of $\zeta$ put $a_j=1/(1-\rho_j)$, bounded
since $\zeta$ has a zero-free punctured neighborhood of one. Then
uniformly
\[
 \sum_{X^u<n\le2Y}\Psi(n)\Theta(n)\chi_j(n)n^{-\rho_j}
 [W(n/Y)+a_jW_1(n/Y)]=-1+O(X^{-c}). \tag{9.1a}
\]

For the first two rows expand the divisor weights. For an lcm $d$,
$Y/d\ge X^{A_0+\la}$. Before removing $n=1$, the associated series
is $\chi_j(d)d^{-\rho_j}$ times the Mellin integral of
\[
 \widehat W(z)(1-a_j z)(Y/d)^z\LL(\rho_j+z)
\]
with measure $\dd z/(2\pi\ii)$. By parts $\widehat W$ has only a
simple pole of residue one at zero and rapid decay on fixed strips,
and $\widehat W_1(z)=-z\widehat W(z)$ initially right of zero.
The zero cancels the residue at zero, and $1-a_jz$ cancels the
possible pole at $1-\rho_j$. The points are distinct even for a
multiple zero. Shift to $\Real z=-\beta_j-\eps$ with $\eps=.0001$.
Polynomial growth on intermediate strips follows from Section 2.C.
On the new line the functional equation and absolute convergence
give $O_\eps((r_j(2+|\gamma_j+\Imag z|))^{.5+\eps})$ for the
$L$-value. The length power is at most
$X^{(A_0+\la)(-1+\bs-\eps)}$ against $X^{(.5+\eps)v}$ times a
polynomial in integration height, $v=1.214$ or $.602$. Since
$.610>(1.204+.01)/2$ and $.310>.602/2$, the slack absorbs
$d^{-\beta_j}\le d^{-1}X^{3\bs}$ and $O(\log^3 X)$ from the lcm sum.
The unit term is one and $\Psi$ vanishes on $1<n\le X^u$, giving
(9.1a). In particular no series for $\zeta$ at a zero was used.

In the last two rows the same shift works for $\zeta$ because
$\theta_0\le.00001$. For nonprincipal sources subtract the full
convergent series at the zero. The tail including the smooth transition
saves a power by partial summation and Section 3 since lengths start
beyond $X^{.154}$ and $.154>.602/4$.

Here are uniform choices for this and the quotient estimates. For
conductors $\le X^v$ and lengths $\ge X^z$ use
\[
 (v,z)=(.602,.154),\quad(1.204,.305),\quad(.0001,.002).
\]
For each set $g=(z-v/4)/4$, $\eps_0=\min(.005,g/v)$. In
inclusion-exclusion at inducing moduli $\le X^3$, divisors $\le X^g$
leave lengths $\ge X^{z-g}$ above both $X^{z/2}$ and
$X^{v(1/4+\eps_0)}$. Split inducing conductors at $X^{z/2}$, using
periodicity below and Lemma~\ref{cancel} above. Larger divisors cost
$\ll X^{o(1)}(X^{-g}+1/N)$ relative to length $N$. Thus a uniform
saving $X^{-c_3}$ works with $c_3$ the minimum over these three
choices of $\min(g,z/2-g,zc(\eps_0)/2)/4$, using Section 3.6. Choose
\[
 \theta_0=\min(.00001,c_3/10)/2,\qquad
 \bs=\min(10^{-7},\theta_0/100,c_3/1000)/2.
\]
This absorbs $X^{\theta_0+30\bs+o(1)}$ in partial summation and divisor
expansions and gives the claimed slack for the contour shifts.

For a dyadic scale $M\ge X^z$ use differences of prefixes from one
to bound every initial piece of $[M,2M]$ by $O(MX^{-c_3})$.
A twist at $t$ and real exponent $-\beta$ then cost
$O((1+|t|)M^{1-\beta}X^{-c_3})$ by parts, also with bounded variation
cutoff. Summing to $X^{10}$ costs a logarithm and at most $X^{10\bs}$
in the real power. Above it periodicity gives
$O((1+|t|)X^3X^{-10\beta})$. In the lcm expansion the factor
$\chi(d)d^{-\rho}$ stays outside the primitive series. Extra unit
conditions below are handled by inclusion-exclusion or Euler factors.

For $N_0$ occurrences sum (9.1a) and use Cauchy with first factor
$\sum\Psi(n)^2/n$ on the indicated interval, bounded by (4.3).
Separate $W,W_1$ by the triangle inequality. In either case the
second factor is bounded by a constant times
\[
 \sum_n\frac{\Theta(n)^2}{n}g(\log n/\log X)
 \left|\sum_j b_j\chi_j(n)n^{1-\rho_j}\right|^2 ,
\]
where $b_j=1$ or $a_j$ and smooth nonnegative $g$ is supported in
$(u-\la,y+\la)$ and one on $[u,y+\la/2]$. This covers $2Y$ for
large $X$ with smooth endpoints on the logarithmic scale.

For distinct sources expand $\Theta^2$, dividing by $d\le X^{2\la}$
an lcm. The new support starts at least at $X^{B_0+\la}$.
In the first two rows the quotient conductor times
$2+|\gamma_i-\gamma_j|$ is $\ll X^{2.418}$ and $\ll X^{1.204}$
respectively. In the second case use
$r_ir_j(T_i+T_j)\le2X^{1.204}$. For the nonprincipal quotient $\psi$
and $t=\gamma_i-\gamma_j$, a smooth dyadic block $V(m/N)$ after
size factors uses the integral of $\widehat V(z)N^z L(z+\ii t,\psi)$.
Form the partition by differences of adjacent dilates of a cutoff
equal to one near zero. After division its scales are at least
$X^{u-\la-2\la}/2\ge X^{B_0}$ for large $X$. The factors
$g(\log(dm)/\log X)$, $N/m$ and the real powers normalized by their
dyadic size have bounded scaled derivatives. There is no Mellin pole
at zero. Shifting to $-\eps$ gives the unweighted twisted sum bound
\[
 \ll_\eps N^{-\eps}
 [\cond(\psi)(2+|t|)]^{.5+\eps}X^{3\eps+o(1)} .
\]
The deleted primes have product dividing an inducing modulus at most
$X^3$, each factor costing $\le2p^\eps$. Since $1.220>2.418/2=1.209$
and $.606>1.204/2=.602$, this saves a power relative to $N$ at
$\eps=.0001$. In the last two rows use the other two length bounds
from Section 3 above at $B_0$ and partial summation, with the extra
$\la$ absorbing the factor two. The original $1/n$ costs $O(1/(dN))$,
the real powers at most $X^{4\bs}$, and lcm summation costs logs.
The total error $O(X^{-c}N_0^2)$ is absorbable without a prior count.

For equal characters drop the unit restriction on the whole
nonnegative square of the oscillatory subsum before expanding pairs.
Direct counting in Section 4.2 gives summatory function
$a_\Theta n+O(X^{2\la})$, $a_\Theta\log X=O(1)$. The variation of
$g(\log n/\log X)n^{1-\beta_i-\beta_j+\ii(\gamma_j-\gamma_i)}$
is $O(X^{-u+\la+4\bs+o(1)}(1+|\gamma_i-\gamma_j|))$. Thus the error
per pair saves a power since $B_0$ exceeds the height exponent in
every row. The main term has coefficient $a_\Theta\log X$ and kernel
\[
 \begin{aligned}
 &\int g(t)\exp((u_i+u_j)t+\ii(\gamma_j-\gamma_i)t\log X)\dd t\\
 &\qquad\ll\frac{(1+U)^2\exp(2(y+\la)U)}
 {1+((\gamma_i-\gamma_j)\log X)^2}
 \end{aligned}
\]
by two integrations in $t$. After removing the numerator the row
sum is $O(1+U)$ by the local zero count. After absorption this gives
\[
 N_0^2\ll N_0(1+U)^3\exp(2(A_0+B_0+8\la)U).
\]
The four listed exponents strictly exceed $2(A_0+B_0+8\la)$, absorbing
the polynomial. This proves all four bounds.

\subsection{Density at a fixed modulus}
For $P=d(T+2)$, $T\ge2$, we prove
\[
 \sum_{\chi\bmod d}N(\sigma,T,\chi)\ll_\eps
 P^{2.48(1-\sigma)+\eps},\qquad 1/2\le\sigma\le1, \tag{9.2}
\]
where $N$ counts inducing primitive zeros with $\beta\ge\sigma$,
$|\gamma|\le T$. We may assume $P$ large and take internal losses
$P^{O(\eps)}$ arbitrarily small by decreasing the internal $\eps$.

The classical estimate of Huxley \cite[(1.1)]{HuxleyIII} already
gives the stronger coefficient $12/5$. In his sum over primitive
characters of moduli divisible by $q_0$ and at most $Q$, take
$Q=q_0=r$. The base $Q^2T/q_0$ becomes $rT$. Summing over $r\mid d$
counts each inducing source once, with the divisor count absorbed
in $P^\eps$. Chen, Gupta and Li \cite{CGL25} announce $7/3$.
We give a short proof of (9.2) here because $2.48\cdot.801=1.98648<2$
suffices for the Fourier cutoff. Neither comparison with a fixed
$\eps$ loss supplies the log-free bounds of Section 9.1.

For samples spaced by at least one separately on each character
through height $2T+\log^2P+10$, and polynomial $N$, we first have
\[
 \sum_j\left|\sum_{n\asymp N}a_n\chi_j(n)n^{-\ii t_j}\right|^2
 \ll P^\eps(P+N)\sum_n|a_n|^2 .
\]
Integrate over a slightly enlarged interval. Character orthogonality
forces $m\equiv n\bmod d$, and the off-diagonal integral costs
$O(N/|m-n|)$. Bound twice each coefficient product by the sum of
squares. For fixed $n$ the harmonic sum is $\ll(N/d)\log(2N)$
before the character factor. Multiplication by $\vp(d)$ gives
$O(N\log(2N))$. The diagonal length is $O(T+\log^2P+1)$.
At a sample, bound the square by its integral over the centered unit
interval plus the integral of its absolute derivative there by the
fundamental theorem of calculus and averaging. The intervals have
disjoint interiors. Cauchy and the same estimate with $\log n$ in
the coefficients prove the sampled inequality. Maximal subintervals
cost logarithms. Pad to a power of two, decompose into at most two
dyadic pieces per level, and use Cauchy with $O(\log(2N))$ pieces.
The squared norms at each level sum to the original squared norm,
allowing a different interval per sample.

The corresponding fourth moment of $L(1/2+\ii t,\chi)$ is
$\ll P^{1+O(\eps)}$. Group by primitive conductor $r\mid d$, losing
$P^{o(1)}$ for the divisor count and the deleted factors, bounded by
$2^{\omega(d)}$ on the critical line. Each primitive source induces
at most one character at $d$. To derive the approximate functional
equation put $z=1/2+\ii t$ and integrate
\[
 \frac{\exp(w^2)G(z+w)\LL(z+w)}{wG(z)}
\]
on $\Real w=2$ with measure $\dd w/(2\pi\ii)$, using Section 2.C.
Shift to $-2$. Besides the residue at zero the terms for $\zeta$
at $-z,1-z$ are $O(1)$ by Stirling and Gaussian decay. Substitute
$-w$ on the left line and apply the functional equation. This gives
two series with unit phase on the dual since $|G(1-z)/G(z)|=1$.
Their weights have integrands $\exp(w^2)n^{-w}G(z+w)/(wG(z))$
or the dual version. On $\Real w=a>0$ the weight and $n$ times
its derivative are
$\ll_a(\sqrt{r(2+|t|)}/n)^a$, since the gamma ratio costs the
conductor-height power times a polynomial in $|\Imag w|$ and
$\exp(O(|\Imag w|))$. Taking $a$ sufficiently large truncates through
$P^{1/2+\eps}$ with negligible error. Taking $a$ arbitrarily small
bounds dyadic supremum and variation by $O(P^\eps)$.

After partial summation decompose the variable intervals into dyadic
pieces. H\"older costs logarithms. Square the polynomial on each
piece and apply the sample inequality at modulus $r$ and length
at most $P^{1+2\eps}$. By the divisor bound its squared coefficient
norm is $\ll P^{o(1)}(\sum_{\mathrm{piece}}1/n)^2$. These sum to
$P^{o(1)}$ per level, proving the fourth moment, including common
translations of sample ordinates in the stated height range.

For a sparse set of $R$ samples, with $N\le n\le2N$ and real
$0\le\delta_j\le1$, we also have
\[
 \begin{aligned}
 &\sum_j\left|\sum_n a_n\chi_j(n)n^{-\ii t_j}(N/n)^{\delta_j}\right|^2\\
 &\qquad\ll P^{O(\eps)}(N+N^{1/2}P^{1/4}R^{3/4})\sum_n|a_n|^2 .
 \end{aligned}\tag{9.3}
\]
Extend the coefficient vector by zero and insert a smooth bump in
$n/N$ supported in $(1/2,3)$ and one on $[1,2]$. The squared operator
norm equals the norm of its product with its adjoint by taking
suprema over unit vectors in both spaces. Bound this Gram matrix
by its maximal absolute row sum, by symmetry and $2|xy|\le|x|^2+|y|^2$.
Each entry has the quotient character modulo $d$ and a squared bump
times $x^{-\delta_i-\delta_j}$ with uniformly bounded derivatives.
Shift Mellin inversion from $2$ to $1/2$ on the full product with
deleted factors. A principal residue only for equal characters
costs $\ll N(1+|t_i-t_j|)^{-2}$ by parts twice, with factor
$\vp(d)/d\le1$. Its row sum is $O(N)$ by spacing. The remaining
integral costs a constant times
\[
 N^{1/2}\int_{\R}(1+|v|)^{-10}
 |L(1/2+\ii(t_i-t_j+v),\chi_i\bar\chi_j)|\dd v .
\]
Any larger fixed decay power is allowed. For fixed $i$ the quotient
map permutes character labels, preserving spacing. H\"older gives
$R^{3/4}$ times the fourth root of the fourth moment for the sum
of absolute values. For unrestricted $v$ enlarge the height to
$O(T+|v|+\log^2P+1)$ and integrate the polynomial loss. This proves
(9.3), also for common shifts.

Greedily partition zeros per character into one-spaced classes at
cost $O(\log P)$ by the unit count, also for repeated ordinates.
Combine the same colors over characters. Write $\delta=1-\sigma$.
For $\sigma\le1/2+\eps$ the total $O(P\log P)$ suffices since
$2.48(1/2-.01)>1$ and the internal $\eps$ can be smaller than $.01$.
Otherwise put
\[
 M(z)=\sum_{n\le P^m}\mu_M(n)\chi(n)n^{-z},\qquad Y=P^y .
\]
At a zero $\rho$ use the series for $LM$ smoothed by $\exp(-n/Y)$.
Its first term is $1+\oo$, the next coefficients through $P^m$
vanish and the tail beyond $Y\log^2P$ is negligible by summing
$\tau(n)n^{-\beta}\exp(-n/Y)$ with the divisor bound. In the Mellin
integral of $\Gamma(w)Y^wL(\rho+w,\chi)M(\rho+w)$ shift to
$\Real w=1/2-\beta$. The gamma pole at zero is canceled even after
induction since all extra factors are entire. Discard the
$O(\log^3 P)$ principal zeros with $|\gamma|\le\log^2P$ by the unit
count. For other principal zeros the residue at $1-\rho$ is negligible
since $M(1)=O(\log P)$ and the polynomial $Y^{1-\beta}$ is dominated
by gamma decay. The new line stays at least $\eps$ horizontally from
gamma poles. Polynomial growth and gamma decay allow restriction to
$|\Imag w|\le\log^2P$ with negligible error. Hence a dyadic block of
the original series at $P^m\le N\le Y\log^2P$ is $\gg1/\log P$ in
modulus, or
\[
 1\ll_\eps Y^{1/2-\sigma}\int_{|v|\le\log^2P}
 |LM(1/2+\ii\gamma+\ii v)|\dd v .
\]
The common blocks may be clipped at both ends. Assign each first-type
sample one such block. For the second type sum over samples at common
$v$ before integrating, preserving spacing.

For $\delta\ge.21$ put $m=1$, $y=3/(2(1+\delta))$. For each first-type
block apply the maximal sample inequality and partial summation in
$n^{\sigma-\beta}$. The squared coefficient norm is
$\ll P^\eps N^{1-2\sigma}$, giving in total
$O(P^{O(\eps)}(P^{2\delta}+Y^{2\delta}))$ samples. For $R$ second-type
samples apply the fourth moment to $L$, the second moment to $M$
blockwise, and H\"older in the samples. This gives
\[
 R\ll P^{3/4+O(\eps)}R^{1/4}Y^{1/2-\sigma}.
\]
Both estimates give exponent $3\delta/(1+\delta)\le2.48\delta$.

\subsection{A short dual polynomial in a sparse row}
For small $\delta$ we need a sharper bound on the second moment of
the M\"obius polynomial. To see the shortfall, take the endpoint
$\delta=.21$, $m=.87$, $y=1.24$ of Section 9.4 and put
$v=y(\delta-.5)$. In the second-type estimate the off-diagonal term
of (9.3) gives a factor $(P^{m/2+1/4}R^{3/4})^{1/2}$ in addition
to $P^{1/4+v}R^{1/4}$, up to $P^\eps$. The resulting exponent for
$R$ is
\[
 \frac{1/4+v+m/4+1/8}{3/8}=\frac{2329}{3750}
 >\frac{651}{1250}=2.48\delta .
\]
The unrestricted term $RP^{1/2}$ gives $351/625$, also too large.
Shortening the dual polynomial gives a term $P^{.5}R^{23/24}$
whose exponent is instead
\[
 \frac{48(.5+v)}{13}=\frac{324}{625}<\frac{651}{1250}.
\]
We prove that for $1\le N\le P^{.87}$ the
smooth Gram matrix of (9.3) has norm
\[
 \ll P^\eps(N+RP^{.477}+P^{.5}R^{23/24}).
\]
For polynomial lengths without this restriction the bound
$P^\eps(N+RP^{.5})$ follows by shifting to $-\eps'$ with sufficiently
small $\eps'>0$. The functional equation costs $P^{.5+O(\eps')}$
times a polynomial in Mellin height, deleted factors cost
$d^{\eps'+o(1)}$, and the principal residues sum to $O(N)$ per row.

For the sharper bound fix $i$, put $t=t_i-t_j$, and let $\psi$ be
the quotient induced modulo $d$ by $\psi^*$ of conductor $r\mid d$.
Set
\[
 E(w)=\prod_{\substack{p\mid d\\p\nmid r}}(1-\psi^*(p)p^{-w}).
\]
The entry integrates $\widehat V(z)N^z E(z+\ii t)L(z+\ii t,\psi^*)$,
where $V$ is the squared bump times a bounded real power. Its
transform decays faster than any fixed inverse polynomial uniformly
in both indices on fixed strips. Shift to $-2$, retaining the same
principal residues, and use the primitive functional equation.
For $w=z+\ii t$ and parity $a$ the primitive factor becomes, up to
a unit,
\[
 (r/\pi)^{.5-w}\frac{\Gamma((1-w+a)/2)}{\Gamma((w+a)/2)}
 \sum_{m\ge1}\overline{\psi^*(m)}m^{w-1}.
\]
This includes $r=1$. The series converges absolutely there. Discard
$m>P^3$ at cost $O(P^{-1.5+\eps})$ per entry. Indeed the deleted
product costs $d^{2+o(1)}$, the gamma and conductor factor costs
$P^{5/2}$ times a polynomial in integration height, and the tail is
$O(P^{-6})$. Drop the factor $N^{-2}\le1$.

Group the remaining terms into common dyadic blocks $m\asymp L$,
clipped at endpoints. On each finite block the new integrand is
holomorphic between $-2$ and $.5$, since numerator gamma poles have
real part at least one. For $L\le P^{1/12}$ move to $.5$. The gamma
ratio has modulus one and deleted factors cost $P^{o(1)}$. The entry
costs $\ll P^\eps\sqrt{NL}\le P^{.477+\eps}$ since
$(.87+1/12)/2<.477$.

For longer blocks move to real part zero. The prefactor costs
$P^{.5+\eps}$ times a polynomial in the common integration variable
$v$, leaving absolute values of
\[
 \sum_{m\asymp L}\overline{\psi^*(m)}m^{\ii t+\ii v-1}.
\]
For each $r$ the primitive quotient samples are one-spaced per
character by uniqueness of induction to $d$ and bijectivity of the
quotient map. Raise this polynomial to its twelfth power at fixed $v$.
The resulting coefficients at lengths comparable to $L^{12}$ have
squared norm $\ll P^\eps L^{-12}$ by the divisor bound. The elementary
large sieve estimate of Section 9.2 at modulus $r$ therefore bounds
the sum of the $24$th powers by
\[
 \ll P^\eps(1+P/L^{12})\ll P^\eps .
\]
The phase $m^{\ii v}$ may remain in the coefficients. The different
$\widehat V$ have a common integrable majorant after gamma growth.
The numbers of $r\mid d$ and blocks cost $P^{o(1)}$. H\"older gives
$P^{.5+\eps}R^{23/24}$ in the absolute row sum. Symmetry proves
the asserted norm estimate.

\subsection{Detection exponents}
Take $y=1.24$ for $0\le\delta\le.21$, $m=.65$ through $.11$ and
$m=.87$ above $.11$. On first-type blocks from the end of the
vanishing range to $P^y\log^2P$ use the unrestricted norm with
row factors $(N/n)^{\beta_j}$ and coefficients of squared norm
$\ll NP^\eps$. Each chosen value in this normalization is
$\gg N^\sigma/\log P$. Thus
\[
 R\ll P^\eps(N^{2\delta}+RP^{.5}N^{2\delta-1}).
\]
Since $m(1-2\delta)\ge.5046$, the last term is absorbable for
sufficiently small internal loss, leaving $P^{2.48\delta+\eps}$.

For the second type apply the sharper norm blockwise to $M$ with
coefficients $\mu_M(n)/\sqrt n$, of squared norm $O(1)$ per block.
At common $v$ use H\"older with powers $4,2,4$ on the $L$-values,
polynomial and constant vector. The length of integration and block
sums cost $P^\eps$. Consequently
\[
 R\ll P^{.25+\eps}P^{y(\delta-.5)}R^{.25}
 (P^m+RP^{.477}+P^{.5}R^{23/24})^{.5}.
\]
Taking the largest term and dividing out the powers of $R$ gives
three affine exponents in $\delta$. Put $v=y(\delta-.5)$. The
exact endpoint comparisons are
\[
\begin{array}{ccrrrr}
\toprule m&\delta&(1+2m+4v)/3&1.954+4v&48(.5+v)/13&2.48\delta\\\midrule
.65&0&-3/50&-263/500&-144/325&0\\
.65&.11&457/3750&49/2500&492/8125&341/1250\\
.87&.11&1007/3750&49/2500&492/8125&341/1250\\
.87&.21&1627/3750&1289/2500&324/625&651/1250\\\bottomrule
\end{array}
\]
Linearity suffices between endpoints. For $\delta\ge.21$ use
$3/1.21<2.48$ as above. All internal losses can be made smaller than
the prescribed $\eps$ after these operations. The routine
\texttt{scales} checks the endpoint arithmetic. This proves (9.2)
with $k=2.48$.

\section{Bilinear approximation on the exceptional spectrum}
For the major arcs in the exceptional-set problem and the retention
of zeros near one, see \cite{MV75,BG26,PintzI}.
Let $w\ge0$ be smooth, supported in $(1/4,5/4)$ and one on $[.4,1.1]$.
Put
\[
 S(\alpha)=\sum_n\Lambda(n)w(n/X)e(n\alpha),\quad
 I_i(v)=\int_0^\infty w(x/X)x^{\rho_i-1}e(vx)\dd x .
\]
For $r_i\mid q$ let $\chi_{i,q}$ denote induction to $q$ and put
\[
 C_i(a,q)=\vp(q)^{-1}\sum_{x\bmod q}\overline{\chi_{i,q}(x)}e(ax/q).
\]
At reduced $a/q$, $q=r_ib$, this vanishes unless $b$ is squarefree
and coprime to $r_i$, and otherwise has modulus $\sqrt{r_i}/\vp(q)$.
Indeed remove the extra unit conditions by inclusion-exclusion.
A divisor $f$ of the extra squarefree part imposes $x=fz$ and leaves
a sum modulo $q/f$ with character modulo $r_i$. The repetitions
cancel at reduced numerator unless $q/f=r_i$. The remaining primitive
Gauss sum has modulus $\sqrt{r_i}$, and dependence on $a$ is by the
factor $\chi_i(a)$. With $R=X^{.005}$ and signs $\eps_i$ of Section 9
define
\[
 G(\alpha)=\sum_i\eps_i\sum_{b\le R}
 \sum_{\substack{a\bmod r_i b\\(a,r_i b)=1}}C_i(a,r_i b)
 \sum_{m\in\Z}I_i(\alpha-a/(r_i b)-m).
\]
Let $(p_n)$ be a probability on integers of $[X,2X]$ with
$\sum p_n^2\le X^{-.40}$. Write $Z(\alpha)=\sum p_ne(-n\alpha)$,
$|Z|^2=\sum_h \rho(h)e(h\alpha)$. These coefficients are nonnegative,
sum to one, vanish outside $|h|\le X$ and have $\rho(0)\le X^{-.40}$.
For $\nu=\bs/10^8$, $\eta=X^{-\nu}$ set
$\mathcal E=\{\alpha:|Z(\alpha)|\ge\eta\}$. Then
$|\mathcal E|\le X^{-.40+2\nu}$ and for every $v$
\[
 \sum_{a\bmod d}|Z(a/d+v)|^2\le d\sum_{d\mid h}\rho(h). \tag{10.1}
\]
Indeed summing the expanded square over numerators leaves $d\mid h$,
after which take absolute values. Summing over $d\asymp D$ costs
$\ll X^{o(1)}(D+D^2X^{-.40})$ by the divisor bound on nonzero $h$.
We approximate $S$ by $G$ in mean square on the large spectrum
$\mathcal E$ of each such probability. Outside $\mathcal E$ the
smallness of $Z$ suffices. This gives, uniformly under the squared-mass
restriction alone, for a fixed $c>0$,
\[
 \left|\int_0^1(S^2-G^2)Z\dd\alpha\right|\ll X^{1-c}. \tag{10.2}
\]

\subsection{Overlaps of the translated integrals}
For $0\le\beta_i\le1$ the second derivative test on $x/X$ gives
$|I_i(v)|\ll X\exp(-u_i)/\sqrt{T_i}$, trivially at bounded heights.
When $X|v|$ exceeds a sufficiently large multiple of $T_i$, repeated
integration by parts gives
$\ll_D X\exp(-u_i)(X|v|)^{-D}$. Cut each translated peak at width
$X^{.0001}T_i/X$ with negligible error. For fixed $i,b$ supports
are disjoint since $r_ibT_i\le X^{.607}$.

Grids of denominators $q,r$ have at most $2qrD$ pairs at nonzero
circular distance $\le D<1/2$, by the difference grid of step
$1/[q,r]$ and multiplicity $(q,r)$ with zero removed. Use the larger
width for distances and the smaller for intersection length.
For two fixed indices and cofactors the measure is
$\ll(r_i b)(r_j b')X^{.0002}T_iT_j/X^2$ and the amplitude product
is $\ll X^{2+o(1)}/(bb'\sqrt{r_ir_jT_iT_j})$. Summed over cofactors,
the integral of all noncoincident absolute products for this index
pair is
\[
 \ll X^{.0002+o(1)} R^2\sqrt{r_iT_i r_jT_j}.
\]
After all index pairs this is $O(X^{.63})$ by (9.1). At coincident
reduced centers in the full mean square, summing over numerators
kills distinct primitive characters by orthogonality. For the same
character Plancherel and integration by parts in $\log(x/X)$ give
\[
 \left|\int_{\R} I_i(v)\overline{I_j(v)}\dd v\right|
 \ll X\exp(-u_i-u_j)(1+|\gamma_i-\gamma_j|)^{-2}.
\]
The kernel sums logarithmically per row by the unit count. The cuts
can be undone for full integrals at total cost $O(X^{-10})$ by
taking the integration-by-parts order sufficiently large, since the
period translates have summable tails and all label counts are
polynomial. The coefficient multiplier is
$r_i/\vp(r_ib)\ll X^{o(1)}/b$. Twice a product is at most the sum
of squares. Summing $\exp(-2u_i)$ by (9.1), with $2-1.86>.12$, gives
\[
 \int|G|^2\ll X^{1+o(1)},\qquad
 \int |G_{u_i>h\log X}|^2\ll X^{1-.12h+o(1)}
 \quad(0<h<\bs). \tag{10.3}
\]
Also $\int|S|^2\ll X\log X$ by orthogonality and Section 2.1.

\subsection{A fixed denominator window}
For $X^{.1997}\le N\le X^{.3995}$ and $1\le d\le X/N$ put
\[
 W(d,N)=\{\alpha:\|d\alpha\|\le X^{.0003}/N\},
\]
using distance to the nearest integer. We claim
\[
 \int_{\mathcal E\cap W(d,N)}|S-G|^2\dd\alpha
 \ll X^{1-.001\bs}. \tag{10.4}
\]
Write $\alpha=a/d+v$ using all numerators. Then
$T_d=X^{.801}/d\ge X^{.0007}$ and
$X|v|/T_d\le X^{-.0003}$ since $.801-(1-.1997)=.0007$.
Expand $e(an/d)$ on units in characters modulo $d$ with the coefficients
$C(a,d)$ above, also for nonreduced $a$. Prime powers at primes
dividing $d$ cost $O(\log^2X)$ because each such prime contributes
$O(\log X)$.

For each character the smooth explicit formula gives the principal
pole when present minus $\sum_\rho I_\rho(v)$ through height $T_d$
with error $O(\log^2 X)$. Indeed start at $\Real z=2$ with
\[
 -\frac{\LL'}{\LL}(z)\int_0^\infty w(x/X)e(vx)x^{z-1}\dd x .
\]
Shift the primitive integral to $-1/2$. The residues have the signs
and multiplicities in Section 9 and a possible trivial zero at zero
costs $O(1)$. For $x=X\exp(t)$ the Mellin weight at $\sigma+\ii\gamma$
is $X^{\sigma+\ii\gamma}$ times the integral of $w(\exp t)\exp(\sigma t)$
against $\exp(\ii\gamma t+2\pi\ii vX\exp t)$. Its squared norm in
$\gamma$ is $O(X^{2\sigma})$ by Plancherel. Beyond $C(1+X|v|)$
the phase derivative has modulus $\gg|\gamma|$ and higher derivatives
are $O(|\gamma|)$, giving $O_D(X^\sigma|\gamma|^{-D})$ by parts.
The new integral therefore costs
$O(X^{-1/2}(1+X|v|)^{1/2}\log^2X)$ by Cauchy up to that height
and integration by parts above, using Section 2.D. Choose horizontal
contours there avoiding zeros and let heights grow. The same decay
and unit count make the zero tails beyond $T_d$ negligible.
Deleted Euler factors cost $O(\log^2X)$.

At fixed $v$ the sum of squared transformed character errors over
all $a$ is $d/\vp(d)$ times the sum of their squares. Indeed inner
products of coefficient columns are $d/\vp(d)$ on the diagonal and
zero elsewhere by additive and character orthogonality. This gives
$O(d\log^4X)$ before integration over $|v|\le X^{.0003}/(dN)$,
as also for the initial errors from nonunits. Discard $u>\bs\log X$
over the full grid, extending each character's integral to $\R$
and applying the Plancherel row estimate of Section 10.1.
For $\beta\ge1/2$ the layer $[u,u+1)$ has
$\ll_\eps X^{.801\eps}\exp(1.98648(u+1))$ entries by (9.2) at
$\sigma=\max(1/2,1-(u+1)/\log X)$. Here $2.48\cdot.801=1.98648$.
Against $\exp(-2u)$ this costs $\ll X^{1-.0015\bs+o(1)}$ upon taking
$\eps=.0005\bs$. For $\beta<1/2$ use $O(dT_d\log X)$ entries with
factor $X^{-1}$. Restricting to $\mathcal E$ only decreases these
squared error bounds.

At a numerator reducing to $a'/q$, $q\mid d$, summing over unit
fibers leaves only $r_i\mid q$ with coefficients $C_i(a',q)$.
Among remaining zeros, those with $r_iT_i>X^{.602}$ cost at most
$X^{1-.602/2+o(1)}$ each pointwise by the peak and Gauss bounds.
Their count at $d$ is $\le X^{.000001}$ by (9.2) with the same
$\eps$. Squaring the sum and multiplying by $|\mathcal E|$ costs
at most $X^{2-.602+.000002-.40+2\nu+o(1)}$. For $r_iT_i\le X^{.602}$
but $b=q/r_i>R$, integrate and sum individual squares over reduced
numerators at $q$. Plancherel costs $\ll X^{1+o(1)}/b$ per index.
The triangle inequality over indices and divisors of $d$ suffices.
Aligned model indices above $T_d$ have negligible tails by the same
integration by parts.

For peaks centered elsewhere put $z=X^{.0003}/N$, $U=X^{.0001}T_i/X$.
There are at most $2qd(U+z/d)$ nonaligned pairs for $q=r_i b$
with intersection lengths at most $2\min(U,z/d)$. The measure is
$O(qUz)$ and the squared cost $\ll X^{1+.0001+o(1)}z/b$.
Supports are disjoint for fixed $i,b$. By $\sum_{b\le R}b^{-1/2}\ll\sqrt R$,
summing norms over at most $X^{.000001}$ indices and the cofactors
costs after squaring at most $X^{.000002+o(1)}R$ in addition to
$X^{1+.0001}z$. The lower bound on $N$ makes this a power saving.
Together these estimates give (10.4).

\subsection{Deleting windows and estimating type I sums}
Set $\la_0=.0001\bs$, $h_0=.000001\bs$. Remove from $\mathcal E$
the windows $W(d,X^{.25})$ for $d\le X^{\la_0}$ and for
$d=r_i b$ with $u_i\le h_0\log X$, $b\le X^{\la_0}$. There are
at most $X^{2\la_0}$ windows by (9.1), all with $d\le X^{.75}$.
Their total squared error saves a power by (10.4). Call the remaining
set $\mathcal E'$.

The squared integral of $G$ on $\mathcal E'$ saves a power relative
to $X$. Use (10.3) above $h_0\log X$. Below that, removed windows
cover every peak for $b\le X^{\la_0}$ since $r_ibT_i\le X^{.607}$.
For fixed $i$ and $b\asymp B$ above $X^{\la_0}$, clipping the first
range if necessary, (10.1) gives
\[
 \sum_b\sum_{\substack{a\bmod r_i b\\(a,r_i b)=1}}
 \ind_{\mathcal E}(a/(r_i b)+v)
 \ll\eta^{-2}r_i B X^{o(1)}(1+BX^{-.40}) .
\]
For each $h\ne0$ only $O(X^{o(1)})$ such $b$ have $r_ib\mid h$.
Multiply by $X^{o(1)}|I_i(v)|^2/(r_i B^2)$ and integrate. The squares
total $\ll X^{1+o(1)}\eta^{-2}(1/B+X^{-.40})$.
Section 10.1 covers noncoincident cross terms. Sum norms over low
indices using $2\cdot1.86h_0+2\nu<\la_0$.

Order the $\lfloor\sqrt X\rfloor+1$ fractional parts $j\alpha$,
$0\le j\le\lfloor\sqrt X\rfloor$, around the circle. A gap is at
most $1/(\lfloor\sqrt X\rfloor+1)$. Take the difference of indices,
reduce and break ties by the least pair to obtain a measurable
approximation $\alpha=a/b+v$ with $b\le\sqrt X$, $b|v|\le X^{-1/2}$.
Set $H=b(1+X|v|)$. On $\mathcal E'$,
$X^{\la_0}\le H\le2\sqrt X$ since $b\le X^{\la_0}$ would put the
point in $W(b,X^{.25})$. On the part with $b\asymp B$, $H\asymp D$,
the shifts have length $O(D/(BX))$ and $B\ll D$, so (10.1) gives
\[
 \int_{\substack{\mathcal E'\\ b\asymp B,\ H\asymp D}}(X/H)^2\dd\alpha
 \ll X^{1+o(1)}\eta^{-2}(1/D+X^{-.40}). \tag{10.5}
\]

Use the Heath-Brown identity, with $\mu_0$ the M\"obius function
truncated at $(2X)^{1/6}$, up to $2X$,
\[
 \Lambda=\sum_{j=1}^6(-1)^{j-1}\binom6j
 \log *\mu_0^{*j}*\ind^{*(j-1)}.
\]
Here $*$ sums products over ordered positive factorizations and
$\ind$ denotes the constant one function. With $\iota$ the convolution
identity, $\ind*\mu_M=\iota$ by expanding $(1-1)$ over prime factors.
Thus $\iota-\ind*\mu_0$ is supported strictly beyond $(2X)^{1/6}$,
and its sixth convolution power vanishes through $2X$. Expand and
convolve with $\Lambda$, using $\Lambda*\ind=\log$ by prime
factorization. Dyadic division gives $O(\log^{12}X)$ blocks whose
lower lengths have product comparable to $X$ and grouped coefficients
$\ll X^{o(1)}$ by divisor bounds.

If an unrestricted variable with coefficient one or log has lower
length $\ge X^{.31}$, group the rest into $m\asymp M\ll X^{.69}$.
Partial summation including $w$ and the geometric sum give the bound
\[
 X^{o(1)}\sum_{m\asymp M}\min(X/M,1/\|m\alpha\|)
 \ll X^{o(1)}(M+H+X/H). \tag{10.6}
\]
For small $bM|v|$ nonmultiples of $b$ cost $O((M+b)\log(2b))$
by spacing and multiples cost $O(\min(X/b,1/(b|v|)))$ up to a
logarithm by harmonic summation. Otherwise residues of $ma/b$ farther
than $CM|v|$ from an integer obey the same spacing bound. The other
$O(\min(b,bM|v|))$ residues move in steps $b|v|$ through
$O(1+M|v|)$ unit intervals. Harmonic summation in each costs
$O(X/M+\log(2X)/(b|v|))$. The product is
$O((bX|v|+M)\log(2X))$ since
$\min(b,bM|v|)(1+M|v|)\ll bM|v|$. This proves (10.6).
Its squared integral on $\mathcal E'$ saves a power by (10.5),
$H\le2\sqrt X$ and $2\cdot.69-.40+2\nu<1$.

\subsection{Type II sums}
All remaining lower lengths are below $X^{.31}$, since the M\"obius
variables stop at $(2X)^{1/6}$. Their nonnegative exponents sum to
$1+O(1/\log X)$ in a nonempty block by the support of $w$ and the
limit of twelve variables. If one exponent is at least $.1997$, take
that variable. Otherwise multiply successive lengths until their
exponents first sum to at least $.1997$. This sum is less than
$.3994=2\cdot.1997$. Either way the group length satisfies
\[
 X^{.1997}\le N\le X^{.3995},\qquad M\asymp X/N
\]
for the complementary product $M$. Fourier inversion of
$t\mapsto w(\exp t)$ separates the weight by modulus-one twists
with bounded integrated absolute coefficient. The integral triangle
inequality reduces the problem to
\[
 T(\alpha)=\sum_{m,n}a_m b_n e(mn\alpha),\qquad |a_m|,|b_n|\ll X^{o(1)}
\]
on full intervals $[M,CM],[N,CN]$, $C=2^{12}$, filling gaps by zero.

For each such $N$ put
\[
 B_N(\alpha)=\sum_{h\ne0}\rho(h)
 \sum_{\substack{n\mid h\\N\le n\le CN}}\ind_{W(|h|/n,N)}(\alpha).
\]
Total coefficient mass is $\ll X^{o(1)}$ and all moduli are $\le X/N$.
By (10.4) the part of $\mathcal E'$ with some $B_N\ge X^{-\la_0}$
contributes $\ll X^{1-.001\bs+\la_0+o(1)}$ to the squared integral
of $S-G$, by majorizing its indicator by $X^{\la_0}\sum_N B_N$.
There are only logarithmically many distinct dyadic products $N$.
Call the remaining set $\mathcal D$.

For $J=\lceil3CM\rceil$ and the nonnegative Fej\'er kernel
$K(t)=\sum_{|j|<J}(1-|j|/J)e(jt)$ we claim
\[
 \int_{\mathcal D}|T|^2\ll X^{o(1)}M\eta^{-2}
 \sup_{\alpha\in\mathcal D}\sum_{N\le l,n\le CN}\int_0^1
 |Z(\beta)|^2K(l\alpha-n\beta)\dd\beta . \tag{10.7}
\]
Pair $T$ with a unit vector $f$ in $L^2(\mathcal D)$ and apply
Cauchy in $m$. The squared pairing is bounded by
\[
 \left(\sum_m|a_m|^2\right)\sum_{M\le m\le CM}
 \left|\int_{\mathcal D}\sum_n b_ne(mn\alpha)\overline{f(\alpha)}
 \dd\alpha\right|^2 .
\]
The first factor costs $MX^{o(1)}$. Majorize the second by twice
the triangularly weighted sum over all integer $m$. Expand. Kernel
positivity permits absolute values on the $b$ and vector factors.
Symmetry and $2|xy|\le |x|^2+|y|^2$ give the largest row integral
on $\mathcal D$. Use $\ind_{\mathcal D}\le\eta^{-2}|Z|^2$ and take
the supremum over $f$ to prove (10.7), retaining the $l$ sum.

The constant frequency costs $O(N^2 X^{-.40})$ in the row.
Otherwise $jn=h\ne0$, and summation over $l$ gives
\[
 \ll\min(N,1/\|j\alpha\|)\ll N(X^{-.0003}+\ind_{W(|j|,N)}(\alpha)).
\]
The row is therefore
$\ll X^{o(1)}N(NX^{-.40}+X^{-.0003}+X^{-\la_0})$ by the divisor
bound and the definition of $\mathcal D$. Since $N\le X^{.3995}$
and $2\nu<\la_0$, (10.7) saves a power against $X$.

Combining the blocks on $\mathcal D$, the estimate for $G$ on
$\mathcal E'$ and the removed parts gives
$\int_{\mathcal E}|S-G|^2\ll X^{1-c}$ for some $c>0$. More precisely
the high part of (10.3) saves $.12h_0=12\nu$ up to $o(1)$ in the
exponent. The low part saves $\la_0-3.72h_0-2\nu$. The two window
removals save $.001\bs-2\la_0$ and $.001\bs-\la_0$. Equations
(10.5)--(10.7) save at least $\min(.0005,.0003,\la_0)-2\nu$
up to $o(1)$. All exceed $10\nu$. On $\mathcal E$ use $|Z|\le1$
and Cauchy on $(S-G)(S+G)$ with (10.3), halving the available exponent.
Outside use $|Z|<\eta$, gaining $\nu$ up to $o(1)$. Thus (10.2) holds
with $c=\nu/2$.

\section{Correlation and uniform truncation}
\subsection{Arithmetic coefficients}
The correlation of two retained terms involves a singular series
for a pair of characters, as in \cite{PintzI,PintzII}. Its expression
as an average over residue pairs will also be useful in Section 12.
For primitive $\chi,\psi$ of conductors $r,s'$ let $q_0=[r,s']$.
For even $n$ define $S(\chi,\psi,n)$ as the sum over multiples $q$
of $q_0$ of
\[
 \sum_{\substack{a\bmod q\\(a,q)=1}}C_\chi(a,q)C_\psi(a,q)e(-na/q).
\]
Write $\sS(n)$ for the two-principal case. Then
\[
 \sS(n)=\prod_{p\mid n}\frac p{p-1}
 \prod_{p\nmid n}\left(1-\frac1{(p-1)^2}\right)\gg1 .
\]
The ratio $K(\chi,\psi,n)=S(\chi,\psi,n)/\sS(n)$ is the average
of $\overline{\chi(a)\psi(n-a)}$ over $a\bmod q_0$ with both arguments
units. Indeed first sum over $q\mid M$ for a multiple $M$ of $q_0$.
Additive inversion gives $M/\vp(M)^2$ times the sum of these products
on units modulo $M$. Each reduced frequency of denominator $q$
contributes zero unless both conductors divide $q$, and otherwise
unit fibers have size $\vp(M)/\vp(q)$. Divide by the principal case
and apply the Chinese remainder theorem. Taking $M$ through factorials
proves the formula by absolute convergence quantified below. At $p^j$
the allowed residue count is $\vp(p^j)$ if $p\mid n$, and
$p^{j-1}(p-2)$ otherwise. Multiply by $p^j/\vp(p^j)^2$ to obtain
the factors above. The positive lower bound follows for even $n$
by convergence of $\sum_{p>2}(p-1)^{-2}$.

For $D=q_0/(q_0,n)$ we have
\[
 |K|\le1,\qquad K\ne0\ \Longrightarrow\ \cond(\chi\psi)\mid D,
 \qquad |K|\ll_\eps D^{-1/2+\eps}. \tag{11.1}
\]
Any unit congruent to one modulo $D$ fixes $n$ modulo $q_0$ under
multiplication, hence preserves the average and multiplies its
summand by the conjugate product character. This proves the middle
claim. At $P=p^j\Vert q_0$ one character is locally primitive.
Its transform vanishes at nonunits and has modulus $\sqrt P$ on
units. The other transform on units has modulus $\le\sqrt P$ by
the induced Gauss formula. The phases there are constant multiples
of the corresponding characters. Fourier inversion thus bounds
the local numerator by the absolute product-character Gauss sum
at $n$. With $D_p=P/(P,n)$, all $\vp(D_p)$ frequencies in the unit
orbit of $n$ have the same modulus. Parseval bounds it by
$\sqrt{P\vp(P)/\vp(D_p)}$. Divide by $\vp(P)$ when $p\mid n$ and
$p^{j-1}(p-2)$ otherwise. For $D_p>1$ the result is at most
$p/(p-1)$ or $p/(p-2)$ respectively times $D_p^{-1/2}$, with $p>2$
in the second case. Elsewhere use one. Multiplication proves (11.1)
by the divisor bound.

In truncating to $q/r,q/s'\le R$ nonzero terms occur only for
$q=q_0l$ with $l$ squarefree and coprime to $q_0$. The term at $q_0$
has modulus $\ll X^{o(1)}\sqrt{rs'}/q_0$. The additional factor at
$l$ is $c_l(n)/\vp(l)^2$ with $c_l(n)=\sum_{\substack{a\bmod l\\(a,l)=1}}e(an/l)$
the Ramanujan sum, by factoring the transforms over the coprime
moduli and changing numerator variables. Uniformly on the block
\[
 \sum_{l\ge1}\mu_M(l)^2\sqrt l\,|c_l(n)|/\vp(l)^2\ll X^{o(1)} .
\]
Indeed $c_p(n)$ equals $p-1$ for $p\mid n$ and $-1$ otherwise by
orthogonality. The product converges away from primes of $n$ and
has factors $1+O(1/\sqrt p)$ at those primes. If $q_0/r$ or $q_0/s'$
exceeds $\sqrt R$, the full absolute series saves $R^{1/4}$ in the
denominator up to $X^{o(1)}$. Otherwise the omitted terms have
$l>\sqrt R$, giving the same saving.

\subsection{A real model for the correlation}
Put
\[
 \begin{aligned}
 J_{ij}(n)&=\int w(x/X)w((n-x)/X)x^{\rho_i-1}(n-x)^{\rho_j-1}\dd x,\\
 J(n)&=J_{\mathrm{pole},\mathrm{pole}}(n)\asymp X,\\
 F(n)&=\sum_{i,j}\eps_i\eps_j K(\chi_i,\chi_j,n)J_{ij}(n)/J(n).
 \end{aligned}
\]
Use only the positive support. The two plateaus overlap on an interval
of length $\gg X$ for $X\le n\le2X$. Conjugation gives real $F$. We have
\[
 |J_{ij}|/J\ll \exp(-u_i-u_j)\max(T_i,T_j)^{-1/2}. \tag{11.2}
\]
For ordinates of like signs the second derivative of the phase in
$x/X$ has modulus $\gg\max(|\gamma_i|,|\gamma_j|)$. For opposite
signs the first derivative has that lower bound and is monotone on
at most two intervals. After extracting the exponentials the amplitude
has uniformly bounded variation. Use the trivial bound at bounded
heights. For bounded $u_i,u_j$ the trivial estimate gives the sharper
constant $(1+\oo)\exp(-u_i-u_j)$ since both arguments are comparable
to $X$.

In $\int G^2e(-n\alpha)$ discard noncoincident peaks by Section 10.1.
At coincident centers real-line inversion gives $J_{ij}$ times the
numerator sum of Section 11.1. The truncation there saves a fixed
power after at most $X^{.000002}$ ordered pairs since $.005/4>.000002$.
Thus
\[
 \int_0^1G^2e(-n\alpha)\dd\alpha
 =\sS(n)J(n)F(n)+O(X^{1-c}).
\]
For $p$ supported on exceptional even numbers each corresponding
coefficient of $S^2$ is $O(\sqrt X\log^3X)$, since one summand is
a proper prime power and there are $O(\sqrt X\log X)$ choices for
it. By (10.2),
\[
 \left|\sum_n p_n\sS(n)J(n)F(n)\right|\ll X^{1-c}
 \qquad\text{if }\sum_n p_n^2\le X^{-.40}. \tag{11.3}
\]

\subsection{Uniform truncation}
Counting both zeros independently by (9.1) would lose more than
the decay in (11.2). Once one character is fixed, the conductor
restriction on its possible partners allows the last row of Section 9.1
to be used uniformly in the target $n$.
The absolute contribution to $F$ from $\max(u_i,u_j)>H$ is
$O(\exp(-.6H))$ uniformly for $H\ge1$. Put the larger parameter in
$[m,m+1)$ and $B=\exp(20(m+1))$. If
$D_{ij}=[r_i,r_j]/([r_i,r_j],n)$ or the larger height $T$ exceeds
$B$, (11.1) or (11.2) saves $\exp(-9(m+1))$ against the
$O(\exp(3.72(m+1)))$ pair count by (9.1). Otherwise the heights
are $\le X^{\theta_0}$ and $B^2\le X^{.0001}$ for large $X$ by
the choice of $\bs$. For the smaller parameter in $[l,l+1)$,
$l\le m$, the third row of Section 9.1 gives $O(\exp(.94(l+1)))$
first choices. Fix one. For nonzero terms $\cond(\chi_i\chi_j)\le B$
by (11.1). Quotients of two partners have conductor $\le B^2$ by
cancellation of $\chi_i$. Thus the fourth row gives
$O(\exp(.33(m+1)))$ second choices. Add the pole at unit cost and
cap counts at $\bs\log X$. For each $m$ the contribution is
\[
 \ll\sum_{0\le l\le m}\exp(-.06l-.67m)\ll\exp(-.67m).
\]
Summation gives the claim. For fixed $H$ the remaining list is
bounded by (9.1), so (11.1) and (11.2) allow truncation of heights
and $D_{ij}$ at fixed constants with arbitrarily small additional
uniform error.

\section{Positivity in the presence of a very close real zero}
We use the classical positivity argument for zero repulsion
\cite{HB92}, with a moving shift to match the size of the contribution
from the pole and the exceptional zero.
There is a small absolute $c_1>0$ such that the box
$r\le X^{1.204}$, $T_j\le X^{.602}$ contains at most one zero with
$u<c_1$. Such a zero is simple and real, of a real character. To
see this put $\sigma=1+a/\log X$, $0<a<1$, $b=t\log X$. By the
completed identity of Section 2.D,
\[
 -\frac{\Real(L'/L)(\sigma+\ii t,\chi)}{\log X}
 \le \ind_{\mathrm{principal}}\frac a{a^2+b^2}+O(1)
 -\sum_\rho\frac{a+u_\rho}{(a+u_\rho)^2+(b-\gamma_\rho\log X)^2}.
\]
This holds uniformly for moduli $\le X^{2.408}$, $|t|\le2X^{.602}$,
with the constant independent of $a$. Deleted primes cost at most
$\sum_{p\mid q}\log p/\log X=O(1)$.

For a prospective nonprincipal zero take $t=\gamma$ and sum
$3+4\Real z+\Real z^2$ on units, $z=\chi(n)n^{-\ii t}$, against
$\Lambda(n)n^{-\sigma}/\log X$. The expression is nonnegative.
The first two terms cost at most $3/a-4/(a+u)+O(1)$. If $\chi^2$
is nonprincipal the last adds $O(1)$. If it is principal and $t\ne0$
the conjugate zero subtracts $4(a+u)/((a+u)^2+4b^2)$, exceeding
the pole $a/(a^2+4b^2)$ since their ratio is at least $4a/(a+u)>1$
for $u<a/10$. Then $3/a-4/(a+u)\le(3-40/11)/a$.
For $\zeta$ near the line one the ordinate has modulus bounded
below by a positive constant by the isolated pole, so the extra pole
costs at $t,2t$ are $O(1)$ and the same test excludes it.
For a repeated real zero, two real zeros of one character, or distinct
primitive real characters, use $1+\chi$ or $(1+\chi)(1+\psi)$ on
common units. The product of distinct primitive real sources is
nonprincipal. The upper bound $1/a-2/(a+c_1)+O(1)$ contradicts
positivity. Choose $a$ sufficiently small first and $0<c_1<a/10$.

We need this case only when the close zero has conductor $\le X^{.602}$.
Write it as $1-\delta_1$ on $\chi_1$ of conductor $r_1$, and let
$\tau=\delta_1\log X$. Consider a sequence $X\to\infty$ with
$\tau\to0$. Then $r_1\to\infty$ by Section 2.1. Section 2.2 gives
$\delta_1\gg_\eps r_1^{-\eps}$ for every $\eps>0$, so
$\tau=X^{-o(1)}$. Put
\[
 L_1=\log(1/\tau),\qquad U_0=100L_1,\qquad
 B=\exp(20(U_0+1))=X^{o(1)}.
\]
The four pole and leader terms together are $\gg\tau$ uniformly
on even targets. By Section 11.1 they average
\[
 (1-\chi_1(a)x^{-\delta_1})
 (1-\chi_1(n-a)(n-x)^{-\delta_1})
\]
over allowed residue pairs and the normalized measure defining
$J(n)$. Both factors are nonnegative, the second is $\gg\tau$
on the support since $\log(n-x)=\log X+O(1)$, and the first is at
least one when $\chi_1(a)=-1$. This has probability at least $1/3$
for large $X$. Indeed the mean of $\chi_1(a)$ is the single-character
ratio in (11.1), zero unless $r_1\mid r_1/(r_1,n)$, in which case
it is $O(r_1^{-.45})$.

Truncate the other terms to $u_i,u_j\le U_0$ and
$T_i,T_j,D_{ij}\le B$. Section 11.3 and then (9.1) give error
$o(\tau)$ since $\exp(3.72U_0)B^{-.45}=o(\tau)$. The choice of floor
below uses $.622(1.58)<1<.67(1.58)$. The first inequality keeps
the error $\tau\exp(.622h)$ in the moving prime test small, and the
second makes the partner sum $o(\tau)$. We claim that every other
retained zero satisfies
\[
 u\ge1.58L_1 . \tag{12.1}
\]
Enlarge the family to all primitive conductors $\le X^{.602}$ and
all their primitive twists by $\chi_1$. This family is closed under
the twist since $\chi_1^2$ is principal. Every conductor is
$\le X^{1.204}$. Choose $B'\ge B$, $B'=X^{o(1)}$, with no zero
of $u\le U_0$ in $B'<|\gamma|\le B'+2$ for this family. The first
row of Section 9.1 bounds the count through $T_j\le X^{.01}$ by
$O(\exp(3.7U_0))$. More disjoint candidate intervals than this fit
before $B+\exp(4U_0)=X^{o(1)}$. The preceding isolation argument
already applies at these enlarged conductors.

If (12.1) fails take the least $u$ besides the leader within this
new height and width, say $h<1.58L_1$, on $\psi$ at $\gamma$.
Apply (4.2a) at $L=\log X$ and this $h$ to the four terms of
\[
 (1+\chi_1(n))(1+\Real(\psi(n)n^{-\ii\gamma}))
\]
on common units. Use height zero for $1,\chi_1$ and $\gamma$ for
$\psi,\chi_1\psi$. By closure, minimality and the empty strip the
only earlier occurrence requiring retention is the leader. Retain
the selected next occurrence in $\psi$ in all cases. Write
$D=F(-h)-F(\tau-h)$. The first two terms together cost $D$ plus
conductor costs. If neither translated character is principal, their
contribution is at most the conductor costs minus $F(0)$. If one
is principal, the other is $\chi_1$. Retain the translated leader
too. The pole paired with that leader costs at most $D$ by absolute
values. This covers a $\zeta$ zero and a further zero on $\chi_1$,
including multiplicity.

The sum of log conductors divided by $\log X$ is at most $4\cdot.602$.
The translated pair has one conductor $\le X^{.602}$ and its twist
$\le X^{1.204}$, and the unshifted nonprincipal conductor is
$\le X^{.602}$. Use these fixed caps separately in (4.2a) and
let the principal cap tend to zero. It follows that
\[
 0\le2D+.301 f(0)-F(0)+\oo .
\]
But $D\le\tau\int t f(t)\exp(ht)\dd t
\ll\tau\exp(.622\cdot1.58L_1)=\oo$, whereas
$F(0)=\E R^2/2\ge.306 f(0)$, $f(0)\ge.612$. This contradiction
proves (12.1). The moving test in Section 4.1 ensures that the error
remains small as $h$ grows.

For a fixed pole or leader the other retained partners have pairwise
quotient conductors $\le B^2$ and heights $\le B$. The fourth row
of Section 9.1 gives absolute total $O(\exp(-.67\cdot1.58L_1))=o(\tau)$
by summing unit layers. For two other occurrences apply the third
and fourth rows to the smaller and larger parameters as in Section 11.3.
Their total is
\[
 \ll\sum_{m\ge l\ge\lfloor1.58L_1\rfloor}\exp(-.06l-.67m)
 \ll\exp(-.73\cdot1.58L_1)=o(\tau).
\]
Thus $F(n)\gg\tau$ uniformly without discarded progressions.
In particular some fixed $\tau_0>0$ and $c>0$ work for all large
$X$ whenever $\tau\le\tau_0$. Otherwise, taking $c$ below half
the uniform four-term constant would yield a violating sequence
$X\to\infty,\tau\to0$. Section 2.2 makes the lower bound
$\gg_\eps X^{-\eps}$ for every fixed $\eps>0$.

\section{Ordinary blocks and proof of the theorem}
Use $s=.58$, $A=200/87$. Outside Section 12's close-zero case
there is no primitive real zero of a nonprincipal real character
of conductor $\le X^{.58}$ with $u<\tau_0$, taking $\tau_0<c_1$.
Fix $0<c_0\le\min(.0001,\tau_0/5)$. By Section 11.3 truncate to
$u_i,u_j\le H$, $|\gamma_i|,|\gamma_j|\le T$, $D_{ij}\le C$,
for fixed $H,T,C$ with $C$ integral, at cost $<c_0/16$.
One pole paired with one zero requires bounded conductor by (11.1),
which is impossible for large $X$ at bounded height and $u$ by
Section 2.1.

For each even $n$ take all conductors on the bounded list dividing
$C!n$ and let $d$ be their lcm, with empty lcm one. Each retained
conductor divides $d$, since $D_{ij}\mid C!$ and $[r_i,r_j]\mid D_{ij}n$.
With $M$ list entries there are at most $2^M$ subsets, so only
boundedly many values of $d$ at each $X$ even for growing conductors.
For $d>X^s$ discard the progression $d\mid C!n$. Its step
$d/(d,C!)$ gives $O_C(X^{1-s})$ points. Otherwise take
\[
 q=d\lfloor X^s/d\rfloor,\qquad X^s/2\le q\le X^s .
\]
Induce each listed character of conductor dividing $d$ to $q$.
Distinct primitive sources remain distinct. Even the extra characters
modulo $q$ satisfy the real-zero cutoff of Section 4, since
$L=(3/4)\log q\ge(\log X)/5$ and $q\le X^{.58}$.
For the conductor chains and the resulting sum of packet squares
see \cite[\S 2, (2.35)--(2.43)]{PintzII} and \cite{Zhao26}. Join characters
with quotient conductor $\le C$ and take connected components.
Along any path the quotient conductor divides $C!$ since each
edge quotient is induced from it. After conjugating the second
occurrence, (11.1) places every nonzero retained pair in one such
packet. Conjugation permutes the occurrence labels with multiplicity
and preserves their weights, so the ordered-pair sum incurs no
factor of two. Since $3As/4=1$,
$u\ge A\la$. By the bounded-parameter estimate of Section 11.2 and
(4.1) all retained zero pairs have absolute total at most
$1-c_0/4+\oo$. The pole pair is one, so $F(n)\ge c_0/8$ on the
complement for large $X$.

In either case $O(X^{1-s})$ targets have been removed. If at least
$X^{.42}$ exceptional even integers remain, their uniform probability
satisfies (11.3). Its left side is $\gg_\eps X^{1-\eps}$ for every
fixed $\eps>0$ by positivity, $\sS(n)\gg1$ and $J(n)\gg X$.
Taking $\eps<c$ contradicts (11.3) for large $X$. Thus fewer than
$X^{.42}$ remain and the discarded targets also number $O(X^{.42})$.
Summing on $[X/2^{j+1},X/2^j]$ down to bounded scale gives a geometric
series with ratio $2^{-.42}$. Increasing the constant at bounded
scales proves Theorem~\ref{main}, with the ineffectivity of Section 2.2.

For $s=.60$ the progression loss would be $O(X^{.40})$. The model
cutoff $.602$ still suffices and (11.3) already allows this exponent.
The required hypothesis would be (4.1) with $A=20/9$ for every
enlarged list. Since this decreases $A$, the full result at $200/87$
does not supply that hypothesis.

\section{A dual obstruction at exponent 0.40}
\label{obstruction}
The change from $200/87$ to $20/9$ increases each target weight.
The tail estimates remain adequate at the smaller value. The difficulty
already occurs for a moderate real minimum and survives arbitrary
nonnegative reweighting in the finite family specified below.

\subsection{What the averaged detector gains}
Put $c=1/3+x$, $r=c+y$. For this comparison only, the earlier
detector at floor $h$ is
\[
 D_{\mathrm{old}}^h(t)=
 \frac{\exp(-kt)}{C\sqrt{B_r^h(t)B_{z_0}^h(t)}},\qquad
 k=2(b+2x+r+z_0),\quad C=\frac{E_{\mathrm{old}}}{xz_0}.
\]
Use $(b,x,y,z_0,\delta)=(1/3,.029,.084,.054,.05)$ for the earlier
$Z$ and $(0,1/36,1/12,1/18,0)$ for the earlier $V$.

To compute the cost, start the divisor transition of Section 6.1 at
logarithmic height $b+2x+\eps+v$, $0\le v\le z_0$, and end the
summation window $r+\eps$ later. In coordinates relative to the start,
let $H$ decrease from one to zero with absolute slopes $(1-\delta)/y$
and $(1+\delta)/y$ on the successive halves of $[0,y]$. Apply Cauchy
separately at each start. By (4.3) the first square has limiting cost
\[
 \begin{aligned}
 E_{\mathrm{old}}&=\int_0^y(r-u)|H'(u)|^2\dd u\\
 &=\left(\frac r{2y}-\frac18\right)(1-\delta)^2
  +\left(\frac r{2y}-\frac38\right)(1+\delta)^2\\
 &=\left(\frac12+\frac cy\right)(1+\delta^2)-\frac\delta2 .
 \end{aligned}
\]
Average the second squares uniformly over the starts. As in Section 6.1
first let $Q\to\infty$ with fixed smoothings and a finite partition
of the starts, then remove the smoothings and refine the partition.
The averaged window indicators converge in $L^1$, giving the
same-character kernel
\[
 \frac{\exp((b+2x+\eps)Z_{ij})}{xz_0}
 \int_0^{z_0}\int_0^{r+\eps}\exp((v+u)Z_{ij})\dd u\dd v .
\]
Reflect both intervals, retaining the exterior phase until taking
absolute values. Letting $\eps\downarrow0$ gives lengths $r,z_0$
and the rate $k$ above. Thus (6.2) holds with multiplier $C$ and
these lengths. Section 6.2 with $m=0$ gives
$\sum_j D_{\mathrm{old}}^h(\la_j)\le1+\oo$ for a valid common floor $h$.

For an unmarked packet the ratio to be bounded by one is
$\exp(-2At)/(\ell(t)G(t))$. To isolate the change of global detector
use $A=20/9$, $t=4.2$ with the charges on the right of $4.2$, no
global Gaussian term and the fixed local side
\[
 \begin{aligned}
 V_0&=.10 V_{\mathrm{old}}^{4.2}+L_{2.10,4}/22+9L_{2.35,5}/1100,\\
 \ell&=.92L_{2.75,4.2}+.08V_0,\qquad G=.023164159 Z^{4.2}.
 \end{aligned}
\]
The inner local budget is exactly one since
$.10+11/22+(9/1100)(440/9)=1$, using (5.9).
At $h=t$ formula (6.0) gives
\[
 B_d^t(t)=\frac1{2t}\left[
 \frac{1-\exp(-4dt)}6+\frac{1-\exp(-dt)}t
 -\frac{\exp(-dt)-\exp(-4dt)}{3t}\right].
\]
In \texttt{compare\_detectors} use a lower $B$ and downward square
root for an upper detector and reverse the choices for the lower
one. The averaged detector uses the signed arguments of Section 6.3.
The same directed bounds on $\ell$ give the following strict enclosures.
\[
 \begin{array}{lcc}
 \toprule \text{Global weight at }4.2+&\text{Lower ratio}&\text{Upper ratio}\\
 \midrule
 \text{Earlier }Z&1.982024&1.982025\\
 \text{Averaged }Z&0.506835&0.506836\\\bottomrule
 \end{array}
\]
The global weight improves by a factor exceeding $3.9$ at this
point. Its eventual exponential rate is larger, so the comparison
alone is local. The routine \texttt{tail40} independently checks
$9{,}900$ intervals from $4.1$ with coefficient $.0145$ and $9{,}800$
from $4.2$ with $.0115$, both at step $.001$. Use the unmarked
mixture of Section 8.2 with the corresponding floor on $Z,V$ and
$L_{2.90,\mathrm{floor}}$. Handle jumps at left endpoints and from
$14$ on use only the local detector portion and the rate comparisons
in Section 6. The $14$ R records from $.015$ through $.170$ and the
smaller real parameters also pass at $20/9$.

\subsection{Two tests with unchanged coefficients}
For a leading packet with one mark, $u=1$, $p=\exp(-Aa)$ and the
allowance in $H$ halved for A, test at one remainder point the ratio
\[
 \frac{(p\ell(t)+f(t))^2}{\ell(t)(H\ell(t)+G(t))}.
\]
A removed mark has zero Gaussian charge in the corresponding row.
Use the rounded quantities of Section 8 at the point itself. In both
examples \texttt{gap} checks a ratio below one for $200/87$. Changing
only $A$ to $20/9$ gives the strict bounds
\[
 \begin{array}{cccccc}
 \toprule\text{Type}&[a,b]&t_*&t&\text{Lower}&\text{Upper}\\\midrule
 \mathrm A&[.286,.302]&1.777&1.777&1.061591&1.061592\\
 \mathrm R&[.578,.584]&1.129&1.579&1.130088&1.130089\\\bottomrule
 \end{array}
\]
Bin endpoints in $p$ and the charges are part of these sufficient
tests. No simultaneous attainment by actual zeros is assumed.

\subsection{The finite family of columns}
Fix the R record $[.578,.584]$, $t_0=.579$, $t_1=1.129$ and width
$.003$. Keep the local mixtures, rounding, mark rules, adjustments,
quotient cost and independent loss variables of Sections 5--8.
Allow arbitrary nonnegative real coefficients on the allowance,
$Z$, the actual $47$ Gaussian columns and an additional library of
$27{,}698$ Gaussian columns. After normalization of the internal
coefficient to one, all $47$ original Gaussian columns belong to
this library. No extra library column is needed for the positive result.

For reproducibility, in integer units of Section 8.2 take the Cartesian
product below. A range with a step includes both endpoints.
\[
\begin{array}{cl}
\toprule\text{Field}&\text{Choices}\\\midrule
 h&578,579,1129,\quad 700\text{ to }1550\text{ by }50,\quad
 1600\text{ to }4000\text{ by }100\\
 x&800,900,950,1000,1050,1100,1150,1200,1250,1300\\
 y&700,800,850,900,950,1000,1050,1100\\
 m&0,1,2,4,7,12,20,32,50,80,128,200\\
 s'&578,579,1200,1500,1800,2100\\\bottomrule
\end{array}
\]
Apply all the following restrictions.
\begin{itemize}
 \item Require $s'\le h$ and $y\le x$. For $s'>579$ require
 $(550,s',y)$ in \texttt{PEN}. If $100\nmid y$ require $h<1800$
 and $s'\le579$.
 \item For $x<1100$ require $h\in\{578,579,1129\}$ or all three of
 $750\le h\le1100$, $x\ge950$, $100\mid h$. For $x\in\{1150,1250\}$
 require $h<2700$.
 \item For $m\in\{2,7,20,50,128\}$ require $s'\in\{578,1200,1500\}$
 and $x\in\{1100,1200\}$.
 \item Require $m<12$ for $h\le800$, $m<32$ for $h\le1200$, $m<80$
 for $h\le1800$, $m<200$ for $h\le3100$, $m\ge4$ for $h\ge2200$
 and $m\ge12$ for $h\ge2800$.
 \item Include the unconditioned column. Also include code $1$ if
 $h\le1129$ and the positive lower response $r$ at $584$ satisfies
 $c^2<r^2<B+c^2$ in the constants before (5.8). Use internal row
 coefficient one and apply the variable coefficient after computing
 the unit charge.
\end{itemize}
This gives $22{,}934$ unconditioned and $4{,}764$ conditioned columns.

\subsection{A rational dual certificate}
\begin{proposition}\label{dual}
At $A=20/9$, covering the prescribed tests for the R record
$[.578,.584]$ with the columns above requires cost strictly greater
than $1.19$. Even on the first twenty tests alone, allowing five
times the $Z$ credit, the cost must exceed $1.071$.
\end{proposition}
\begin{proof}
Use the $44$ rows of \texttt{DUAL} in the appendix. The fields are
type, $l,r,t_*,t,z$ and positive integer mass $m_i$, with the four
parameters in thousandths. There is one mark. Upper-case R denotes
the leader, lower-case r a nonleading real minimum in a self-conjugate
packet, B a packet disjoint from its conjugate, and a dash a single
mark with $r>.805$. The routine \texttt{separating\_rows} verifies
the bin endpoints, the applicable R exclusions and the nonleading
floors. Take mark loss $\zeta_0=z/512$, remainder loss zero. This
is allowed by the independent rectangle variables. Use $u=1$ for
the leader and the mark debit of Section 8.2 otherwise.

At point $i$ write $q_i=u_i/\ell_i(t)$ with $u_i$ the remaining
local budget. For a unit column $j$ let $H_{ij}$ be its mark and
allowance credit and $G_{ij}$ its credit at $t$. Form
\[
 a_{ij}=\frac{H_{ij}+q_iG_{ij}}{(p_i+q_if_i)^2}.
\]
Use quantities normalized by $10^{42}$ or, equivalently, integer
quantities with the numerator multiplied by $10^{42}$. These are
rational data. Take the directed charges before any further loss
from linear interpolation, support truncation within the prescribed
range or downward rounding of a weighted sum. Discard Gaussian
remainder charges above $4.1$ as stipulated. The zero-remainder
test is unnecessary for a lower bound.

Coverage in (8.1) would require $\sum_j a_{ij}w_j\ge1$ on every
row, where $w_j\ge0$ are arbitrary coefficients. Write $M=\sum_i m_i$.
If $D$ bounds each column sum $\sum_i m_i a_{ij}$, multiplication
and summation give
\[
 M\le\sum_j w_j\sum_i m_i a_{ij}\le D\sum_j w_j .
\]
It suffices to round each summand of the column scores upward to an
integer. The following bounds include the allowance. The $Z$ column
is shown before multiplication.
\[
 \begin{array}{crrrr}
 \toprule\text{Tests}&M&\text{Gaussian and allowance}&Z&D\\\midrule
 20&1071826248&1000300000&169435574&1000300000\\
 44&1194635576&1002300000&1002285387&1002300000\\\bottomrule
 \end{array}
\]
The largest rounded Gaussian score in the extra library is
$1000215589$ in both cases. In the first row
$5\cdot169435574<1000300000$ and $1071826248/1000300000>1.071$.
On all $44$ rows the unscaled $Z$ column has the largest score and
\[
 \sum_j w_j\ge \frac{1194635576}{1002300000}>1.19 .
\]
These are integer comparisons independent of a numerical optimizer.
\end{proof}

\subsection{Scope of the obstruction}
The largest $t$ in the first twenty rows is $2.283$. Hence even
arbitrary changes confined to $t>2.3$ leave that obstruction intact
if the same earlier tests are retained and replacement $Z$ credits
there are at most five times the stated ones. Reweighting these
packet estimates cannot yield exponent $.40$. With the rules fixed,
reaching that exponent requires input outside this family, for
example cancellation between packets before taking absolute values.
Joint restrictions on losses, stronger exclusions of zero configurations,
different local weights or other Gaussian estimates would change
the covering problem. The certificate gives no universal lower bound
for all packet methods, no counterexample to (4.1) and no lower bound
on $E(X)$. The exponent $.40$ remains open in this argument.

\section*{Acknowledgments}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\appendix
\section{Exact certificate}
The following three blocks reproduce the integer data of \vf.
All fields are separated by spaces. The first two blocks certify the
upper bounds. The last gives the dual multipliers for Section~\ref{obstruction}.
The analytic assertions, including the uniform character estimate,
the limiting arguments and both density proofs, are independent
of the numerical checks of these finite inequalities.

\subsection{Auxiliary rows (PEN)}
Columns are $a',s',y$, auxiliary $x,y,m$ and an unused reference
value. The five real parameters are in thousandths. Recompute the
bound by (5.11) for each row.
\begingroup
\footnotesize
\begin{verbatim}
100 1200 700 800 650 0 557
100 1200 800 800 650 0 410
100 1200 900 800 650 0 316
100 1200 1000 750 600 0 252
100 1500 700 650 450 2 2092
100 1500 800 650 450 2 1559
100 1500 900 650 450 2 1211
100 1500 1000 650 450 2 970
100 1800 700 600 400 8 6728
100 1800 800 600 400 8 5024
100 1800 900 600 400 8 3910
100 1800 1000 550 400 8 3134
100 2100 700 550 400 32 26927
100 2100 800 550 400 32 20040
100 2100 900 550 400 32 15589
100 2100 1000 550 400 32 12494
250 1200 700 850 750 0 516
250 1200 800 850 750 0 373
250 1200 900 850 750 0 286
250 1200 1000 850 700 0 226
250 1500 700 750 450 1 1787
250 1500 800 750 450 1 1336
250 1500 900 750 600 2 1033
250 1500 1000 750 550 2 818
250 1800 700 700 650 8 5970
250 1800 800 700 550 8 4295
250 1800 900 700 550 8 3282
250 1800 1000 650 500 8 2598
250 2100 700 600 600 32 24416
250 2100 800 650 550 32 17077
250 2100 900 600 500 32 12959
250 2100 1000 600 500 32 10201
400 1200 700 850 800 0 489
400 1200 800 900 800 0 350
400 1200 900 900 800 0 265
400 1200 1000 900 800 0 208
400 1500 700 850 650 1 1466
400 1500 800 850 650 1 1084
400 1500 900 800 600 1 838
400 1500 1000 800 600 1 667
400 1800 700 700 450 4 4778
400 1800 800 700 450 4 3603
400 1800 900 700 450 4 2820
400 1800 1000 700 450 4 2270
400 2100 700 650 550 16 14969
400 2100 800 650 500 16 10956
400 2100 900 650 500 16 8440
400 2100 1000 650 500 16 6721
550 1200 700 950 900 0 465
550 1200 800 950 900 0 333
550 1200 900 950 900 0 251
550 1200 1000 1000 900 0 196
550 1500 700 900 600 0 1177
550 1500 800 900 600 0 875
550 1500 900 900 600 0 680
550 1500 1000 900 600 0 545
550 1800 700 800 650 4 4006
550 1800 800 800 600 4 2930
550 1800 900 800 600 4 2251
550 1800 1000 800 600 4 1789
550 2100 700 700 700 16 13907
550 2100 800 750 650 16 9584
550 2100 900 750 600 16 7259
550 2100 1000 750 600 16 5718
\end{verbatim}
\endgroup

\clearpage
\subsection{Records and Gaussian rows (CERT)}
The header and row formats are those of Section 8.2. Each header
begins a new record. Every global coefficient is in billionths.
The search mesh is descriptive only.
\begingroup
\footnotesize

\endgroup

\clearpage
\subsection{Dual multipliers (DUAL)}
The fields are type, $l,r,t_*,t,z,m_i$ as in the proof of
Proposition~\ref{dual}. Use $z/512$ on the mark and zero loss on
the remainder. The first twenty rows give the restricted test.
\begingroup
\footnotesize
\begin{verbatim}
B 747 750 747 747 0 225334000
R 578 584 1129 1129 0 15422400
R 578 584 1129 1429 0 56540100
- 1395 1398 1395 1545 0 26092100
- 1299 1302 1299 1569 0 24527000
R 578 584 1129 1579 0 123554000
B 711 714 800 1580 192 85409800
B 723 726 783 1593 192 79612900
- 1563 1566 1563 1593 0 73298900
- 1395 1398 1395 1605 0 15760200
B 711 714 800 1610 384 569068
r 579 582 1125 1635 0 181379000
- 1491 1494 1491 1731 0 36515000
- 1551 1554 1551 1731 0 12427600
- 1563 1566 1563 1833 0 17064700
- 1683 1686 1683 2133 0 10845100
- 1779 1782 1779 2139 0 29565500
- 1791 1794 1791 2271 0 4602580
- 1887 1890 1887 2277 0 26040800
- 1983 1986 1983 2283 0 27265500
- 2091 2094 2091 2421 0 3652120
- 2199 2202 2199 2709 0 9737580
- 2295 2298 2295 2745 0 11535500
- 2091 2094 2091 2751 0 9659650
- 2283 2286 2283 2943 0 89267
- 2379 2382 2379 2949 0 2696270
- 2499 2502 2499 2949 0 6682370
- 2391 2394 2391 2991 0 5279940
- 2571 2574 2571 2991 0 1991390
- 2583 2586 2583 3003 0 935971
- 2691 2694 2691 3171 0 3088880
- 2595 2598 2595 3195 0 1554760
- 2715 2718 2715 3195 0 1224430
- 2775 2778 2775 3195 0 1366470
- 2835 2838 2835 3195 0 9106040
- 2871 2874 2871 3231 0 1321760
- 2943 2946 2943 3303 0 4913930
- 2895 2898 2895 3315 0 13928300
- 2967 2970 2967 3387 0 1173530
- 2955 2958 2955 3435 0 1751360
- 2991 2994 2991 3471 0 1301770
- 2991 2994 2991 3531 0 4003300
- 3195 3198 3195 3675 0 2035840
- 1851 1854 1851 6549 0 23778900
\end{verbatim}
\endgroup
\end{document}